\documentclass[11pt,a4paper,onecolumn]{amsart}

\usepackage[margin=1.02in,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,filecolor=blue,pdfborder={0 0 0}}

\makeatletter
\@ifundefined{c@chapter}
  {\newtheorem{theorem}{Theorem}[section]}
  {\newtheorem{theorem}{Theorem}[chapter]}
\makeatother
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proofcandidate}[theorem]{Candidate statement}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newtheorem{scopefirewall}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}

\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}

\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\id}{\operatorname{id}}

\usepackage{xr-hyper}
\hypersetup{
  pdftitle={Integral root fibers and closed factorizations: Pairing maps, Rees covariance, caps, and sewing},
  pdfauthor={Haoyu Sun},
  pdfsubject={Integral root fibers, factorial Rees covariance, caps, and closed comparisons},
  pdfkeywords={root of unity, Hopf pairing, Rees completion, Habiro cap, Morita sewing}
}

\title[Integral root fibers and closed factorizations]{Integral root fibers and closed factorizations:
Pairing maps, Rees covariance, caps, and sewing}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceXAI, USA}
\email{hkdavidsun@utexas.edu}
\date{5 September 2026}
\hypersetup{pdfkeywords={skein module, root-of-unity fiber, integral Newton basis, Rees completion, Habiro cap}}

\begin{document}
\begin{abstract}
We construct rootwise and formal Rees boundary data from the marked modules and lattices of the companion boundary-module construction, keeping their distinct coefficient and completion
domains. Using a Newton interpolation basis, we determine the Smith invariants and the integral image of the map induced by the Hopf pairing. Factorial/Rees covariance and compatible finite-stage representatives produce a strict rootwise/Rees module with its theta endpoint.  At an admissible odd prime, no continuous homomorphism extends algebraic root specialization to the entire completed Rees source; further obstructions exclude unrestricted Newton padding and a state-natural lift of a contracted scalar identity. Established perturbative, Habiro, and stated-skein/Morita constructions give closed comparisons after the declared cap or sewing map, with their boundary state objects kept separate.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\label{p4b:theorem-graph}

A marked boundary state can be read in a reduced root fiber and through a
formal Rees coordinate, but these readings have different domains.  We
compute the integral image of the map induced by the Hopf pairing and
construct a handlebody-covariant Rees bridge from common finite-stage
representatives.  The common representatives retain both readings without
making the completed Rees source root-valued: at an admissible odd prime,
no continuous homomorphism on that entire completion extends algebraic root
specialization to the reduced coefficient field.  The reduced root fiber
also remains distinct from the disk reading in the companion paper on
marked Heegaard boundary modules \cite{MarkedHeegaardBoundaryModules2026}.

The motivation for comparing these readings comes in part from homological
blocks: the fivebrane construction of Gukov--Putrov--Vafa
\cite[Section~6.2]{GPPV1602} and the WRT reconstruction proposed by
Gukov--Pei--Putrov--Vafa \cite[Conjecture~2.1]{GPPV1701} relate disk
series to root-of-unity invariants.  The torus-boundary series and gluing
formulas of Gukov--Manolescu \cite[Sections~5--7]{GukovManolescu} make the
boundary comparison particularly concrete.  The construction here instead
starts with integral Hopf pairings and reduced root fibers.  Its Rees
coordinate is formal, and its closed cyclotomic caps retain their stated
domains; none of these outputs is identified with a disk homological block.

Smith invariants in Newton interpolation coordinates compute the integral
pairing image in
Theorems~\ref{p4:thm:topological-riesz}
and~\ref{p4:thm:smith-image}, using attributed Hopf, Newton, and integral-TQFT
inputs.  Section~\ref{p4:chap:smith-newton} specifies the core variable,
nodes, and coefficient ring, and separates the polynomial basis from its
rescaled lattice frames.  Factorial denominator-clearing factors and compatible representatives
supply the covariance and endpoint construction in the first theorem below;
the second states the obstructions.

\subsection{Local terminology introduced in this paper}

The phrase \emph{rootwise/Rees state} is local shorthand for a state carried
by the common finite-stage representatives of the marked boundary-module
construction,
with its reduced root-of-unity fiber and Rees endpoint kept distinct.  A
\emph{reduced root-of-unity fiber} is the quotient-first specialization at an
admissible odd prime, after the root-level admissibility and negligible-class
relations stated in the cited theorem have been imposed.  Thus \emph{root
specialization} below never means evaluation of the whole Rees completion.
Likewise,
\emph{finite-prime-support data} means the explicitly finite set of root
fibers adjoined after closure; it is not a new field-standard structure.

The one-holed-torus diagram separates the disk reading from the rootwise path.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=9mm and 12mm,
  box/.style={draw,rounded corners,align=center,inner sep=5pt,text width=31mm},
  wide/.style={draw,rounded corners,align=center,inner sep=5pt,text width=44mm},
  arr/.style={-{Latex[length=2mm]},thick}
]
\node[wide] (contract) {finite-stage marked boundary data};
\node[box,below=of contract,xshift=-23mm] (root) {reduced root-of-unity fiber\\\(\mathcal S^+_p\)};
\node[box,below=of contract,xshift=23mm] (disk) {disk reading\\modulo \(A^{2N}\)};
\node[wide,below=of root] (pairing) {integral image of the map induced by the Hopf pairing};
\node[wide,below=of pairing] (strict) {strict rootwise/Rees module and theta endpoint};
\node[wide,below=of strict] (cap) {declared line-valued or scalar cap outputs};
\draw[arr] (contract) -- (root);
\draw[arr] (contract) -- (disk);
\draw[arr] (root) -- (pairing);
\draw[arr] (pairing) -- (strict);
\draw[arr] (strict) -- (cap);
\end{tikzpicture}
\caption{The rootwise path in the one-holed-torus running example.  The disk reading
remains a separate output of the finite-stage boundary construction; only the reduced
root fiber enters the pairing-image and rootwise path.  The last arrow is
defined only on its stated cap domain.}
\label{p4b:fig:one-holed-torus-running}
\end{figure}

\subsection{Main results}

\begin{theorem}[Rootwise/Rees construction and integral pairing image]
\label{p4b:thm:rootwise-rees-pairing}
In the root, genus, coefficient, and completion domains stated by the cited
results below, Smith invariants in Newton coordinates determine the saturated
image of the map induced by the Hopf pairing; the factorially cleared Rees
bridge is handlebody-covariant; and common finite-stage representatives form
the strict rootwise/Rees module with its theta endpoint.
\end{theorem}

\begin{proof}
The three clauses are respectively
Theorems~\ref{p4:thm:smith-image},
\ref{p4:thm:factorial-clearer}--\ref{p4:thm:handlebody-covariance}, and
\ref{p4:thm:common-approximant-carrier}--
\ref{p4:thm:theta-root-rees-endpoint}.  Each clause retains the domain and
target of its cited statement.
\end{proof}

The quantitative bridge uses the polynomial regulators and chart gauges
defined in Section~\ref{p4:chap:factorial-joint}.  Its rapid sector
requires every growth rate.  A fixed low-height core is chosen before the
requested output rate.  Ordinary polynomial vector approximation in
Theorem~\ref{p4:thm:handlebody-chambers} requires both transported output
families to lie in the rapid or exact-intersection sector.  Localized
finite-core data instead admit Laurent interpolation for prescribed disk
precision and finite scalar-root data, with the stated coefficient
localization and without an all-root coherence assertion.

\begin{theorem}[Principal root-specialization and state-lift obstructions]
\label{p4b:thm:principal-obstructions}
For each odd prime \(p\ge5\), no continuous homomorphism from all of
\(\mathcal R_\lambda\) to the reduced \(p\)-th coefficient field extends
\(A\mapsto A_p\).  Moreover, scalar Galois covariance
does not admit the state-natural lift to the strict rootwise/Rees module
excluded below.  These obstructions do not preclude the stated line-valued or
capped scalar outputs.
\end{theorem}

\begin{proof}
The extension obstruction is
Theorem~\ref{p4:thm:rees-no-evaluation}; the state-lift obstruction is
Theorem~\ref{p4:thm:galois-state-no-go}.  Their positive-domain limitations
are part of those statements and yield the final sentence.
\end{proof}

\subsection{Boundary inputs and closed comparisons}

The finite-stage inputs come from the marked boundary-module construction
\cite{MarkedHeegaardBoundaryModules2026},
Theorem~\ref{P4A-p4a:thm:boundary-contract}.  The table records their
hypotheses and domains.

\begin{center}
\small
\begin{tabular}{@{}p{0.34\textwidth}p{0.50\textwidth}@{}}
\toprule
\textbf{Imported object} & \textbf{Source result and hypotheses} \\
\midrule
Filling quotient and generic spine module &
Theorems~\ref{P4A-p4:retained:thm:c08-all-genus-quotient}
and~\ref{P4A-p4:retained:thm:c11-global-orthogonality}; retain their genus,
marking, and coefficient hypotheses. \\
Finite-stage joint quotient and split completion &
Theorems~\ref{P4A-p4:retained:thm:c10-module-crt}
and~\ref{P4A-p4:retained:thm:c10-split-completion}; no root specialization of the
whole completion. \\
Endpoint lattices and transport &
Theorems~\ref{P4A-p4:retained:thm:c11-regulated},
\ref{P4A-p4:retained:thm:c14-local-system}, and
\ref{P4A-p4:retained:thm:c15-bridge-common}--\ref{P4A-p4:retained:thm:c15-bridge-chamber}; retain endpoint and valuation tags. \\
Towers and cap domain &
Theorems~\ref{P4A-p4:retained:thm:c16-towers},
\ref{P4A-p4:retained:thm:c17-common-criterion},
\ref{P4A-p4:retained:thm:c17-no-map}, and
\ref{P4A-p4:retained:thm:c17-hopf-cap}; no disk/cyclotomic identification and no
uncapped-state reconstruction. \\
\bottomrule
\end{tabular}
\end{center}

Established stated-skein/Morita sewing and the generic Habiro cap, followed
by the cap-induced universal-construction quotient, give branch-specific
closed comparisons on their cited domains.  They neither identify uncapped
boundary modules nor provide new generic sewing theorems.

\section[Prime-selected theta product chambers]
{Prime-selected theta states and reduced-root product chambers}
\label{p4:chap:state-product}

Can reduced root states be separated while one marked spine is kept fixed?
A local spine move changes the channel in which a state is read, and later
complementary gluing tests that state.  We first determine when each color
becomes admissible and build its selected-root coordinates.  Only afterward
are these coordinates assembled into product chambers and tested along
finite recoupling words.  The selected-root variable records this
construction; it does not replace the marked state or the gluing operation.

The first problem is elementary to state and decisive in practice: construct
one generic graph lattice whose specialization knows
exactly when a coloring becomes admissible at an odd root.  Throughout this
section \(\Gamma\) is a fixed finite trivalent spine and
\(\Gamma_2=\Theta\) is the canonical closed genus-two theta spine.
Lollipop coordinates are used only when the Gilmer--Masbaum form is
diagonalized.

The coefficient symbols change with the mathematical operation, so the
branch is recorded here before the formulas begin.  The joint-completion
sections use \(q=A^2\).  This section instead
uses the selected-state variable \(u\).  The later rootwise section writes
\(q=-A=1-\lambda\), while the perturbative/Habiro comparison uses
\(Q=A^4\).  Each convention is local to its stated branch; none is a
silent identification of these four parameters.

First identify the exact birth threshold for a coloring and use it to build
the minimal cyclotomic selector for the bad admissible reduced roots.  The fixed-spine
specialization and its kernel then give the local separation statement.  Only
after that calculation are the rootwise product modules compared, their
finite-word operator cores formed, and the separating sewing theorem proved.
The final boundary statement records why these product data do not become a
scalar dual, a global disk projection, or an unrestricted boundary theory.

\begin{scopefirewall}[Local selected-state root variable]
\label{p4:firewall:selected-state-root-variable}
Only in this section, \(u\) denotes the polynomial indeterminate specialized
at an odd prime to
\[
 u_p^{\mathrm{sel}}
 :=-q_p^{\mathrm{GM}}
 =-(A_p^{\mathrm{std}})^2
 =-\zeta_p^{(p+1)/2}
 =e^{\pi i/p}.
\]
Thus \(u_p^{\mathrm{sel}}\) has order \(2p\),
\((u_p^{\mathrm{sel}})^2=\zeta_p\), and
\(\Z[u_p^{\mathrm{sel}}]=\Z[\zeta_p]\).  It is not the order-\(4p\)
bracket root \(A_p^{\mathrm{std}}\) of the archival convention dictionary.
Consequently its evaluation kernel is
\((\Phi_{2p}(u))\).  In the displayed complex embedding the roots converge
to \(+1\).  In Habiro's adjacency topology, however, they have the limit
point \(-1\), because their orders are \(2p\) while \(-1\) has order \(2\).
The \(u=0\) factor below is a raw selected-coordinate disk factor, not an
identification with \(q_{\widehat Z}=A_{\mathrm{bracket}}^4\).
\end{scopefirewall}

\subsection{The exact birth filtration}

An even coloring \(\alpha:E(\Gamma)\to2\Z_{\ge0}\) is classically
admissible when the three colors at each vertex satisfy the triangle
inequalities.  Put
\[
 s_v(\alpha)=\sum_{e\ni v}\alpha(e),\qquad
 \mu_\Gamma(\alpha)=
 \max\left\{2+\max_e\alpha(e),
 1+\frac12\max_v s_v(\alpha)\right\},
\]
and \(b_\Gamma(\alpha)=\mu_\Gamma(\alpha)+1\).

\begin{lemma}[Exact root-admissibility birth level]
\label{p4:lem:birth}
For every odd prime \(p\ge5\),
\[
 \alpha\in\operatorname{Adm}_p(\Gamma)
 \quad\Longleftrightarrow\quad
 \mu_\Gamma(\alpha)<p
 \quad\Longleftrightarrow\quad
 b_\Gamma(\alpha)\le p.
\]
For each \(N\), only finitely many colorings have birth level at most
\(N\).
\end{lemma}

\begin{proof}
 The reduced \(SO(3)\) admissibility inequalities are rewritten as one strict birth
threshold.  Evenness removes the apparent parity ambiguity, and a bounded
threshold bounds every edge color, giving the finite-stage support property.

Reduced even \(SO(3)\) admissibility is
\(\max_e\alpha(e)\le p-3\) and
\(s_v(\alpha)<2p-2\).  Every vertex sum is even, so the second inequality is
equivalent to \(s_v(\alpha)\le2p-4\).  These are precisely the two strict
inequalities defining \(\mu_\Gamma(\alpha)<p\).  A bound on the birth level
bounds every edge color, and \(\Gamma\) has finitely many edges.
\end{proof}

For a coloring \(\alpha\), let
\[
 B_\alpha=\{r\ge5:r\text{ prime and }r\le\mu_\Gamma(\alpha)\},
 \qquad
 C_\alpha(u)=\prod_{r\in B_\alpha}\Phi_{2r}(u).
\]
After clearing the Jones--Wenzl coupons, choose a polynomial graph vector
\(t_\alpha\), and define
\[
 g_\alpha=u^{2b_\Gamma(\alpha)}C_\alpha(u)t_\alpha.
\]
The monomial gives disk decay; \(C_\alpha\) kills exactly the excluded reduced
fibers.

\begin{lemma}[Minimal bad-prime selector]
\label{p4:lem:selector}
The selector \(C_\alpha\) vanishes at every bad admissible reduced root, is a unit at
every good admissible reduced root, has constant term one, and divides every monic
integer polynomial with the same vanishing requirement.
\end{lemma}

\begin{proof}
Vanishing and minimality follow from the minimal polynomials
\(\Phi_{2r}\).  For distinct primes \(p,r\),
\(|\operatorname{Res}(\Phi_{2p},\Phi_{2r})|=1\), because exponentiation by
\(r\) permutes the nontrivial \(p\)-th roots.  Thus every factor belonging
to a bad prime \(r\ne p\) evaluates to a unit in the \(p\)-th cyclotomic
integer ring.  Each factor has constant term one.
\end{proof}

\subsection{Specialization and state separation}

Put \(\mathsf R_u=\Z[u]\).  The monomial in the definition of
\(g_\alpha\) was chosen so that the cleared state has polynomial, rather
than merely Laurent-polynomial, raw coordinates.  Define the
\emph{finite-support selected lattice}
\[
 \cL_\Gamma^{\mathrm{sel}}
 =\bigoplus_{\alpha\in\operatorname{Adm}_\infty(\Gamma)}
   \mathsf R_u g_\alpha.
\]
No completion is included in this notation.  Let
\[
 \cG_{\Gamma,p}^{\mathrm{std}}
 =\bigoplus_{\alpha\in\operatorname{Adm}_p(\Gamma)}
   \mathcal O_p^+[\Gamma_\alpha]_p
\]
be the standard reduced graph lattice on the physically admissible
colorings.

\begin{theorem}[Prime-selective fixed-spine specialization]
\label{p4:thm:prime-selective}
For every odd prime \(p\ge5\), coefficient evaluation followed by the
reduced-skein quotient gives a diagonal semilinear surjection
\[
 \operatorname{Sp}_{p}:\cL_\Gamma^{\mathrm{sel}}\longrightarrow
 \cG_{\Gamma,p}^{\mathrm{std}}.
\]
It sends an inadmissible \(g_\alpha\) to zero and every admissible
\(g_\alpha\) to a unit multiple of \([\Gamma_\alpha]_p\).  Its exact kernel
on this finite-support domain is
\[
 \ker\operatorname{Sp}_{p}
 =\Phi_{2p}(u)
   \bigoplus_{\alpha\in\operatorname{Adm}_p(\Gamma)}
      \mathsf R_ug_\alpha
 \;\oplus\!
   \bigoplus_{\alpha\notin\operatorname{Adm}_p(\Gamma)}
      \mathsf R_ug_\alpha.
\]
\end{theorem}

\begin{proof}
 Specialize one selected generator at a time.  The selector kills precisely
the labels that are not yet root-admissible; for a root-admissible label, the
clearing factors are units and the generator reaches one target basis vector.
Independence of the target basis then turns this diagonal description into the
displayed kernel.

Lemma~\ref{p4:lem:selector} kills precisely the bad fibers.  At a good
fiber every Jones--Wenzl denominator-clearing factor, selector, and monomial is a unit, so the
image is the standard basis vector up to a unit.  The target basis is
independent.  Hence the coefficient kernel on a good summand is
\((\Phi_{2p})\), the entire bad summand is killed, and the displayed kernel
and surjectivity follow basiswise.
\end{proof}

Put
\[
 P_n(u)=(u^2;u^2)_n=\prod_{k=1}^n(1-u^{2k})
\]
and define the distinct \emph{restricted cyclotomic completion}
\[
 \widehat\cL_\Gamma^{\mathrm{scal,cyc}}
 =\varprojlim_n
   \cL_\Gamma^{\mathrm{sel}}/P_n\cL_\Gamma^{\mathrm{sel}}.
\]
Equivalently, its elements are coefficient families
\((x_\alpha)_\alpha\) with \(x_\alpha\) in the even Habiro ring such that
only finitely many coordinates remain nonzero modulo each \(P_n\).  Thus
``restricted'' describes the support of each element; the stage module
itself need not have finite rank.

\begin{theorem}[Restricted cyclotomic root faithfulness]
\label{p4:thm:root-faithfulness}
The continuously extended reduced-root map is injective:
\[
 \prod_{\substack{p\ge5\\p\ \text{prime}}}\operatorname{Sp}_{p}:
 \widehat\cL_\Gamma^{\mathrm{scal,cyc}}
 \lhook\joinrel\longrightarrow
 \prod_{\substack{p\ge5\\p\ \text{prime}}}
 \cG_{\Gamma,p}^{\mathrm{std}}.
\]
\end{theorem}

\begin{proof}
 Fixing one coloring reduces the global question to a one-variable Habiro
element.  It is root-admissible at every sufficiently large prime, so vanishing at
those roots forces the coordinate to vanish by root faithfulness; restricted
support then lets this coordinatewise conclusion reassemble.

If \(x=(x_\alpha)_\alpha\) is in the kernel, fix \(\alpha\).  This color is
admissible at every sufficiently large admissible odd prime, and the diagonal
multiplier in Theorem~\ref{p4:thm:prime-selective} is then a unit.  Hence
\(x_\alpha(u_p^{\mathrm{sel}})=0\) for every sufficiently large prime.
These roots have Habiro limit point \(-1\), so Habiro limit-point injectivity forces
\(x_\alpha=0\).  This holds for every \(\alpha\).
\end{proof}

For the third, again distinct, domain set \(J_n=u^{2n}P_n\) and define
\[
 \widehat\cL_\Gamma^{\mathrm{scal,J}}
 =\varprojlim_n
   \cL_\Gamma^{\mathrm{sel}}/J_n\cL_\Gamma^{\mathrm{sel}},
 \qquad
 \widehat\cL_\Gamma^{\mathrm{scal,u}}
 =\varprojlim_n
   \cL_\Gamma^{\mathrm{sel}}/u^{2n}\cL_\Gamma^{\mathrm{sel}}.
\]
Since \(P_n(0)=1\), the ideals \((u^{2n})\) and \((P_n)\) are comaximal.
Compatible levelwise Chinese remaindering gives the typed split
\[
 \widehat\cL_\Gamma^{\mathrm{scal,J}}
 \cong
 \widehat\cL_\Gamma^{\mathrm{scal,u}}
 \times\widehat\cL_\Gamma^{\mathrm{scal,cyc}}.
\]
On this joint domain the root maps mean projection to the second factor
followed by the maps of Theorem~\ref{p4:thm:root-faithfulness}; write
\(\pi_u\) for projection to the first factor.

\begin{theorem}[Joint CRT root kernel and disk separation]
\label{p4:thm:joint-root-kernel}
Under the preceding split,
\[
 \ker\!\left(\prod_{p\ge5}\operatorname{Sp}_{p}\right)
 =\widehat\cL_\Gamma^{\mathrm{scal,u}}\times\{0\}.
\]
Consequently
\[
 \left(\pi_u,\prod_{p\ge5}\operatorname{Sp}_{p}\right)
\]
is injective on \(\widehat\cL_\Gamma^{\mathrm{scal,J}}\).
\end{theorem}

\begin{proof}
The root product ignores the first CRT factor and is injective on the second
factor by Theorem~\ref{p4:thm:root-faithfulness}.  The kernel and the joint
separation statement follow immediately.
\end{proof}

Here \(\pi_u\) is only a formal raw-coordinate projection; it is not a
topological cap, radial limit, or \(\widehat Z\) comparison.  For literal
finite-rank height-truncation representatives one uses the separately named height tails
\[
 \cL_{>n}=\bigoplus_{b_\Gamma(\alpha)>n}\mathsf R_ug_\alpha,
 \quad
 \mathfrak F_n^{\mathrm{cyc}}=P_n\cL_\Gamma^{\mathrm{sel}}+\cL_{>n},
 \quad
 \mathfrak F_n^J=J_n\cL_\Gamma^{\mathrm{sel}}+\cL_{>n}.
\]
Their quotients are finite rank because only finitely many colors are born
by height \(n\); they must not be conflated with the restricted-support
completion above.

\begin{proposition}[Born-channel pole]
\label{p4:prop:born-pole}
At the \(2222\) Whitehead wall, the transition from the old channel \(0\)
to the newly born channel \(4\) has an exact simple
\(\Phi_{10}^{-1}\) pole in the selected coordinates.  Hence the same
polynomial selected lattice cannot carry the generic recoupling operator.
\end{proposition}

\begin{proof}
 The obstruction is born with one new channel at one admissible odd prime. The
selected gauge is trivial on the old channel but contributes exactly the
cyclotomic selector on the new channel, so conjugation exposes one uncanceled
pole. This is a local failure of a common polynomial lattice, not a failure of
the theta coordinates themselves.

At \(p=5\), channel \(4\) is inadmissible and its selector is
\(C_4=\Phi_{10}\), while \(C_0=1\).  The unselected Costantino coefficient
is regular and nonzero.  Conjugating the transition by the two selected
gauges therefore divides the \(0\to4\) coefficient by exactly one
\(\Phi_{10}\).  Direct factorization shows that no second numerator factor
cancels it.
\end{proof}

This obstruction is not a defect of the theta chart.  It is the reason that
later chapters enlarge the coefficient category by finite-prime-support extensions and Rees
summability instead of claiming a same-lattice generic mapping-class action.

\subsection{Gilmer--Masbaum products}

At each odd prime let \(\cS_{p,g}^{+}\) and
\((\cS_{p,g}^{+})^\sharp\) denote the even Gilmer--Masbaum primal and sharp
lattices with their perfect pairing.  The ordinary graph lattice embeds in
the primal lattice; equality is not assumed.  Let \(\mathscr P_{\rm phys}\)
be the primes \(p\ge5\), and put
\[
 \mathbf O=\prod_{p\in\mathscr P_{\rm phys}}\mathcal O_p^+,
 \qquad
 \mathbf S_g=\prod_{p\in\mathscr P_{\rm phys}}\cS_{p,g}^+,
 \qquad
 \mathbf S_g^\sharp
 =\prod_{p\in\mathscr P_{\rm phys}}(\cS_{p,g}^+)^\sharp.
\]
All three carry the product topology.  The dual relevant here is, by
definition, the \emph{coordinatewise product-valued dual}
\[
 \Hom_{\mathbf O}^{\mathrm{coord}}(\mathbf S_g,\mathbf O)
 :=\prod_{p\in\mathscr P_{\rm phys}}
 \Hom_{\mathcal O_p^+}^{\mathrm{anti}}
       (\cS_{p,g}^+,\mathcal O_p^+),
\]
with ``anti'' omitted in the bilinear convention.  No sum over primes is
part of this definition.  Compose root specialization with the standard
graph inclusion to obtain
\[
 I_\Gamma:\widehat\cL_\Gamma^{\mathrm{scal,cyc}}
 \longrightarrow\mathbf S_g,
 \qquad C_\Gamma=I_\Gamma
   (\widehat\cL_\Gamma^{\mathrm{scal,cyc}}).
\]
Theorem~\ref{p4:thm:root-faithfulness} makes \(I_\Gamma\) injective.

\begin{theorem}[Primal/dual product comparison]
\label{p4:thm:gm-product}
For fixed finite genus, the product of the standard graph lattices embeds
coordinatewise in \(\mathbf S_g\).  The product-valued GM pairing
\[
 \mathbf B_g((x_p)_p,(y_p)_p)
 =\bigl(B_{p,g}(x_p,y_p)\bigr)_p
 \in\mathbf O
\]
induces an isomorphism
\[
 \mathbf S_g^\sharp\xrightarrow{\ \sim\ }
 \Hom_{\mathbf O}^{\mathrm{coord}}(\mathbf S_g,\mathbf O).
\]
Restriction of \(\mathbf S_g^\sharp\) to \(C_\Gamma\) is injective, and the
finite-prime-support sharp cotests separate \(C_\Gamma\).  The quotient by
\(\mathfrak F_N^{\mathrm{cyc}}\) gives exact values at every admissible odd prime
\(p\le N\).

In the sourced lollipop notation, let \(Q'\) denote the standard graph
lattice and let \(\eta\) be the diagonal graph-to-GM gauge.  Its relative
dual is \(\eta^{-1}Q'\); nonzero saturation exponents rule out a
same-chamber integral Habiro lift.
\end{theorem}

\begin{proof}
 The comparison is primewise before it is global.  Rootwise GM perfectness
gives the coordinate-dual isomorphism, and finite-support cotests separate a
common-image state one admissible odd prime at a time.  The \(P_N\)-and-color
cutoff then isolates the exact finite stages.  Finally, the diagonal lollipop
gauge identifies the relative dual and its valuation profile; persistent
prime-element powers are what obstruct a same-chamber integral Habiro lift.

The finite-level inclusion and perfectness are the GM graph-basis and
orthogonal-lollipop theorems
\cite{GilmerMasbaumLattices,GilmerMasbaum}.  Taking the product of the
primewise duality isomorphisms gives precisely the displayed
coordinate-dual isomorphism.  If a product sharp vector is nonzero at a
prime \(p\), the field-spanning standard graph lattice contains a vector
pairing nontrivially with it, and surjectivity of
Theorem~\ref{p4:thm:prime-selective} supplies a common preimage.  Conversely,
a nonzero common state survives at some prime by
Theorem~\ref{p4:thm:root-faithfulness} and is detected there by a sharp
cotest.  The factor \(P_N\) vanishes at every admissible odd prime \(p\le N\),
while \(\cL_{>N}\) consists of colors inadmissible at those primes; hence
the finite-stage assertion is exact.  The diagonal GM norm formula gives
the relative dual and its valuation profile.  A same-chamber Habiro lift
would have to provide the inverse of persistent prime-element powers at
infinitely many primes, contradicting Habiro integrality and limit-point
injectivity.
\end{proof}

\begin{scopefirewall}[Product-valued does not mean scalar-dual]
The preceding perfectness identifies a product sharp vector with a family
of primewise, \(\mathbf O\)-valued coordinate cotests.  It does not identify
\(\mathbf S_g^\sharp\) with a scalar-valued continuous dual, does not sum an
infinite prime family, and supplies no infinite-product Riesz theorem.
\end{scopefirewall}

\subsection{Product chambers and separating sewing}

The common image is dense but proper in the full product: every finite set
of coordinates can be interpolated, but arbitrary independent tails need
not have one cyclotomic origin.  Finite-support product cotests separate the
full product rootwise; this separation alone imposes no cross-prime Habiro
coherence.

\begin{theorem}[Maximal product cores and finite-word detection]
\label{p4:thm:product-chambers}
Let \(\mathfrak G\) be a groupoid generated by typed quotient-first
recouplings and even extended mapping-class arrows.  For every object \(i\),
let \(X_i\) be its reduced-root product module and let
\(M_i\subseteq X_i\) be a declared seed module.  For each word
\(w:i\to j\), let \(T_w:X_i\to X_j\) be the corresponding product
isomorphism.  Define
\[
 P_i=\bigcap_{w:i\to j}T_w^{-1}M_j,
 \qquad
 P_i^{(R)}=\bigcap_{\substack{w:i\to j\\|w|\le R}}T_w^{-1}M_j.
\]
Then \(\{P_i\}\) is the largest family with \(P_i\subseteq M_i\) transported
isomorphically by every arrow.  Moreover
\[
 M_i=P_i^{(0)}\supseteq P_i^{(1)}\supseteq\cdots,
 \qquad P_i=\bigcap_{R\ge0}P_i^{(R)},
\]
and every failure \(x\notin P_i\) is detected at some finite word radius.
\end{theorem}

\begin{proof}
 The maximal core is defined by finite-radius tests. The identity word gives
the initial containment, closure under a further arrow and its inverse gives
transport invariance, and any vector outside the intersection fails at one
finite word and hence at one finite radius. Thus the intersection is an
arrow-invariant core selected by the declared product chambers, not an
arbitrary completion.

The identity word gives \(P_i\subseteq M_i\).  If \(a:i\to k\) and
\(x\in P_i\), then for every word \(w:k\to j\),
\(T_wT_ax=T_{w\circ a}x\in M_j\), so \(T_ax\in P_k\).  Applying the same
argument to \(a^{-1}\) gives equality.  If \(Q_i\subseteq M_i\) is any
arrow-invariant family, then \(T_wQ_i\subseteq M_j\) for every word, hence
\(Q_i\subseteq P_i\), proving maximality.  The finite-radius sets descend
by definition.  Finally, \(x\notin P_i\) means that one finite word
\(w:i\to j\) has \(T_wx\notin M_j\); taking \(R\ge|w|\) detects the failure.
\end{proof}

For this section write
\[
 h_p=1-(u_p^{\mathrm{sel}})^2=1-\zeta_p.
\]

\begin{theorem}[Separating GM sewing]
\label{p4:thm:separating-sewing}
Every allowed separating cut has an exact coordinatewise GM sewing map.  In
the sourced channel basis its inclusion into the saturated target has
diagonal factors \(h_p^{\phi(\lambda)}\).  The saturation, cokernel, and
adjoint are therefore explicit.  Whenever \(\phi(\lambda)>0\), a
same-chart integral Habiro sewing map is impossible.
\end{theorem}

\begin{proof}
 The sewing map is first constructed rootwise, where the GM modular-functor
statement applies. Comparing the source and target lollipop exponents makes
the inclusion diagonal, so saturation, cokernel, and adjoint follow from
module algebra. The no-go then assumes a generic same-chart coefficient,
uses its evaluations at all sufficiently large admissible reduced roots, and invokes
limit-point injectivity to obtain an identity whose Taylor order contradicts
integrality.

The GM modular-functor sewing theorem gives the rootwise map.  Comparing the
source and target lollipop normalization exponents diagonalizes the
inclusion, so ordinary module algebra gives the saturation and cokernel.
If a generic integral same-chart map existed, a channel with
\(\phi>0\) would specialize to \(h_p^{-\phi}\) at every large prime.
If its coefficient were \(f\), then
\((1-u^2)^\phi f\) would specialize to (1) at every sufficiently large
admissible reduced root.  Habiro limit-point injectivity would force the generic
identity
\[
 (1-u^2)^\phi f=1.
\]
But the left side has positive Taylor order at (u=1), whereas the right
side has order zero.  This contradicts integrality of (f).
\end{proof}

\begin{scopefirewall}[Boundary of the product theorem]
The results above do not assert native generic endpoint equality,
nonseparating or multicut sewing, one common generic mapping-class matrix,
or a topological vacuum.  They are the exact reduced-root product input to
the completion theorems below.
\end{scopefirewall}

\section[Finite-prime-support extensions and typed targets]
{Recoupling over finite-prime-support extensions, orbit polars, and homology-typed targets}
\label{p4:chap:finite-defect}

The selected-root construction leaves two different defects: finitely many
born-channel poles and the persistent \(u+1\) phenomenon.  This section
separates them, builds the targets defined by finite prime support, and tests which of them have
topological meaning and which are only algebraic scaffolding.

The born-channel pole of Proposition~\ref{p4:prop:born-pole} is supported at
only finitely many admissible odd primes for each fixed matrix entry.  The
persistent obstruction is different: powers of \(u+1\) occur at every odd
prime.  This distinction leads to an intermediate ring controlled by finite
prime support and,
after checking the topological vacuum sector, to homology-typed targets.

\begin{scopefirewall}[Continuation of the selected-state variable]
Through the two topo\-logical-correction proofs, \(u\) and \(u_p\) continue
the local convention of
Remark~\ref{p4:firewall:selected-state-root-variable}; in
particular \(u_p=u_p^{\mathrm{sel}}\), not the order-\(4p\) bracket root.
Although the chosen complex representatives approach \(+1\),
\[
 u_p+1=1-\zeta_p^{(p+1)/2}
\]
is a cyclotomic prime, and \(-1\) is the relevant Habiro-adjacency limit
point for the \(u+1\)-adic conductor.  The later homology-typed construction
uses its separately declared variables \(q\) and \(t_m\).
\end{scopefirewall}

\subsection{The eventual localized Habiro ring}

Let \(\mathcal O_p\) be the root-of-unity cyclotomic integer ring and let
\(\cH_u\) be the relevant Habiro completion.  Let \(S_\infty\) be generated
by cyclotomic factors that are units at every sufficiently large admissible
prime.  Define \(\cE_{\rm ev}\) to consist of actual root sequences with an
arbitrary finite prefix and one tail represented by
\(S_\infty^{-1}\cH_u\).

\begin{theorem}[Coefficient extension by finite-support root data]
\label{p4:thm:finite-defect-ring}
There is an exact sequence
\[
 0\longrightarrow\bigoplus_p\mathcal O_p
 \longrightarrow\cE_{\rm ev}
 \longrightarrow S_\infty^{-1}\cH_u\longrightarrow0.
\]
The factor \(\Phi_{10}^{-1}\) is absorbed in this ring, while
\(\Phi_2^{-1}=(u+1)^{-1}\) is not.
\end{theorem}

\begin{proof}
 An eventual representative determines all but finitely many root values.  The
difference between two such representatives is therefore a finite-support
sequence, while a localized tail can be evaluated away from its finite
exceptional set.  The two observations give the exact extension sequence and
explain why \(\Phi_2\) is qualitatively different from \(\Phi_{10}\).

Two eventual representatives define the same root sequence precisely when
they agree away from finitely many roots.  Their difference is therefore a
finite-support sequence, giving the kernel.  Conversely, a localized Habiro
tail has well-defined values outside the finite set on which its denominator
vanishes, and arbitrary values may be supplied on that set.  The factor
\(\Phi_{10}\) fails only at the fifth reduced root-of-unity fiber; \(u+1\), in contrast,
is the prime element in every root-of-unity cyclotomic local ring and is never an
eventual unit.
\end{proof}

Activate the fixed-spine basis only at primes where its labels are root-admissible,
and let \(\cM_\Gamma^{\rm ev}\) be the resulting module over
\(\cE_{\rm ev}\).

\begin{theorem}[Recoupling over the finite-prime-support extension]
\label{p4:thm:native-recoupling}
Every finite row-and-column-finite quotient-first recoupling word and every
adapted twist acts bicontinuously on the corresponding activated modules.
The bigon, square, and pentagon relations hold exactly.  The global Hopf or
modular \(S\) matrix has an infinite row and does not preserve this
chamber.  The ring \(\cE_{\rm ev}\) has no canonical disk projection.
\end{theorem}

\begin{proof}
 Every finite recoupling word has only finitely many denominator failures, so
its tail is allowed in the eventual localization and its exceptional fibers
are stored separately.  Finite row and column support makes composition
meaningful; the Hopf row fails this support test, which is why it lies outside
the chamber.

Each fixed recoupling coefficient has only finitely many exceptional
cyclotomic denominators, so its tail belongs to
\(S_\infty^{-1}\cH_u\); the exceptional fibers are recorded separately.
Finite row and column support makes matrix multiplication well-defined, and
the rootwise skein identities imply the relations.  A polynomial identity
holding at all sufficiently large roots holds generically, so no extra
relation is introduced.  The Hopf row has nonzero entries in unbounded
labels and requires persistent inverse powers of the local prime element;
it therefore leaves the module.  Finally, two root sequences with the same
eventual tail can carry independent finite prefixes, and no disk value is
defined on that arbitrary data.
\end{proof}

\subsection{Orbit polars and the exact Hopf conductor}

For a typed groupoid of rootwise operators \(T_w:i\to j\), with declared
seed modules \(\cM_j^0\), put
\[
 \cP_i=\bigcap_{w:i\to j}T_w^{-1}\cM_j^0.
\]

\begin{theorem}[Maximal operator-orbit polar]
\label{p4:thm:orbit-polar}
The modules \(\cP_i\) form the maximal invariant carrier satisfying the
seed conditions.  Intersections over words of radius at most \(R\) form an
exact descending chamber recursion, and every failure of membership has a
finite word and finite cotest certificate.
\end{theorem}

\begin{proof}
Any invariant carrier contained in every seed must lie in every inverse
image, hence in \(\cP_i\).  Conversely, functoriality sends the full
intersection at \(i\) to the full intersection at the endpoint.  If a
vector is absent from the infinite intersection, it is absent from one
finite subintersection; coordinatewise perfectness then produces a finite
cotest detecting the failure.
\end{proof}

For the lowered odd-prime Hopf matrix \(H_p\), write
\(H_p^2=\delta_pI\).  Its admissible odd prime valuation is
\(v_{u_p+1}(\delta_p)=p-3\).
Put
\[
 \mathcal F=\bigoplus_p\mathcal O_p,\qquad
 \delta=(\delta_p)_p.
\]
For the stable even-color index \(a\geq0\), let
\(\epsilon_{a,p}=1\) when \(a<(p-1)/2\), and zero otherwise, and set
\[
 \cM^{\rm ev}=\prod_{a\geq0}\epsilon_a\cE_{\rm ev}e_a,
 \qquad
 \cM^{\rm fd}=\prod_{a\geq0}\epsilon_a\mathcal F e_a.
\]
Take two labeled endpoint copies \(V_p^+\) and \(V_p^-\).  The two
rootwise lowered coordinate transforms are the typed arrows
\[
 H_p^+:V_p^+\longrightarrow V_p^-,
 \qquad
 H_p^-:V_p^-\longrightarrow V_p^+,
\]
both represented by \(H_p\), so that
\(H_p^-H_p^+=\delta_pI_{V_p^+}\) and
\(H_p^+H_p^-=\delta_pI_{V_p^-}\).  Finally define
\[
 \cC_H=\{x\in\cM^{\rm fd}:Hx\in\cM^{\rm fd}\},
\]
and use superscripts \(+\) and \(-\) for its two endpoint copies.

\begin{theorem}[Hopf conductor and maximal two-sided coordinate module]
\label{p4:thm:hopf-conductor}
In \(\cE_{\rm ev}\),
\[
 \{a\in\cE_{\rm ev}:\delta a\in\cE_{\rm ev}\}
 =\mathcal F.
\]
The arrows \(H^+\) and \(H^-\) exchange
\(\cC_H^+\) and \(\cC_H^-\).  More precisely, if ordinary
\(\cE_{\rm ev}\)-submodules \(C^\pm\subset\cM^{\rm ev}\) satisfy
\[
 H^+C^+\subset C^-,
 \qquad
 H^-C^-\subset C^+,
\]
then \(C^\pm\subset\cC_H^\pm\).  Thus these copies are the maximal
ordinary two-sided lowered-Hopf coordinate carrier, and they contain neither
the stable vacuum nor any state having a fixed-color coefficient with a
nonzero localized-Habiro tail.
\end{theorem}

\begin{proof}
 The lowered Hopf square multiplies a stable tail by a prime-dependent
valuation that grows without bound.  A fixed eventual Habiro tail cannot
absorb that growth, so only finite-support coefficients survive the conductor
test; applying the two opposite arrows then gives the maximal two-sided
carrier.

Suppose \(a\) has a nonzero eventual Habiro tail.  Its Taylor order at
\(u=-1\) is a fixed integer \(k\).  Multiplication by \(\delta_p\), whose
order is \(p-3\), produces valuation \(p-3+k\), so \(\delta a\) cannot be
represented by a second nonzero eventual localized tail.  It cannot have
zero tail either, because both factors are nonzero at every sufficiently
large prime.  This contradiction shows that \(a\) has zero tail.  The
converse holds because finite-support
sequences form an ideal and every \(\delta_p\) is integral.

Now let \(x\in C^+\).  The two-arrow hypothesis gives
\(\delta x=H^-H^+x\in C^+\subset\cM^{\rm ev}\).  Applying the conductor
identity to every stable input coefficient shows that
\(x\in\cM^{\rm fd}\).  Applying the same argument at the other endpoint to
\(H^+x\in C^-\) shows \(H^+x\in\cM^{\rm fd}\), hence
\(x\in\cC_H^+\); the minus endpoint is identical.  Conversely, if
\(x\in\cC_H^+\), then \(H^+x\in\cM^{\rm fd}\) and
\(H^-H^+x=\delta x\in\cM^{\rm fd}\), because multiplication by the integral
root sequence \(\delta\) preserves finite prime support.  Therefore the two
copies are exchanged.  A fixed-color nonzero localized-Habiro tail is not
in \(\cM^{\rm fd}\), which excludes the stated states and, in particular,
the stable vacuum.
\end{proof}

\subsection{Two topological corrections}

This subsection returns from the algebraic carrier to the topological tests
that determine whether it can represent the intended states.  The first test
uses the natural vacuum and its prime-dependent valuation; the second uses
lens-space values and their arithmetic variation.  Together they exhibit two
 distinct failures of a single untyped target without changing the finite-
prime-support extension constructed above.  The conclusions are obstructions to that
untyped construction, not replacements for the typed targets already defined.

\begin{proofcandidate}[Natural-vacuum membership no-go]
\label{p4:thm:vacuum-no-go}
The natural topological GM cap does not belong to one untyped all-MCG
\(\cE_{\rm ev}\) orbit polar.  In the frozen odd-prime \(SO(3)\)
normalization,
\[
 I_p(S^1\times S^2)=\mathcal D_p,\qquad
 v_{u_p+1}(\mathcal D_p)=\frac{p-3}{2}.
\]
Independently, for every positive nonsquare \(m\) and every admissible odd prime
\(p\nmid2m\),
\[
 I_p(L(m,m-1))\equiv
 \left(\frac mp\right)m^{-1}\pmod{u_p+1}.
\]
Neither root sequence is the specialization of one eventual localized
Habiro tail.
\end{proofcandidate}

\begin{proof}
 The first obstruction is detected by the valuation sequence of the natural
vacuum, which cannot be eventually constant in the localized Habiro tail.  The
second is detected by the quadratic-character residues of lens-space values:
one eventual Taylor constant would have to realize both signs on infinitely
many admissible odd primes.  A fixed central or anomaly unit rescales both classes
and cannot remove this incompatibility.

Every nonzero element of \(S_\infty^{-1}\cH_u\) has eventually constant
\((u_p+1)\)-valuation, namely the order of its first nonzero Taylor term at
\(u=-1\).  The sequence \((\mathcal D_p)_p\) is nonzero in every reduced root-of-unity
prime and has valuation \((p-3)/2\), so it is not in \(\cE_{\rm ev}\).
The genus-one word producing \(S^1\times S^2\), paired with the topological
complementary cap, is therefore already a finite word/cotest certificate
excluding the handlebody vacuum from the all-MCG orbit polar.

For the rational-homology-sphere-only obstruction, the exact even-color
Kirby sum gives
\[
 I_p(L(m,m-1))
 =\left(\frac mp\right)
   \zeta_p^{(1-m)/2}
   \frac{\zeta_p^{-2/m}-1}{\zeta_p^{-2}-1},
\]
where the fractional exponents denote residues modulo \(p\).  Reducing the
cyclotomic-unit quotient modulo \(u_p+1\) gives the displayed residue.  If
this sequence had an eventual tail \(f\), then, away from finitely many
denominator primes, every such residue would be the reduction of the one
rational Taylor constant \(c=f(-1)\).  For nonsquare \(m\), the character
\(\left(\frac mp\right)\) equals \(+1\) and \(-1\) on two infinite sets of
admissible primes.  Hence \(c\) would equal both \(m^{-1}\) and
\(-m^{-1}\), a contradiction.  A coherent central or anomaly unit only
multiplies both residue classes by one fixed nonzero Taylor constant and
does not remove either obstruction.
\end{proof}

\medskip
At an admissible odd prime put
\[
 q_p=u_p^2,\qquad h_p=1-q_p=-(u_p-1)(u_p+1).
\]
The factor \(u_p-1\) is a unit, so \(h_p\)-content is the same as
\((u_p+1)\)-content.  For the core generator \(z\), use the local notation
\[
 \{j\}_p=(-u_p)^j-(-u_p)^{-j},\qquad
 \{n\}_p!=\prod_{j=1}^n\{j\}_p,\qquad \{0\}_p!=1,
\]
\[
 \lambda_{i,p}=-q_p^{i+1}-q_p^{-i-1},\qquad
 v_p=h_p^{-1}(z+2).
\]
Prime subscripts on \(\{n\}!\), \(\lambda_i\), and \(v\) are suppressed
below.  Let \(\mathscr M_\Theta^{\rm ev}\) and
\(\mathscr M_{\rm GM}^{\rm ev}\) denote the unrestricted activated
\(\cE_{\rm ev}\) coefficient products in the standard-theta and a fixed
invariant-GM graph-like frame, respectively.

\begin{proofcandidate}[Unrestricted standard/GM frame no-go]
\label{p4:thm:frame-no-go}
There is no bicontinuous \(\cE_{\rm ev}\)-linear frame isomorphism
\[
 \mathscr M_\Theta^{\rm ev}\longrightarrow\mathscr M_{\rm GM}^{\rm ev}
\]
whose root specialization is the canonical identity of the TQFT vector
spaces and which maps the declared standard and GM frames to one another.
Every fixed nonvacuum GM label has a forced negative \(h_p\)-content in
standard graph coordinates.  After the unique minimal labelwise
normalization, the transition still has globally infinite rows, and a
varying-maximal-color state maps outside \(\cE_{\rm ev}\).
\end{proofcandidate}

\paragraph{The one-holed-torus obstruction and tail test.}
The no-go is tested first in the one-holed torus. Before factorial division
the frame change is triangular with unit diagonal, while the factorial
contributes one unit of local content per color, forcing negative content in
the invariant column. Minimal labelwise clearing removes that coefficient
defect but not all-color summability: the closed-torus Chebyshev recurrence
gives nonzero vacuum output for a state supported at varying maximal colors,
and limit-point injectivity rules out the resulting tail. Freezing the other
handle transfers the witness to closed genus two.

\begin{proof}
In the one-holed torus block of boundary color \(2c\), write \(L_{c,n}\)
for the standard graph basis and
\[
 Q_n^{\prime(c)}
 =\frac{1}{\{n\}!}\,
   L_{c,0}\prod_{i=c}^{c+n-1}(z-\lambda_i)
\]
for the invariant GM basis.  Before division by \(\{n\}!\), the change
matrix is triangular with unit diagonal, while
\(v_{h_p}(\{n\}!)=n\).  Thus the \(Q_n^{\prime(c)}\) column has exact
\(h_p\)-content \(-n\), and the inverse row has content \(n\).  Already
\(n=1\) has a persistent \(h_p^{-1}\) coefficient, which cannot lie in
\(\cE_{\rm ev}\).  In arbitrary genus the same calculation gives the exact
GM weight
\[
 \kappa(\lambda)=\sum_i b_i+
   \left\lfloor\frac{\sum_i a_i-e}{2}\right\rfloor;
\]
in closed genus two this is \(a+b_1+b_2\).  Quotient-first integral
theta--dumbbell transport preserves content, so the persistent label
\((a,b_1,b_2)=(1,0,0)\) has theta-coordinate content \(-1\).

Multiplication by \(h_p^{\kappa(\lambda)}\) is the unique minimal
labelwise normalization up to units, but it does not repair all-color
summability.  In the closed torus let \(B_j=v^j\), so \(z=h_pv-2\), and
write the standard core as \(L_n=S_n(z)\).  The Chebyshev recurrence gives
\[
 [B_0]L_n=S_n(-2)=(-1)^n(n+1)\ne0.
\]
Choose an infinite set \(\mathcal P_+\) of admissible odd primes with infinite
complement.  At \(p\in\mathcal P_+\), place coefficient one in the maximal
active color \(n(p)=(p-3)/2\), and put every other fiber equal to zero.
Each fixed input-color sequence has finite prime support and hence belongs
to \(\cE_{\rm ev}\).  Its \(B_0\) output is nonzero on
\(\mathcal P_+\) and zero on its infinite complement.  Were this output an
eventual localized-Habiro tail, the infinitely many zero evaluations would
force that tail to vanish by limit-point injectivity, contradicting the
infinitely many nonzero evaluations.  Freezing the other handle in the
vacuum sector embeds this witness in closed genus two, after which integral
Whitehead transport returns it to theta coordinates.  Hence the canonical
frame change is not even defined on the unrestricted product; in particular
it cannot be bicontinuous or invertible there.
\end{proof}

The two preceding statements retain their candidate status and are not
used below as proved inputs.  Their proofs and independent exact Sage checks
are recorded, but the corresponding theorem-matched Wolfram Language checks
remain outstanding.  Until those checks are completed, the statements
remain candidates rather than proved inputs; no passing Wolfram Language
check is asserted here.

The two candidate obstructions concern the unrestricted domains.  The
constructions below instead use homology-typed scalar targets and
height/Rees summability for state changes.

\subsection{Exponent-typed scalar targets}

For a rational homology sphere put
\(m=\exp(\operatorname{Tor}H_1)\), not generally
\(|\operatorname{Tor}H_1|\).  Define
\[
 R_m=\mathbb Z[1/m],\qquad
 \mathbb N_m=\{n\geq1:(n,m)=1\},\qquad
 t_m=q^{1/m},
\]
and, for finitely supported \(g:\mathbb N_m\to\mathbb Z_{\geq0}\), put
\[
 I_g^{(m)}
 =\left(\prod_{n\in\mathbb N_m}\Phi_n(t_m)^{g(n)}\right),\qquad
 \widehat\Lambda_m
 =\varprojlim_g R_m[t_m]/I_g^{(m)}.
\]
The admissible odd primes are
\(\mathcal P_m=\{p\geq5:p\nmid m\}\).  If
\(u_{m,p}m\equiv1\pmod p\), set
\[
 t_{m,p}=\zeta_p^{u_{m,p}},\qquad
 \mathcal O_{p,m}=R_m[\zeta_p].
\]
This is the canonical branch inside \(\langle\zeta_p\rangle\).

Let
\[
 \Gamma_m=
 \langle[r]:r\text{ prime and }r\mid m\rangle
 \subset\mathbb Q_{>0}^{\times}/
       (\mathbb Q_{>0}^{\times})^2
\]
and define the coherent sheeted tail algebra
\[
 \cT_m=\widehat\Lambda_m[\Gamma_m].
\]
For \(F=\sum_{\delta\in\Gamma_m}f_\delta[\delta]\), its root specialization
is
\[
 \operatorname{Ev}_{m,p}(F)
 =\sum_{\delta\in\Gamma_m}
   \left(\frac{\delta}{p}\right)f_\delta(t_{m,p}).
\]
Write
\[
 \mathbf O_m=\prod_{p\in\mathcal P_m}\mathcal O_{p,m},\qquad
 \mathbf F_m=\bigoplus_{p\in\mathcal P_m}\mathcal O_{p,m},\qquad
 \pi_m:\mathbf O_m\longrightarrow\mathbf O_m/\mathbf F_m,
\]
and define the finite-prime-support pullback, rather than merely naming it, by
\[
 \boxed{\;
 \cE_{\rm ev}^{(m)}
 =\pi_m^{-1}\!\left(
   \pi_m\operatorname{Ev}_m(\cT_m)\right).\;}
\]
Thus a root sequence lies in \(\cE_{\rm ev}^{(m)}\) exactly when it agrees
with one sheeted Le tail at all sufficiently large admissible primes.

\begin{theorem}[Homology-typed joint target]
\label{p4:thm:homology-typed}
The evaluation
\[
 \operatorname{Ev}_m:\cT_m\longrightarrow\mathbf O_m
\]
is injective and remains injective after deleting finitely many admissible
primes.  Consequently there is a canonically split exact sequence
\[
 0\longrightarrow\mathbf F_m
 \longrightarrow\cE_{\rm ev}^{(m)}
 \xrightarrow{\tau_m}\cT_m
 \longrightarrow0,
\]
where \(\tau_m\) extracts the unique coherent tail and the section is global
evaluation.

The common disk--cyclotomic completion is the explicitly split product
\[
 \mathcal J_m\cong R_m[[t_m]][\Gamma_m]\times\cT_m.
\]
Every finite disk jet and finite admissible reduced-root battery has a common
polynomial representative.  No equality of the two factors is asserted.

If \(m\mid\ell\), \(k=\ell/m\), then
\[
 j_{m,\ell}:\cT_m\hookrightarrow\cT_\ell,\qquad
 t_m\longmapsto t_\ell^k,\qquad [\delta]\longmapsto[\delta],
\]
is injective and satisfies
\(\operatorname{Ev}_{\ell,p}(j_{m,\ell}F)
 =\operatorname{Ev}_{m,p}(F)\) for \(p\nmid\ell\).
Orientation reversal is
\[
 \iota_m(t_m)=t_m^{-1},\qquad
 \iota_m([\delta])=[\delta].
\]
For \(\ell=\operatorname{lcm}(m,n)\), connected-sum multiplication is
\[
 F\boxtimes G=j_{m,\ell}(F)j_{n,\ell}(G)\in\cT_\ell.
\]
Restriction to primes not dividing \(\ell\), together with coefficient
extension, induces the corresponding finite-prime-support map; unlike the coherent
tail map, it need not be injective because it may discard finitely many
exceptional fibers.
\end{theorem}

\begin{proof}
 The proof separates three kinds of finiteness that the theorem packages
together.  Character-wise prime specializations detect the coherent sheeted
tail, so cofinal injectivity makes that tail unique and leaves only a
finite-support ambiguity.  Finite-stage CRT then separates disk jets from root-of-unity cyclotomic
tests before the inverse limit; it supplies common polynomial approximants
without identifying the two factors.  Finally, exponent-divisibility
substitution transports the marked sheet and its evaluations, while
least-common-multiple extension defines connected-sum multiplication and
prime restriction accounts for the possible finite-support kernel.

The Taylor map of \(\widehat\Lambda_m\) at \(t_m=1\) is injective.  If an
element vanishes at infinitely many prime-order branches, cyclotomic
limit-point propagation makes every Taylor coefficient divisible by
infinitely many rational primes, hence zero.  Every character of the finite
elementary \(2\)-group \(\Gamma_m\) occurs as
\(\delta\mapsto\left(\frac\delta p\right)\) on infinitely many admissible
primes.  Restricting a vanishing sheeted tail to each such prime set and
inverting the character table proves cofinal injectivity.  The pullback
definition then gives existence of a coherent tail, cofinal injectivity
gives uniqueness, and its kernel is exactly \(\mathbf F_m\); global
evaluation supplies the splitting.

For the joint completion use the ideals
\[
 K_{N,g}^{(m)}
 =\left(t_m^{mN}
   \prod_{n\in\mathbb N_m}\Phi_n(t_m)^{g(n)}\right).
\]
Since every cyclotomic factor has unit constant term, the disk factor and
the cyclotomic factor are comaximal.  Finite-stage CRT splits the quotient,
and the inverse limit is
\[
 \varprojlim_{N,g}R_m[t_m][\Gamma_m]/K_{N,g}^{(m)}
 \cong R_m[[t_m]][\Gamma_m]\times\cT_m.
\]
The same CRT, with finitely many prime-order cyclotomic factors, proves the
common-polynomial assertion.

For \(m\mid\ell\), substitution by \(t_m=t_\ell^k\) respects the cyclotomic
filtrations and has Taylor linear coefficient \(k\), a unit in \(R_\ell\);
this proves continuity and injectivity of \(j_{m,\ell}\).  The canonical
branch identity \(t_{m,p}=t_{\ell,p}^k\) proves evaluation compatibility.
The orientation and least-common-multiple formulas then follow directly.
\end{proof}

\begin{scopefirewall}[Algebraic scaffold only]
The objects above are coefficient rings and exact transition maps.  They do
not select a topological state, prove that a general rational-homology-sphere
vacuum lies in the pullback, identify the disk and cyclotomic coordinates,
or replace the full linking pairing by its exponent.
\end{scopefirewall}

Homology type decorates a marked word; it is not a quotient of the word
groupoid.  Distinct Torelli words with the same \(C\)-block may still have
different invariants.

\subsection{Gauss lines and finite linking pairings}

This is the first point where the coefficient scaffold is tied back to the
torsion linking data of a closed three-manifold.  The surgery determinant
controls a one-dimensional quadratic-character factor, but that scalar
forgets the full linking form.  We therefore keep the determinant calculation
separate from the finite Fourier and Weil operators built from the
nonsingular pairing; the subsequent integral lattice comparison isolates the
remaining factor-of-two issue.

\begin{theorem}[Positive determinant Gauss line]
\label{p4:thm:gauss-line}
Let \(B\) be a nonsingular integral symmetric surgery matrix, and let \(p\)
be an odd prime with \(p\nmid 2\det B\).  After
division by the positive and negative blow-up factors, its odd-prime
quadratic Gauss sum is
\[
 \left(\frac{|\det B|}{p}\right).
\]
There is no residual negative squareclass sheet.
\end{theorem}

\begin{proof}
 The Gauss-line calculation diagonalizes the surgery form over the finite
field. One-dimensional sums contribute Legendre symbols and a common
standard Gauss factor; multiplying collects the determinant symbol, and the
negative-signature blow-up normalization cancels the corresponding sign
power. The remaining scalar is therefore the absolute-determinant symbol,
while the linking-form data must be retained in the separate finite pairing.

Diagonalize the form over \(\F_p\).  Each one-dimensional Gauss sum is its
coefficient's Legendre symbol times the standard Gauss sum.  Multiplication
gives \((\det B/p)\) and a power of the standard sum.  The negative-signature
blow-up normalization contributes exactly the compensating
\((-1/p)\)-power, leaving \((|\det B|/p)\).
\end{proof}

The scalar determinant line forgets the linking form.  For a finite
odd-order abelian group \(T\) with nonsingular symmetric linking pairing
\(\ell:T\times T\to\Q/\Z\), let \(m=\exp(T)\), \(N=|T|\), and choose
\(\nu\in\mathbb Z\) with \(2\nu\equiv1\pmod m\).  The unique homogeneous
quadratic refinement is
\[
 q_0(x)=\nu\ell(x,x);
\]
the notation \(\frac12\ell(x,x)\) always means this inverse of two in the
\(m\)-torsion subgroup, not division of a rational representative.
Set
\[
 \mathscr H_T^{\rm int}
 =\mathbb Z[\zeta_m][T]
 =\bigoplus_{x\in T}\mathbb Z[\zeta_m]\mathbf e_x
\]
and define
\[
 \mathsf F\mathbf e_y
 =\sum_{x\in T}e^{-2\pi i\ell(x,y)}\mathbf e_x,\quad
 \mathsf P\mathbf e_x=e^{2\pi iq_0(x)}\mathbf e_x,\quad
 \mathsf C\mathbf e_x=\mathbf e_{-x}.
\]
Choose and retain a square-root line \(s_T^2=N\), and put
\[
 \mathscr R_T=\mathbb Z[1/m,\zeta_{8m},s_T],\qquad
 \mathscr H_T=\mathscr R_T\otimes\mathscr H_T^{\rm int},\qquad
 \mathsf S=s_T^{-1}\mathsf F,
\]
\[
 \gamma(T,q_0)
 =s_T^{-1}\sum_{x\in T}e^{2\pi iq_0(x)}.
\]

The operators have separate roles: $\mathsf F$ is the integral Fourier
transform, $\mathsf P$ records the quadratic phase, $\mathsf C$ is
inversion, and $\mathsf S$ is the normalized Fourier operator after the
square-root line has been adjoined.  The scalar $\gamma(T,q_0)$ is the
corresponding normalized Gauss sum.

\begin{theorem}[Odd-torsion Weil module]
\label{p4:thm:odd-weil}
The operators above preserve their declared lattices and satisfy
\[
 \mathsf F^2=N\mathsf C,\qquad
 \mathsf S^2=\mathsf C,\qquad
 \mathsf S^4=1,\qquad
 \mathsf P\mathsf C=\mathsf C\mathsf P,
\]
\[
 (\mathsf S\mathsf P)^3=\gamma(T,q_0)\mathsf C,\qquad
 \gamma(T,q_0)^4=1,\qquad
 \gamma(T,q_0)\gamma(T,-q_0)=1.
\]
Isometries act by basis permutation; orientation reversal cyclotomically
conjugates \(\mathsf S,\mathsf P,\gamma\); and orthogonal sums tensor these
operators after extension to one common coefficient ring and a compatible
choice of square-root lines.

The exact \(2\)-primary lattice statement is the following narrower one.
For two odd linking modules \(T_1,T_2\), extend both to
\[
 \mathscr R=\mathbb Z[1/\ell,\zeta_{8\ell},s_1,s_2],
 \qquad \ell=\operatorname{lcm}(\exp T_1,\exp T_2),
\]
without inverting \(2\).  Put
\(\mathscr H_i=\mathscr R[T_i]\),
\(\mathscr H_i^\pm=\ker(\mathsf C_i\mp1)\), and
\[
 G=(\mathscr H_1\otimes\mathscr H_2)^{
       \mathsf C_1\otimes\mathsf C_2=+1},\qquad
 L=(\mathscr H_1^+\otimes\mathscr H_2^+)
   \oplus(\mathscr H_1^-\otimes\mathscr H_2^-).
\]
Then
\[
 L\subset G,\qquad 2G\subset L,\qquad
 G=\operatorname{Sat}_2(L)
 :=(L\otimes_{\mathscr R}\mathscr R[1/2])
   \cap(\mathscr H_1\otimes\mathscr H_2),
\]
and, with \(r_i^-=(|T_i|-1)/2\),
\[
 \boxed{\;
 G/L\cong
 (\mathscr R/2\mathscr R)^{\,r_1^-r_2^-}. \;}
\]
Thus \(G\) and \(L\) agree after, and in general only after, inverting
\(2\).
\end{theorem}

\paragraph{Finite Fourier identities and lattice comparison.}
The Weil-module relations are proved in two layers.  First, uniqueness of
the quadratic refinement and nonsingularity turn character orthogonality
and completing the square into the Fourier and projective identities;
orthogonal splitting handles the Gauss factors, while changes of summation
variables give covariance and tensoring.  Second, the integral lattice
comparison is an orbit-by-orbit calculation: symmetrizing and
antisymmetrizing gives \(2G\subset L\), and each pair of nonfixed sign
orbits contributes a \(2\)-by-\(2\) Smith block with index \(2\), while
fixed-point blocks contribute none.

\begin{proof}
Changing \(\nu\) by a multiple of \(m\) does not change \(q_0\).
Bilinearity gives
\[
 q_0(x+y)-q_0(x)-q_0(y)=\ell(x,y).
\]
If another homogeneous refinement differs from \(q_0\) by a character
\(d\), homogeneity at \(2x\) gives \(2d(x)=0\); an odd-order group has no
nonzero such character.  This proves uniqueness.

Nonsingularity identifies \(T\) with its character group.  Therefore the
\((x,z)\)-entry of \(\mathsf F^2\) is
\[
 \sum_{y\in T}e^{-2\pi i(\ell(x,y)+\ell(y,z))}
 =\begin{cases}N,&z=-x,\\0,&z\ne-x,\end{cases}
\]
which proves the integral Fourier identity.  Completing the square with the
displayed refinement identity reduces each entry of
\((\mathsf S\mathsf P)^3\) to the normalized Gauss sum, proving the
projective relation.  Every odd nonsingular linking form splits
orthogonally into cyclic prime-power forms; the classical one-dimensional
Gauss sum on each factor is a fourth root of unity.  Multiplicativity under
orthogonal splitting proves \(\gamma^4=1\), and reversing the form gives
\(\gamma(T,-q_0)=\gamma(T,q_0)^{-1}\).  The covariance and tensor statements
follow by changing summation variables and factoring the pairing and
quadratic form.

For the lattice assertion, if \(v\in G\), then
\[
 v+(\mathsf C_1\otimes1)v\in
   \mathscr H_1^+\otimes\mathscr H_2^+,\qquad
 v-(\mathsf C_1\otimes1)v\in
   \mathscr H_1^-\otimes\mathscr H_2^-,
\]
and their sum is \(2v\).  Hence \(2G\subset L\).
Choose one representative in every nonfixed sign orbit of each \(T_i\).
For every pair of nonfixed orbits, \(G\) has the basis
\[
 a=\mathbf e_x\otimes\mathbf e_y+
   \mathbf e_{-x}\otimes\mathbf e_{-y},\qquad
 b=\mathbf e_x\otimes\mathbf e_{-y}+
   \mathbf e_{-x}\otimes\mathbf e_y,
\]
whereas \(L\) is generated by \(a+b\) and \(a-b\).  Their change matrix
\(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\) has Smith
factors \(1,2\).  Blocks containing the unique fixed point \(0\) contribute
no index.  There are \(r_1^-r_2^-\) nonfixed-orbit pairs, proving the
cokernel and saturation formulas.
\end{proof}

\begin{scopefirewall}[What the \(2\)-cokernel compares]
The quotient above compares the global diagonal-sign invariant lattice
\(G\) with the split \(++\oplus--\) lattice \(L\).  It is not an
identification with a folded orbit-coordinate lattice, and the finite Weil
module is not yet a theta-handlebody state space or a selected topological
vacuum.
\end{scopefirewall}

\subsection{Positive first Betti number}

\paragraph{The scalar and comparison class for trefoil zero surgery.}
The last clause below concerns a particular cyclotomic invariant.  Let
\(N_1=S^3_0(3_1^r)\) be zero surgery on the right-handed trefoil and set
\(J_p=\tau_p^{\rm CM}(N_1)\), for primes \(p\ge5\), using
Cochran--Melvin's Section~4 normalization \cite{CochranMelvin}.
To specify its embedding, take
\[
 A_p=e^{\pi i/p},\quad \zeta_p=A_p^2,\quad
 t_p=\zeta_p^{(p+1)/2}=-A_p,\quad s_p=t_p^2=\zeta_p,
 \quad q_{{\rm CM},p}=t_p^4=\zeta_p^2.
\]
CM's literal variables are \(h_p=t_p-1=-\lambda_p\) and
\(z_{{\rm CM},p}=s_p-s_p^{-1}\); \(1-\zeta_p\) is an associate
of \(h_p\), not its definition.  Their invariant lies in
\(\mathbb Q(\zeta_p)\), and its integral values lie in
\(\mathcal O_p=\mathbb Z[A_p]\).

For the comparison class, retain this paper's total-dimension generator
from Section~\ref{p4:chap:smith-newton}:
\[
 \begin{gathered}
 D_p^2=-\frac{p}{(A_p-A_p^{-1})^2},\qquad D_p>0
 \quad\text{in the fixed complex embedding},\\
 F_p^{D}=\mathbb Q(A_p,D_p).
 \end{gathered}
\]
All families are compared in \(\prod_{p\ge5}F_p^D\).\newline Extend the
valuation normalized by \(v_{\lambda_p}(\lambda_p)=1\) to this root
field.  Since \(v_{\lambda_p}(p)=p-1\) and
\(v_{\lambda_p}(A_p-A_p^{-1})=1\),
\[
 v_{\lambda_p}(D_p)=(p-3)/2.
\]
CM's unknot bracket \(b_0=-p/(\zeta_p-\zeta_p^{-1})^2\) has a
different square: \(b_0=D_p^2/(A_p+A_p^{-1})^2\).
No equality of dimension generators or coefficient hulls is inferred.

At exponent one, \(\Gamma_1\) is trivial and
\(\cT_1=\widehat\Lambda_1\), with \(t_1=q\) and
\(\operatorname{Ev}_{1,p}(f)=f(\zeta_p)\).  Here this unsheeted scalar
tail defines a comparison class; it does not assign a scalar tail to
every positive-\(b_1\) manifold.  Write \(D=(D_p)_p\) and define
\begin{equation}
 \mathscr H_1^D=
 \left((\operatorname{Ev}_1(\cT_1)\otimes_{\mathbb Z}\mathbb Q)[D]\right)
 \cap\prod_{p\ge5}\mathcal O_p[D_p].
 \label{p4:eq:CM-T1-finite-hull}
\end{equation}
Thus a representation is \(\sum_{j=0}^J D^j\operatorname{Ev}_1(f_j)\)
with finite \(J\), \(f_j\in\cT_1\otimes\mathbb Q\), and one
common rational denominator for its finite coefficient list.  The degree
and denominator are fixed within a representation, independently of the
prime.  The intersection imposes root integrality in the displayed order;
it does not permit additional coefficients or infinite \(D\)-series.

\begin{theorem}[Split free-homology sector and two no-gos]
\label{p4:thm:positive-b1}
\leavevmode\newline
For \(M=M_0\#(\#^bS^1\times S^2)\),
\[
 I(M)=D^bI(M_0),\qquad Z(M)=D^{b-1}I(M_0).
\]
Homology alone cannot determine the general positive-\(b_1\) target:
\(T^3\) and \(\#^3(S^1\times S^2)\) have the same first homology but
different root-growth slopes.  For \(N_1=S^3_0(3_1^r)\), the
CM-normalized family \(J=(\tau_p^{\rm CM}(N_1))_{p\ge5}\) satisfies
\[
 J_p=0\ \Longleftrightarrow\ p\equiv1\pmod3,\qquad
 J_p\ne0\ \Longleftrightarrow\ p\equiv2\pmod3,
\]
and \(J\notin\mathscr H_1^D\), the unsheeted exponent-one finite
\(D\)-polynomial hull of \eqref{p4:eq:CM-T1-finite-hull}.
\end{theorem}

\begin{proof}
 The connected-sum axiom and the two stated normalizations give the split
free-homology formulas immediately. The two rank-three examples then have
different exact TQFT growth slopes despite matching first homology, so no
homology-only exponent can serve both.  For the specified CM family, the
Gauss calculation gives two infinite prime classes.  A nonzero polynomial
in the specified hull instead has a unique least-valuation term at all
sufficiently large primes, so is eventually nonzero.

The connected-sum axiom and the two normalizations
\(Z(S^3)=D^{-1}\), \(Z(S^1\times S^2)=1\) give the split formulas.  The
two rank-three examples have exact TQFT dimensions with slopes one and
three, so no homology-only exponent can fit both
\cite{CochranMelvin}.

For the last clause, use CM's Remark~5.3 identification with \((1,0)\)
surgery on the right-handed Whitehead link.  Put \(n_p=(p-3)/2\) and
\(a=(p-1)/2\).  Its bracket is \(b_0t_a\), and the Section~4 norm
is \(b_1(b_0/h_p^{n_p})\).  Therefore, directly from that surgery
normalization,
\[
 J_p=\frac{h_p^{n_p}t_a}{b_1},\qquad
 t_a=\sum_{k=1}^{(p-1)/2}s_p^{a(k^2-1)}[k^2]_{\rm CM},\qquad
 [m]_{\rm CM}=\frac{s_p^m-s_p^{-m}}{s_p-s_p^{-1}}.
\]
The factors \(h_p,b_0,b_1\) are nonzero by CM's Proposition~3.11;
no comparison with an unnamed \(I\) or \(Z\) is used.  Write
\(G_c=\sum_{k=0}^{p-1}t_p^{ck^2}\).  CM's Remark~3.12(b) gives
\[
 2z_{{\rm CM},p}s_p^at_a
 =G_{2(a+1)}-G_{2(a-1)}
 =G_1-G_{-3}
 =\left(1-\left(\frac{-3}{p}\right)\right)G_1.
\]
Here \(G_1\ne0\), and \(z_{{\rm CM},p}\ne0\) for \(p\ge5\).
Thus the scalar is a nonzero factor times
\(1-\left(\frac{-3}{p}\right)\).
Quadratic reciprocity gives the stated zero and nonzero classes modulo
three.  Both classes contain infinitely many primes by Dirichlet's theorem
on primes in arithmetic progressions; finite prime tests are not the
infinitude argument.

Suppose a nonzero family in \(\mathscr H_1^D\) is represented by
\(\sum_{j=0}^J D^j\operatorname{Ev}_1(f_j)\).
Taylor injectivity for \(\cT_1\), used in
Theorem~\ref{p4:thm:homology-typed}, gives each nonzero \(f_j\) a finite
first Taylor order \(k_j\) at \(q=1\).  Clear one common denominator
for the coefficient list.  Exclude its prime divisors and the prime
divisors of the finitely many nonzero leading Taylor numerators.
For sufficiently large remaining primes, finite-stage Taylor specialization
gives \(v_{\lambda_p}(\operatorname{Ev}_{1,p}(f_j))=k_j\), since
\(\zeta_p-1\) is an associate of \(\lambda_p\).  There is no
character sheet at \(m=1\) on which a nonzero coefficient can disappear.

Let \(j_0\) be the least degree with nonzero coefficient.  For all
sufficiently large primes, the finite list of term valuations is
\[
 v_{\lambda_p}\bigl(D_p^j\operatorname{Ev}_{1,p}(f_j)\bigr)
 =j(p-3)/2+k_j.
\]
For every \(j>j_0\), the gap
\((j-j_0)(p-3)/2+k_j-k_{j_0}\) is eventually positive.  The
\(j_0\) term is therefore the unique least-valuation term, and the sum
has valuation \(j_0(p-3)/2+k_{j_0}\); in particular it is nonzero.
The root-integral intersection does not enlarge the class of finite
representations.  Every nonzero family in this hull is eventually nonzero
at every prime, contradicting the infinite zero set of the nonzero family
\(J\).  This proves its exclusion from \(\mathscr H_1^D\).
\end{proof}

The final clause is a statement about the named CM scalar and the displayed
\(\cT_1\) hull.  It supplies no corresponding comparison for \(I/Z\),
GM, RT or L\^e normalizations, an enlarged coefficient base,
prime-dependent denominators, or infinite \(D\)-series.

There are exact root-side targets using a nonmaximal order, its integral
closure, or the intrinsic valuation lattice.  Their assembly with a free
character sector, the odd Weil module, and an anomaly line remains a
candidate architecture rather than a completed non-IHS theorem.

\begin{scopefirewall}[Typed-target boundary]
The results in this section do not supply the missing \(2\)-primary linking
sector, a full GM-to-Le multiplier, a general positive-\(b_1\) topological
assignment, a disk block, or a universal non-IHS Heegaard scalar.
\end{scopefirewall}

\section[Smith invariants in Newton coordinates and the GM midpoint]
{Genus-one Smith invariants in Newton coordinates and the invariant GM midpoint}
\label{p4:chap:smith-newton}

Genus one is the smallest place where the difference between a lowered
topological pairing and a state operator can be resolved exactly.  The
result supplies the local normalization and saturation profiles used in all
later theta and handlebody constructions.

In the running one-holed-torus model of
Figure~\ref{p4b:fig:one-holed-torus-running}, this section computes the
pairing-induced map and two cap rows on the reduced root-of-unity fiber.
That fiber enters the figure's left-hand vertical path; the disk reading
remains a separate output of the finite-stage marked boundary construction.

First fix the root and dimension-line conventions and identify the two
topological pairings in the genus-one model.  The induced Hopf-pairing map is
then determined by lowering with the complementary pairing and raising with
the identity-double pairing.  Next express the Hopf matrix in a Newton basis:
its invariant factors describe the integral image, while the factorial basis
records the corresponding saturation.  The later graph and cap statements
use these two coordinate descriptions without turning the matrix into an
unqualified state operator.

\subsection{Root and line conventions}

Fix an odd prime \(p\ge5\), put \(d=(p-1)/2\), and use the active even
colors \(0,2,\ldots,p-3\).  In the fixed complex embedding take
\(A_p=e^{\pi i/p}\), of order \(2p\), put \(\zeta_p=A_p^2\),
and set \(\lambda_p=1+A_p\) and
\(\cO_p=\mathbb Z[A_p]=\mathbb Z[\zeta_p]\).
All integral lattice comparisons below use this full cyclotomic integer
ring, without localization at \((\lambda_p)\).
Define the lowered Hopf matrix
\[
 (H_p)_{ab}=[(2a+1)(2b+1)]_p,
 \qquad 0\le a,b<d.
\]
Let \(D_p\) be the chosen positive generator of the total-dimension line,
so that
\[
 D_p^2=\delta_p=-\frac{p}{(A_p-A_p^{-1})^2}.
\]
The line itself is retained in intrinsic formulas; \(D_p\) is a chosen
trivialization.

\begin{lemma}[Odd sine orthogonality]
\label{p4:lem:hopf-square}
The matrix \(H_p\) is symmetric and
\[
 H_p^2=D_p^2I.
\]
\end{lemma}

\begin{proof}
 Write the Hopf entries as sine ratios and use orthogonality on the odd residue
set.  The cosine-product reduction kills the off-diagonal terms and leaves
the common norm on the diagonal; the frozen root convention then identifies
that norm with the chosen dimension-line square.

Write each quantum integer as a sine ratio.  For active odd integers
\(m,n\), the sum over odd residues is
\[
 \sum_{b=0}^{d-1}
 \sin\frac{m(2b+1)\pi}{p}
 \sin\frac{n(2b+1)\pi}{p}
 =\frac p4\delta_{mn}.
\]
This follows by the cosine product identity and the fact that every
nontrivial even-frequency odd-residue cosine sum is \(-1/2\).  Dividing by
\(\sin^2(\pi/p)\) gives the displayed scalar.  The chosen root convention
turns that scalar into \(-p/(A_p-A_p^{-1})^2\).
\end{proof}

The identity double and complementary gluing are different bilinear
pairings:
\[
 H\cup\overline H=S^1\times S^2,
 \qquad H\cup H'=S^3.
\]
In the canonical skein basis their matrices are \(I\) and \(H_p\),
respectively.  The first becomes Hermitian only after applying the
anti-linear orientation-reversal map.

The point of the next comparison is that the two pairings have different
topological origins even when they are written in the same basis.  The
complementary handlebody supplies the Hopf matrix, while the identity double
supplies the identity-double pairing.  The state arrow is obtained by lowering with the
first pairing and raising with the second; this is the operation that keeps
the matrix, the normalization line, and the topological gluing in their
proper roles.

\subsection{The map induced by the Hopf pairing}

\begin{theorem}[State map induced by the identity and complementary pairings]
\label{p4:thm:topological-riesz}
In the frozen positive-Hopf extended lift and the normalization
\(\tau_p=D_pZ_p\), the identity-cylinder lowered kernel, complementary
handlebody lowered kernel, and raised-index state arrow are
\[
 \boxed{G_p=D_pI,\qquad P_p=H_p,\qquad
 \cS_p=G_p^{-1}P_p=D_p^{-1}H_p.}
\]
Intrinsically, \(G_p=\mathbf d_p\otimes I\) and
\(\cS_p=\mathbf d_p^\vee\otimes H_p\).  The line-valued square contracts
canonically to the identity.
\end{theorem}

\begin{proof}
 Compute the identity-double form in the fusion basis, compute the
complementary form from the positive Hopf gluing, and relate the two by the
mapping cylinder exchanging meridian and longitude.  Nondegeneracy then
determines the state arrow induced by the two pairings, while the Hopf square checks that the line-valued
normalization gives an inverse.  The line is part of the construction until
the final root-fiber trivialization.

The identity-double Yang--Mills pairing extracts the zero fusion
coefficient; mul\-tiplicity-free fusion gives \(\delta_{ab}\).  The
complementary cores form a positive zero-framed Hopf link, so March\'e's
formula gives \(H_p\) with no sign on the even sector.  The GM rescaled
identity form contributes \(D_p\) after the exact root transport
\(q_{\rm GM}=-A_p\).  If \(s\) exchanges meridian and longitude, functorial
gluing gives
\(B_S(x,y)=B_{\rm id}(x,\cS_py)\), hence
\(P_p=G_p\cS_p\).  Nondegeneracy makes the solution unique.  Finally
Lemma~\ref{p4:lem:hopf-square} gives
\(\cS_p^2=D_p^{-2}H_p^2=I\).
\end{proof}

This theorem does not call the raw matrix \(H_p\) a state operator.  It
first lowers an index by the complementary pairing and then raises it by the
inverse map induced by the identity-double pairing.

Let \(y_p=e_0^T\) and \(h_p=y_pH_p\).  These are the identity-double and
complementary caps in the two orientations.

\begin{corollary}[Exact cap exchange]
\label{p4:cor:cap-exchange}
\[
 h_p\cS_p=D_py_p,\qquad D_py_p\cS_p=h_p.
\]
Both equations are line-typed before choosing \(D_p\).
\end{corollary}

\begin{proof}
Use \(h_p=y_pH_p\), Theorem~\ref{p4:thm:topological-riesz}, and
\(H_p^2=D_p^2I\).
\end{proof}

\subsection{Smith invariants in Newton coordinates: source and image chambers}

The matrices are constructed in the even core frame.  Let \(z\) be the
color-one blackboard core and \(e_{j+1}=ze_j-e_{j-1}\), with
\(e_0=1\), \(e_1=z\).  Define
\[
 P_0(s)=1,\quad P_1(s)=s-1,\quad
 P_{n+1}(s)=(s-2)P_n(s)-P_{n-1}(s),\qquad e_{2n}=P_n(z^2),
\]
and put
\[
 s_i=(A_p^{2i+1}+A_p^{-2i-1})^2,\qquad
 N_n(s)=\prod_{i<n}(s-s_i),\qquad
 N_n(s)=\sum_{k\le n}P_k(s)(C_p)_{kn}.
\]
Here \(N_n(s)\) is the Newton interpolation product in the polynomial
variable \(s\), over \(\cO_p\), with nodes \(s_0,s_1,\ldots\).
Substitution \(s=z^2\) gives the even-core columns; the rescaling by
\(\lambda_p^{-n}\) in the saturated frame below is a separate
normalization.  Both polynomial lists are monic in \(s\), so \(C_p\) is upper
unitriangular and its \(n\)-th core column is
\(c_{n,p}=N_n(z^2)\).  In particular \(C_pe_0=e_0\).
For \(i<a\), set \(q_{ai}=(s_a-s_i)/\lambda_p^2\) and define
\[
 (L_p)_{ab}=\begin{cases}
 [2a+1]_p\displaystyle\prod_{i<b}q_{ai},&a\ge b,\\
 0,&a<b.
 \end{cases}
\]
The odd Chebyshev identity
\([(2a+1)(2b+1)]_p=[2a+1]_pP_b(s_a)\) evaluates the Newton
columns and gives the factorization below.  To check it integrally, use
\[
 s_a-s_i=A_p^{4i+2}(A_p^{4(a-i)}-1)
                         (1-A_p^{-4(a+i+1)}).
\]
Each parenthesized factor is \(\lambda_p\) times a global cyclotomic
unit: the active indices \(a-i\) and \(a+i+1\) lie strictly between
zero and \(p\).  Likewise
\([2a+1]_p=A_p^{-2a}(1-A_p^{4a+2})/(1-A_p^2)\) is a global
unit.  Thus \(L_p\) is lower triangular with unit diagonal and
\(e_0^TL_p=e_0^T\).  These explicit choices fix the vacuum and the cap
rows as well as the Smith ideals.

There are unimodular matrices \(C_p,L_p\in\operatorname{GL}_d(\cO_p)\)
such that
\[
 \boxed{H_pC_p=L_p\Lambda_p,\qquad
 \Lambda_p=\operatorname{diag}(1,\lambda_p^2,\ldots,
 \lambda_p^{p-3}).}
\]
The columns of \(C_p\) are Newton source vectors.

\begin{theorem}[Saturated image lattice from Smith invariants in Newton coordinates]
\label{p4:thm:smith-image}
The state arrow restricts to an integral isomorphism from the standard
active graph lattice to its exact line-valued image:
\[
 C_pe_n\longmapsto
 \mathbf d_p^\vee\lambda_p^{2n}L_pe_n.
\]
The vacuum is \(C_pe_0=e_0\) and has unit Smith weight.
\end{theorem}

\begin{proof}
 The Smith factorization is used as a simultaneous source-and-image
certificate.  Applying the line-valued state arrow to the factorization
transports each Newton source column to the corresponding weighted image
column; unimodularity makes both lists bases of their declared lattices.
The zeroth Newton polynomial and diagonal entry then identify the vacuum
without any additional normalization.

Apply \(\mathbf d_p^\vee H_p\) to the Smith factorization.  Since \(C_p\)
and \(L_p\) are unimodular, the displayed source and image columns are
bases of their declared lattices.  The zeroth Newton polynomial is one and
the zeroth diagonal factor is one.
\end{proof}

\subsection{Factorial, graph, and invariant GM lattices}

For the GM input, transport the entire coefficient convention, including
the quotient and pairing, while keeping \(z\) fixed.  The native data are
\(q_0=\zeta_p\) and \(A_0=-q_0^{d+1}=A_p\).  The coefficient Galois
automorphism and transported data are
\[
 \sigma_p(q_0)=q=-A_p=\zeta_p^{(p+1)/2},\qquad
 \mathsf A=\sigma_p(A_0)=-q^{d+1},\qquad h=1-q=\lambda_p,
\]
\[
 \mu_i=-q^{i+1}-q^{-i-1},\qquad
 F_n=\prod_{k=1}^n\bigl((-\mathsf A)^k-(-\mathsf A)^{-k}\bigr),
 \qquad F_0=1.
\]
Gilmer--Masbaum's Definition~2.1 and Theorem~2.2, with boundary color
\(c=0\), give the linear degree-\(n\) orthogonal numerator and invariant
basis below \cite[Section~2, arXiv v3]{GilmerMasbaum}.  This numerator is
different from the degree-\(2n\) square-node column \(c_{n,p}=N_n(z^2)\).
If \(B=-\mathsf A=q^{d+1}\), then \(B^2=q\) and
\(B^k-B^{-k}=B^{-k}(q^k-1)\).  Consequently each factor of
\(F_n/\lambda_p^n\) is a root unit times
\((1-q^k)/(1-q)\), a global cyclotomic unit for \(1\le k\le n<d<p\).
This proves a unit statement over \(\cO_p\), not just a valuation at one
prime.

Let
\[
 Q_n=\prod_{i=0}^{n-1}(z-\mu_i),\qquad Q'_n=F_n^{-1}Q_n,
\]
where \(F_n\) is the transported factorial and
\((F_n)=(\lambda_p^n)\) in the fixed fiber.  The ordinary even graph
lattice and invariant GM lattice are
\[
 \cG_p^{\rm ev}=\bigoplus_{n<d}\cO_pQ_n,
 \qquad
 \cS_p^+=\bigoplus_{n<d}\cO_pQ'_n.
\]
Here the small cores \(e_j\), \(0\le j<d\), and active even cores are
related by the exact reduced-annulus reflection
\(e_{p-2-j}=e_j\).  It sends a small index \(j\) to \(j\) when
\(j\) is even and to \(p-2-j\) when \(j\) is odd, with no reflection
phase.  The reflection follows by evaluating
\(e_m(-u-u^{-1})=(-1)^m(u^{m+1}-u^{-m-1})/(u-u^{-1})\)
at the active nodes \(u=q^{i+1}\), where \(u^p=1\).
It is an identity in the reduced annular quotient before saturation,
independent of any Newton-lattice comparison.
Let \(M_p\) be this permutation and let \(R_p\) be the
upper-unitriangular expansion of the monic \(Q_n\) in the small monic
Chebyshev cores.  Then \(U_{Q,p}=M_pR_p\in\operatorname{GL}_d(\cO_p)\)
has columns \(Q_n\) in the even frame
\(\mathbf e=(e_0,e_2,\ldots,e_{2d-2})\).  This is an unscaled graph
comparison; saturation still divides the columns by \(F_n\).

\begin{theorem}[Exact invariant saturation]
\label{p4:thm:gm-saturation}
The inclusion \(\cG_p^{\rm ev}\subsetneq\cS_p^+\) is diagonal in the
\(Q'_n\)-basis and
\[
 \cS_p^+/\cG_p^{\rm ev}
 \cong\bigoplus_{n=0}^{d-1}\cO_p/(\lambda_p^n),
 \qquad
 [\cS_p^+:\cG_p^{\rm ev}]
 =(\lambda_p^{d(d-1)/2}).
\]
The same quotient occurs between the saturated and graph Riesz outputs.
\end{theorem}

\begin{proof}
 The saturation statement is a basis comparison rather than a new
topological identification.  The monic graph vectors and the factorially
normalized vectors differ diagonally by the transported factors \(F_n\); the
valuation of those factors records exactly how much the graph lattice misses
the invariant midpoint.  The pairing-induced map carries the same diagonal comparison
to the output lattice.

Both \(Q_n\) and the ordinary closed Jones--Wenzl core are monic of degree
\(n\), so their change of basis is upper unitriangular.  The sourced GM
orthogonal-basis theorem gives the \(Q'_n\) basis, and
\(Q_n=F_nQ'_n\) diagonalizes the inclusion.  Since
\((F_n)=(\lambda_p^n)\), the quotient and index follow without a PID
hypothesis.  The Riesz composite is injective, so it preserves this quotient
on the output side.
\end{proof}

Let \(B_p\) be the complementary Hopf pairing and
\(L^\#=\{x:B_p(x,L)\subset\cO_p\}\).

\begin{theorem}[Self-dual midpoint]
\label{p4:thm:self-dual-midpoint}
The invariant GM lattice is the self-dual midpoint
\[
 \boxed{
 \cG_p^{\rm ev}\subset\cS_p^+=(\cS_p^+)^\#
 \subset(\cG_p^{\rm ev})^\#.}
\]
The two half-quotients have exponents \(n\), while the full graph-dual
quotient has exponents \(2n\).  Thus the doubled Hopf Smith profile is
exactly the sum of the two saturation halves.
\end{theorem}

\begin{proof}
 The midpoint is identified by testing each normalized basis vector against the
same basis.  Unit GM norm makes the \(Q'_n\) basis self-dual, while the
graph-to-GM factor \(F_n\) records the integral cost on each side.  One dual
comparison contributes \(n\); composing the two comparisons gives \(2n\),
which is exactly the Hopf Smith exponent profile.

The GM norm of \(Q'_n\) is a unit: its ordinary-brace valuation has
\((n+1)-n-1=0\), and every plus-brace is a unit.  Hence the \(Q'_n\) basis
is self-dual.  A coefficient \(x_nQ'_n\) pairs integrally with
\(F_nQ'_n\) precisely when \(x_nF_n\) is integral.  The two diagonal
quotients therefore each contribute \(v_{\lambda_p}(F_n)=n\); composing
them gives \(2n\), the Smith exponents of \(H_p\).
\end{proof}

\subsection{The saturated Newton frame}

Put \(v=(z+2)/\lambda_p\).  For every odd \(m\), define
\[
 r_m(A)=\left(\frac{A^m-A^{-m}}{1+A}\right)^2.
\]
If \(m=2i+1<p\), then \(r_m(A_p)\) is a unit and the exact identity
\[
 \frac{z^2-s_i}{\lambda_p}
 =-4v+\lambda_p\bigl(v^2-r_{2i+1}(A_p)\bigr)
\]
holds.  Let \(c_{n,p}=\prod_{i<n}(z^2-s_i)\) and
\(w_{n,p}=\lambda_p^{-n}c_{n,p}\).

\begin{theorem}[Saturated Newton frame and half-Smith image]
\label{p4:thm:saturated-newton}
For every odd prime,
\[
 \boxed{\cS_p^+=\bigoplus_{n=0}^{d-1}\cO_pw_{n,p}.}
\]
Modulo \(\lambda_p\), \(w_{n,p}=(-4)^nv^n\).  Moreover,
\[
 H_p(C_p\operatorname{diag}(\lambda_p^{-n}))
 =L_p\operatorname{diag}(\lambda_p^n),
\]
and after Riesz raising the right side acquires only the separate factor
\(\mathbf d_p^\vee\).
\end{theorem}

\begin{proof}
 The Newton-frame proof multiplies the exact one-node identity along the
successive roots.  This first makes each normalized column integral and
identifies its Rees special fiber; the reduced-root degree-\(d\) relation then
reduces all columns to the declared finite lattice.  The unit transition
determinant gives equality with the invariant GM basis, and right
multiplication of the Smith factorization records the half-Smith weights.

Multiplying the exact one-node identity shows that every \(w_{n,p}\) is an
integral polynomial in \(v\).  The reduced-root relation \(Q_d=0\) becomes a
monic degree-\(d\) relation in \(v\): its nodes are
\[
 \beta_i=\frac{2+\mu_i}{\lambda_p}
 =\frac{(1-q^{i+1})(1-q^{-i-1})}{\lambda_p}\in\lambda_p\cO_p.
\]
Thus every such polynomial reduces over \(\cO_p\) in the GM basis
\(1,v,\ldots,v^{d-1}\).  Put
\(D_{\lambda,p}=\operatorname{diag}(\lambda_p^n)\) and
\(\mathsf F_p=\operatorname{diag}(F_n)\).  The two frame rows are
\[
 \mathbf Q'=\mathbf eU_{Q,p}\mathsf F_p^{-1},\qquad
 \mathbf w=\mathbf eC_pD_{\lambda,p}^{-1},
\]
so the exact transition is
\begin{equation}
 X_p=\mathsf F_pU_{Q,p}^{-1}C_pD_{\lambda,p}^{-1}.
 \label{p4:eq:selected-frame-transition}
\end{equation}
Integral membership of each \(w_{n,p}\) gives integral entries of \(X_p\).
Moreover
\[
 \det X_p=\det(U_{Q,p})^{-1}\det(C_p)
                 \prod_{n<d}\frac{F_n}{\lambda_p^n}\in\cO_p^\times.
\]
The adjugate therefore gives an integral inverse over the full ring
\(\cO_p\).  Reduction modulo \(\lambda_p\) is a useful consequence,
but is not this global invertibility argument; no inversion of \(4\) in
\(\cO_p\) is made.  Right-multiplying the Smith
factorization by \(\operatorname{diag}(\lambda_p^{-n})\) proves the
half-Smith formula.
\end{proof}

For fixed \(n\), one Laurent polynomial represents the same column at every
sufficiently large active prime:
\[
 W_n(A,v)=\prod_{i=0}^{n-1}
 \left[-4v+(1+A)(v^2-r_{2i+1}(A))\right].
\]
Its Rees special fiber is \(W_n(-1,v)=(-4)^nv^n\).  This is an algebraic
special fiber, not an analytic disk limit.

\subsection{The infinite common matrix and the sharp repair}

\leavevmode\newline
Write \(W_n=\sum_kt_{kn}v^k\).  The coefficient theorem determines its
full support and valuation:
\[
 \ord_{1+A}(t_{kn})=|k-n|,
\]
after the primitive column gauge \(A^{2n^2}\).  Thus the forward matrix
improves rapidly away from its diagonal, but its inverse need not preserve
the earlier rapid carrier.

\begin{theorem}[Nonsurjectivity of the old rapid module]
\label{p4:thm:newton-old-no-go}
The unique inverse Newton expansion of \(v\) has infinitely many nonzero
coefficients of exact \((1+A)\)-order \(n-1\) with eventual-unit
denominators.  It belongs neither to the old rapid tail nor to its finite
core.  Hence the old common-column bridge is not a two-sided carrier.
\end{theorem}

\begin{proof}
 The obstruction is detected by the inverse matrix, not by the rapidly
decaying forward columns.  Triangular inversion produces an infinite tail
whose valuation stays too small for the old rapid condition and whose support
is too large for the finite core.  This isolates the failure of the old
completion before the localized Neumann repair is introduced.

Triangular inversion gives a recurrence whose leading term at stage \(n\)
is the product of the inverse diagonal \((-4)^{-n}\) and exactly
\(n-1\) off-diagonal prime factors.  Induction shows the coefficient is
nonzero with order precisely \(n-1\); all remaining denominators are
eventual units.  Rapid membership would require order growing faster than
every prescribed linear rate, while finite-core membership would require
only finitely many nonzero terms.  Both fail.
\end{proof}

\begin{theorem}[Localized lambda--Rees automorphism]
\label{p4:thm:localized-rees}
Over the \((1+A)\)-adic completion of
\(S_{\rm ev}^{-1}\Z[A,A^{-1},1/2]\), normalization by \((-4)^{-n}\)
turns the common matrix into \(I+\mathsf N\) with
\(\mathsf N(P)\subset(1+A)P\).  The Neumann series gives a bicontinuous inverse on
the uniform product and on its truncation-dense \(c_0\) submodule.  Inverting
\(2\) is sharp.
\end{theorem}

\begin{proof}
 The exact off-diagonal valuation makes the normalized matrix adically close to
the identity, so successive powers of its adically small correction move uniformly deeper
into the completion. The remaining issue is the diagonal unit: in unbounded
degree its reduction is invertible precisely after the declared inversion of
\(2\), which explains the sharp coefficient-ring boundary.

The exact valuation \(|k-n|\) makes every off-diagonal entry divisible by
\(1+A\), while the diagonal is \((-4)^n\) modulo that element.  After
normalization, powers \(\mathsf N^r\) land in the \(r\)-th adic neighborhood, so
\(\sum_{r\ge0}(-\mathsf N)^r\) converges and is a two-sided inverse.  Without
inverting \(2\), the mod-\((1+A)\) diagonal \((-4)^n\) is not a unit in
unbounded degree, so an automorphism of the stated uniform product is
impossible.
\end{proof}

Geometrically, this repaired automorphism is the coefficient-level transport
of a marked handlebody state through the declared spine or pairing change.
The inverse exists on the repaired product because the normalized off-diagonal
terms become adically small; this restores the coordinate transport needed by
the subsequent cap constructions, without producing a new reduced-root or
disk evaluation.

\begin{scopefirewall}[Rees branch]
The localized Rees completion is separately typed.  Arbitrary completed
elements have no reduced-root, Habiro, or disk evaluation.  Only finite
entries and finite rectangles retain the proved specializations and CRT
approximants.  The strict common reduced-root/Rees graph is constructed in
Section~\ref{p4:chap:root-rees-theta}.
\end{scopefirewall}

\section[Factorial/Rees bridges and covariance]
{Factorial clearing, joint rapid bridges, and handlebody covariance}
\label{p4:chap:factorial-joint}

A marked-spine move can introduce color-dependent denominators before a
handlebody pairing is evaluated.  To transport the state, we must clear those
denominators and control the loss in the chosen completion.  This section
compares two proved ways to do so: a legacy all-rate Rees bridge and a
factorially selected lattice.  Their covariance statements concern these
specified coefficient objects.

Candidate~\ref{p4:thm:frame-no-go} formulates the proposed obstruction to the
unrestricted product topology.  It remains a candidate statement, and no
argument below uses it as a theorem.  The constructions instead use two
proved replacements:
a legacy all-rate Rees bridge in the recursively cleared gauge, and a new
factorial selected lattice with a quadratic joint disk/cyclotomic topology.
They are distinct completions; no equality theorem identifies them.

The first theorem records the legacy all-rate Rees bridge and its quantifier
order.  The factorial Jones--Wenzl denominator-clearing factor then supplies a local denominator
removal and its explicit loss estimate.  These two repairs are combined in
the joint coefficient object, after which the factorial--GM comparison and
handlebody covariance transport the chosen lattice.  The final stabilization
result is stated only for the split zero-handle situation, so the section
does not identify the two completions or promote their local covariance to a
general boundary equivalence.

\subsection{The legacy all-rate bridge}

We first specify the regulator shared by the estimates.  In this section
\(A=s^2\) and \(q=A^2=s^4\).  This \(q\) differs from the
transported GM parameter \(-A\) of the preceding section.  For \(N\ge1\),
put
\[
 e_d(N)=\max\{0,\lfloor N/d\rfloor-1\},\qquad
 \overline K_N=\prod_{d=1}^N\Phi_d(A^2)^{e_d(N)},\qquad
 K_N=A^{4N-1}\overline K_N,
\]
with \(\overline K_0=K_0=1\), and set \(J_N=(K_N)\).  The
transition maps in both inverse systems are the natural quotient maps:
\[
 \cH_K=\varprojlim_N\mathbb Z[A]/(\overline K_N),\qquad
 \widehat{\cJ}=\varprojlim_N\mathbb Z[A]/J_N.
\]
The exponents increase with \(N\).  Comparing each cyclotomic direction
and the monomial orders gives
\[
 \overline K_D\overline K_N\mid\overline K_{D+N},\qquad
 K_DK_N\mid K_{D+N},\qquad
 \overline K_N\mid(A^2;A^2)_N\mid\overline K_{2N}.
\]
Indeed \(\max(0,a-1)+\max(0,b-1)\le
\max(0,\lfloor(D+N)/d\rfloor-1)\) for
\(a=\lfloor D/d\rfloor\), \(b=\lfloor N/d\rfloor\).
The factorial has exponent \(\lfloor N/d\rfloor\), between the two
displayed truncated exponents.  If
\(L_N=A^{2N}(A^2;A^2)_N\), then
\(K_N\mid L_{2N}\) and \(L_N\mid K_{2N}\); thus the two joint
filtrations are cofinal.  These identities also give the loss rule:
if a denominator divides \(K_D\), division carries
\(J_{D+N}\widehat{\cJ}\) into \(J_N\widehat{\cJ}\) in the common
fraction ring.  The analogous rule uses \(\overline K_N\) on the
cyclotomic factor.

The legacy selected gauge uses the recursively squared coupon clearer
\[
 c_0=c_1=1,\qquad c_n=\prod_{k=2}^n u_k^{2^{n-k}},\qquad
 u_k=A^{1-k}\frac{1-q^k}{1-q}.
\]
Fix the source and target charts and a word of \(\ell\) Whitehead moves;
\(E\) bounds their edge counts.  In a standard chart use the proper height
\(h_\Gamma=1+\sum_e n_e\), with \(n_e\) the doubled colors; in a
normalized GM chart use one plus the sum of its nonnegative coordinates.
For a product summand, \(H\) dominates the endpoint and intermediate
heights.  All these choices are fixed before a decay rate is requested.

Here is the coefficient topology in the legacy theorem.  Use the closed
ideals \(I_N=\overline K_N\cH_K\) and
\(v_K(x)=\sup\{N:x\in I_N\}\), with \(v_K(0)=\infty\).
Each root coefficient is realized on its active line
\(\epsilon_{\Gamma,\alpha,p}\), with quotient-first evaluation.
The rapid sector consists of these realizations of coefficients
\(x_\alpha\in\cH_K\) satisfying, for every integer \(s\ge1\),
\[
 v_K(x_\alpha)\ge\max\{0,2^{s h_\Gamma(\alpha)}-c_s\}
 \quad\text{for one }c_s\text{ and all }\alpha.
\]
Its zero-neighborhoods replace the right side by
\(N+2^{s h_\Gamma(\alpha)}\), for \(N\ge0\).
The algebraic core has finite label support and activated cofinite
cyclotomic coefficients, together with finite exceptional-root corrections;
it is given the discrete topology.  The bridge is its sum with the rapid
sector, with the quotient topology from the discrete core plus rapid sector
modulo their exact diagonal intersection.  One fixed exponential rate
cannot replace the condition for every \(s\).

\begin{theorem}[Uniform legacy Rees bridge]
\label{p4:thm:legacy-rees}
Fix a finite genus and a finite quo\-tient-first word.  In the legacy
recursively squared selected gauge, the finite localized core plus the
all-exponential-rate K\"othe--Habiro tail is complete, Hausdorff, and has
dense finite truncations.  The exactly typed selected theta and normalized
GM maps extend to mutually inverse bicontinuous maps.
\end{theorem}

\begin{proof}
 The legacy bridge is controlled by one quantifier order.  The regulator and
Whitehead estimate first determine the loss for a fixed state, so one chooses
an input decay rate above that loss and fixes a finite core radius; only then
is an arbitrary output seminorm requested.  Closed regulator ideals give
completeness, proper height gives dense truncations, and the finite-support
inverse identities extend to the Hausdorff completions.

The exact regulator multiplication law and the Whitehead factorial estimate
bound the loss along a product summand by
\(\rho_{E,\ell}(H)=(8E+80\ell+16)2^H\).  For either typed orientation
\(T\), affine support gives \(h_{\rm out}\le ah_{\rm in}+b\), finite
columns, and an input denominator stage at most
\(\lceil D_T2^{r h_{\rm in}}\rceil\), for fixed \(a,b,D_T,r\).
Given a rapid state, choose once \(t_0>\max\{r,a\}\) and a cutoff
\(H_0\) at which the rate-\(t_0\) bound absorbs this denominator and
the output rate one, with the structural activation reserve.  Its image
\(c_T=T(x^{\le H_0})\) is one finite core, fixed before the output rate.
For an arbitrary output rate \(s\), choose \(t>\max\{r,as\}\).
Above a possibly larger cutoff,
\[
 2^{t h}-c_t\ge D_T2^{r h}+2^{s(ah+b)}-c'_s.
\]
The loss rule puts this tail in the output rate-\(s\) ideals.  The middle
band above \(H_0\) is already cyclotomic-integral and has finite output
support; enlarging \(c'_s\) absorbs it without changing \(c_T\).
Thus \(T(x)-c_T\) satisfies every rate with that same core.
Proper height and the remaining regulator order make every row converge;
closed ideals preserve its estimates.  A sufficiently deep input
neighborhood satisfies the same inequality with any requested \(N\),
giving continuity.  Quotient-first activation avoids specializing an
inactive pole.  Closed regulator ideals give completeness, and the
rate-\(s+1\) estimate makes finite truncations dense at rate \(s\).
The finite-support inverse products are the activation identities, so
continuity and Hausdorffness extend them to the completed bridges.
\end{proof}

This theorem is cyclotomic only and belongs to the legacy selected gauge.

\subsection{The factorial Jones--Wenzl denominator-clearing factor}

Use an auxiliary parameter \(s\) with \(A=s^2\), and put
\[
 d_n(A)=\prod_{k=1}^n
 \frac{s^{2k}-s^{-2k}}{s^2-s^{-2}},
 \qquad N_n=\frac{n(n-1)}2.
\]
In the frozen Hecke convention
\((T_i-s)(T_i+s^{-3})=0\), define
\[
 X_n=\sum_{w\in S_n}s^{3\ell(w)}T_w,
 \qquad
 f_n=\frac{X_n}{s^{2N_n}d_n(A)}.
\]

The symmetrizer enters for one local geometric reason: after a marked-spine
move or handlebody pairing, the Jones--Wenzl coupon can carry a
color-dependent denominator.  Multiplying by $d_n(A)$ clears that local
denominator before the transported coupons are assembled into a word; the
subsequent factorial estimate measures the remaining loss in the joint
topology.

\begin{lemma}[All-rank Hecke symmetrizer]
\label{p4:lem:hecke-symmetrizer}
For every rank \(n\),
\[
 X_nT_i=T_iX_n=sX_n,
 \qquad
 X_n^2=s^{2N_n}d_n(A)X_n.
\]
Thus \(f_n\) is idempotent and is annihilated on both sides by every return
generator \(e_i=s(T_i-s)\).
\end{lemma}

\begin{proof}
Pair \(w\) with \(ws_i\) whenever
\(\ell(ws_i)=\ell(w)+1\).  If the coefficient of \(T_w\) is \(c\), the
pair is \(cT_w+cs^3T_{ws_i}\).  The quadratic Hecke relation sends its
right product with \(T_i\) to \(s\) times the pair.  Left descents give the
left identity.  Therefore
\[
 X_n^2=\left(\sum_{w\in S_n}s^{4\ell(w)}\right)X_n.
\]
The type-\(A\) Poincare product is \(s^{2N_n}d_n(A)\), proving the square
and idempotence.  The return-generator statement follows from the
eigenvalue equation.  No finite-rank extrapolation is used.
\end{proof}

\begin{theorem}[Factorial selected image]
\label{p4:thm:factorial-clearer}
On a fixed trivalent spine and frozen crossingless coupon/pants chart,
multiplication of every color-\(n\) coupon by \(d_n(A)\) clears it exactly.
If \(X_\alpha\) is the cleared graph vector, after equal crossingless
coordinates have been combined, and
\[
 m_\alpha=-\min\operatorname{exp}_A(X_\alpha),
 \qquad t_\alpha=A^{m_\alpha}X_\alpha,
\]
then \(t_\alpha\) is \(A\)-primitive and
\(|m_\alpha|=O_\Gamma(h(\alpha)^2)\).  The rebuilt factorial selected image
has the exact root specialization kernel and root faithfulness.  The
simple \(\Phi_{10}^{-1}\) born pole survives, but the old exponential
\(\Phi_2\) loss becomes linear; a word of length \(\ell\) has cyclotomic
stage at most
\[
 (2E+36\ell+16)h.
\]
\end{theorem}

\begin{proof}
 The factorial repair acts locally on each color-\(n\) coupon, where the
Hecke symmetrizer supplies the exact denominator-clearing factor.  A fixed
crossingless assembly contributes only the controlled word loss, so the
primitive shift and cyclotomic valuation can be read off before passing to
the global selected image.  The surviving \(\Phi_{10}\) pole records the
remaining local obstruction rather than being hidden by the estimate.

Lemma~\ref{p4:lem:hecke-symmetrizer} gives exact clearing.  Every cleared
coupon has an explicit quadratic Laurent exponent interval; a fixed
crossingless assembly adds only linearly many loop factors.  The signed
primitive shift therefore has two-sided quadratic size and records the exact
raw disk order in this chart.  Cyclotomic factorization of \(d_n\) gives the
admissible-root unit range and exact valuations.  Rebuilding the bad-prime selector
then repeats the basiswise proof of
Theorem~\ref{p4:thm:prime-selective}.  The exact \(2222\) coefficient has
one uncanceled \(\Phi_{10}^{-1}\).  Summing the linear factorial losses
over the fixed word gives the displayed stage.
\end{proof}

For clarity, the chart constants in the joint estimate are fixed as
follows.  If the crossingless assembly in chart \(\Gamma\) removes at
most \(c_\Gamma S(\alpha)\) additional loops, put
\[
 \begin{gathered}
 S(\alpha)=\sum_e n_e,\quad N(\alpha)=\sum_e n_e(n_e-1)/2,\quad\\
 M_\Gamma=|E(\Gamma)|(c_\Gamma+1),\quad
 C_\Gamma=M_\Gamma+|E(\Gamma)|+8.
 \end{gathered}
\]
A cleared color-\(n\) coupon has Laurent exponents in
\([-n(n-1)/2,n(n-1)]\); assembly places surviving exponents in
\([-N(\alpha)-c_\Gamma S(\alpha),
2N(\alpha)+c_\Gamma S(\alpha)]\).
Negating the actual least exponent gives the signed shift
\(m_{\Gamma,\alpha}\), possibly negative, and
\(|m_{\Gamma,\alpha}|\le M_\Gamma h_\Gamma(\alpha)^2\).
For the selected diagonal scalar
\[
 s_{\Gamma,\alpha}
 =A^{2b_\Gamma(\alpha)+m_{\Gamma,\alpha}}
                 C_\alpha\prod_e d_{n_e}(A),
\]
\(b_\Gamma\) is the physical birth level and \(C_\alpha\) the fixed
bad-prime selector, with \(C_\alpha(0)=1\).  The whole primitive vector
has disk order \(2b_\Gamma\), while its scalar has order
\(2b_\Gamma+m_{\Gamma,\alpha}-N(\alpha)\), whose absolute value is
at most \(C_\Gamma h_\Gamma(\alpha)^2\).
In the fixed normalized GM product chart, polynomial unitriangularity
gives the same bound with its declared chart constant.
The symbols \(C_\Theta,C_L\) below mean these two endpoint constants;
they are not universal constants over all charts.

Throughout this argument, the Hecke convention and corrected Costantino
coefficient are the ones displayed above; the incompatible symmetrizer
convention printed in the cited source is not used.

\subsection{The joint coefficient object}

Use the regulator and its quotient transitions defined above.
Since \(\overline K_N(0)=\pm1\), CRT and cofinality give
\[
 \widehat{\cJ}\cong\Z[[A]]\times\cH_K.
\]
Let \(S_{\rm ev}\) be generated by \(A\) and finite products of
cyclotomic factors that are units at every sufficiently large admissible
odd prime, excluding the persistent factor \(A+1\).  Then
\[
 S_{\rm ev}^{-1}\widehat{\cJ}
 \cong\Z((A))\times S_{\rm ev}^{-1}\cH_K.
\]
This localization has a Laurent disk coordinate and only a cofinite root
germ; exceptional root values are separate finite data.
The reduced typed denominators belong to this fixed monoid.  A
disk-normalized quantum factorial contains only \(\Phi_d(q)\) with
\(d\ge2\), since its \(\Phi_1(q)\) factor has canceled.  Under
\(q=A^2\) these split into nonpersistent cyclotomic factors in \(A\).
The endpoint selectors contribute only finitely exceptional
\(\Phi_{2p}(A)\) factors, the monic changes \(P,P^{-1}\) are
polynomial, and the remaining denominators are \(A\)-monomials.
Thus no persistent \(A+1\) denominator is hidden in a typed matrix.
The CRT split follows because \(\overline K_N(0)=\pm1\), so the disk
and cyclotomic ideals are comaximal at each stage.  It supplies no map
identifying the two inverse-limit factors.

Define the discrete localized core \(\cC^{\rm loc}\) by finite support in
stable labels.  A coefficient is an actual pair: the Laurent disk coordinate
of one localized joint fraction and its activated cofinite root tail,
augmented by an arbitrary finite root correction.  Different fraction
presentations change only that finite correction.  This paired core does
not assign a disk coordinate to an unpaired eventual root sequence.
Put \(v_J(x)=\sup\{N:x\in J_N\widehat{\cJ}\}\), with
\(v_J(0)=\infty\).  Define the all-slope quadratic rapid group
\(\cS^{\rm quad}\) by the condition that for every \(s\ge1\) there is
\(c_s\) with
\[
 v_J(x_\lambda)\ge
 \max\{0,sh(\lambda)^2-c_s\}.
\]
Here \(x_\lambda\in\widehat{\cJ}\) and the bound holds for all labels
with one \(c_s\) for each integer \(s\ge1\).  Its zero-neighborhoods
\(V_{\Gamma;s,N}\) require
\(v_J(x_\lambda)\ge N+s h_\Gamma(\lambda)^2\) for every label.
Finally set
\[
 \cB^{\rm joint}=
 \frac{\cC^{\rm loc}_{\rm disc}\oplus\cS^{\rm quad}}
 {\{(i,-i):i\in\cC^{\rm loc}\cap\cS^{\rm quad}\}}.
\]

\begin{lemma}[Topology of the joint bridge]
\label{p4:lem:joint-topology}
The rapid group is complete and Hausdorff with dense finite truncations.
The diagonal intersection is closed, so \(\cB^{\rm joint}\) is complete
and Hausdorff.
\end{lemma}

\begin{proof}
 The joint object is formed by gluing a discrete finite-support core to the
rapid sector along their common finite-support part.  Coefficientwise limits
preserve every slope estimate, finite truncations control the tail, and the
closed diagonal intersection makes the quotient retain both completeness and
separation.

Every regulator ideal is closed.  A coefficientwise Cauchy limit retains
each uniform slope estimate, hence lies in their intersection.  Proper
height makes a truncation finite and raises its omitted tail into any
prescribed neighborhood.  Separation follows from
\(\bigcap_NJ_N\widehat{\cJ}=0\).  The rapid group is an open kernel
in the bridge, whose quotient is the discrete core modulo its exact
intersection.  A Cauchy net is eventually in one open fiber, a translate
of the complete rapid group, and converges there.  Separation follows
in that fiber or in the discrete quotient.  Thus one discrete core is
used for every slope and neighborhood.
\end{proof}

\subsection{The factorial theta--GM bridge}

If \(U_{\rm std}\) is the standard chart transition, \(P\) the
normalized-GM polynomial unitriangular change, and \(S_\Theta,S_L\)
the selected endpoint diagonals just specified, the two orientations are
\[
 M_{\rm fac}=S_L^{-1}P^{-1}U_{\rm std}^{-1}S_\Theta,\qquad
 N_{\rm fac}=S_\Theta^{-1}U_{\rm std}PS_L.
\]
Their physical realizations are quotient-first, with the inverse selected
scalar used only on an active coefficient line.

For a word of length \(\ell\), put
\[
 R_{\rm joint}(H)=
 \max\left\{(2E+36\ell+16)H,
 \left\lceil\frac{(80\ell+C_\Theta+C_L)H^2+1}{4}\right\rceil
 \right\}.
\]

\begin{theorem}[Joint factorial rapid bridge]
\label{p4:thm:joint-factorial}
For fixed finite theta and normalized-GM charts and a fixed finite
quotient-first word, the exactly typed factorial transition matrices have
denominators dividing the regulator at \(R_{\rm joint}(H)\).  They preserve
the localized cores and extend to mutually inverse bicontinuous maps between
the corresponding \(\cB^{\rm joint}\) spaces.  The rapid and exact
intersection sectors admit coherent common disk/cyclotomic polynomial
approximants.
\end{theorem}

\begin{proof}
 For a fixed word, the factorial estimate controls the cyclotomic loss and the
two endpoint gauges control the disk loss.  Their maximum is the joint
regulator.  Finite columns are handled in the localized core; rapid states
are handled by choosing an input slope above that regulator and then using a
stronger slope for the requested output.  Finite-stage CRT supplies the
common polynomial approximants.

The linear cyclotomic loss is Theorem~\ref{p4:thm:factorial-clearer}; the
two signed endpoint gauges give the quadratic disk loss.  Their maximum is
the displayed regulator: the monomial order \(4R-1\) clears
\((80\ell+C_\Theta+C_L)H^2\), while the cyclotomic factor clears the
linear stage, with one structural activation factor retained.  This also
holds for \(\ell=0\).  Affine support for either orientation gives
\(h_{\rm out}\le a h_{\rm in}+b\) and an input denominator stage
\(\lceil\delta_T h_{\rm in}^2\rceil\), with fixed \(a,b,\delta_T\).
Fixed generic columns are finite and their
denominators lie in \(S_{\rm ev}\), so the core is preserved; quotient-first
disagreement is confined to finitely many root fibers.  For a rapid state,
choose once \(t_0>\delta_T\) and separate the fixed low-height core at
which the denominator is absorbed.  For a requested output slope \(s\),
take \(t>\delta_T+s(a+b)^2\).  The loss rule gives
\[
 v_J(T_{\mu\lambda}x_\lambda)
 \ge(t-\delta_T)h_{\rm in}^2-c_t
 \ge s h_{\rm out}^2-c_t.
\]
Finite middle terms enlarge the output constant, not the core.  These
orders tend to infinity along each row, giving convergence.  For
continuity choose \(t\ge\delta_T+s(a+b)^2+1\); then
\(T(V_{\rm in;t,N})\subseteq V_{\rm out;s,N}\), with the activation
reserve preventing a new finite-core correction.  The core and rapid maps
agree on their exact intersection.  The inverse identities
hold on dense finite support and extend to the completions.  Modulo a fixed
regulator only finitely many labels remain; CRT supplies one polynomial with
the required disk and root residues, compatibly through the inverse system.
\end{proof}

The finite localized core has only finite-battery interpolation unless
additional coherence is supplied.  This is why finite representatives are
stated on the rapid and intersection sectors only.
At a rapid stage, choose \(u_N,v_N\in\mathbb Z[A]\) with
\(u_NA^{4N-1}+v_N\overline K_N=1\).  For disk residue \(d_N\) and
cyclotomic residue \(c_N\), the single polynomial
\[
 f_N=c_Nu_NA^{4N-1}+d_Nv_N\overline K_N
\]
has both residues; compatibility comes from the given inverse-limit
element.  For a localized fraction, a prescribed disk order and finite
root battery instead give a Laurent-polynomial interpolant after clearing
its monomial denominator and inverting finitely many integer resultants.
For this interpolation the active root coefficients are in the reduced
scalar image \(\Z[A_p]=\Z[\zeta_p]\), with \(A_p=e^{\pi i/p}\),
or in its specified finite integer localization.  Finite root corrections
have the same finite-battery meaning when their coefficients have this type.
The precise localization is given in the proof of
Theorem~\ref{p4:thm:handlebody-chambers}; it does not enlarge the joint
carrier or identify a separate dimension line with scalar coefficients.
These interpolants are not asserted to be \(J\)-Cauchy or coherent at all
roots.

\subsection{Arbitrary-genus handlebody covariance}

The handlebody group acts by banded spine moves, not by a chosen spatial
factorization \cite{Koda,GhigginiLisca,Marche}.  The factorial fixed-word estimates and ribbon/framing
translation bound every such action in the joint rapid topology.

\begin{theorem}[Handlebody rapid covariance]
\label{p4:thm:handlebody-covariance}
For every fixed finite genus, the natural handlebody action extends to the
localized joint rapid bridge, obeys the exact group law, and fixes the
vacuum.  The construction is independent of the chosen banded-spine
factorization, and no hidden Maslov degree occurs on the handlebody side.
\end{theorem}

\begin{proof}
 A handlebody move is reduced to finitely many coupon, recoupling, and framing
operations.  The factorial bounds control the algebraic moves, the ribbon
eigenvalue controls the framing height, and agreement on finite skeins passes
the result to the joint completion.  This is covariance of the selected
handlebody action, not a new scalar stabilization theorem.

The banded handlebody-spine theorem expresses every handlebody map as a
finite sequence of coupon, recoupling, and framing operations.  The
factorial bound controls the first two and the exact ribbon eigenvalue gives
a quadratic height bound for the third.  The all-slope extension argument
from Theorem~\ref{p4:thm:joint-factorial} gives a continuous action.
Two factorizations represent isotopic handlebody cobordisms, so the generic
skein maps agree on dense finite support and hence on the completion.  The
same reasoning proves the group law.  The empty skein is fixed, and a
handlebody mapping cylinder has zero relative Maslov contribution.
\end{proof}

\begin{theorem}[Handlebody chamber lattice and common orbit approximants]
\label{p4:thm:handlebody-chambers}
The paired orbit lattices of the positive and negative handlebody actions
form an arbitrary-genus chamber lattice.

For the approximation assertion, fix a finite genus, finite output charts,
and a finite collection of transported state/cotest pairs.  Suppose that
both coefficient families of each pair, in those output charts, belong to
the embedded \(\cS^{\rm quad}\), with coefficients in the unlocalized
\(\widehat{\cJ}\).  For a finite-core output this means membership of its
full paired data in \(\cC^{\rm loc}\cap\cS^{\rm quad}\), not merely
regularity of a scalar contraction.  Then the transported vectors have
simultaneous finite-support \(\Z[A]\)-vector approximants, compatible in
their joint regulator residue classes and converging in every rapid
seminorm.  The transported vectors, their residues, and their defined
pairings are word-representative independent; the polynomial lifts need
not be unique.

For finite localized-core outputs, a separate conclusion holds at a
prescribed disk precision \(M\ge0\) and a finite set \(\mathcal P\) of
admissible roots.  Require one nonzero integer \(d\), fixed for this finite
data set, to carry every prescribed active root coefficient into
\(\Z[A_p]\).  With the finite coefficient localization specified below, there
are simultaneous Laurent-polynomial interpolants matching the disk data
modulo \(A^M\) and the prescribed root values.  No stage coherence,
\(J\)-Cauchy property, or all-root convergence is claimed for these
interpolants.
\end{theorem}

\begin{proof}
Take the orbit of the declared joint carrier under the honest handlebody
action and pair it with the contragredient cotest orbit, as before.
Theorem~\ref{p4:thm:handlebody-covariance} supplies the exact group law on
these full carriers.  Two words representing the same map therefore give
the same transported state and cotest.  Their disk/root residues agree,
and naturality of the declared pairing makes its value independent of the
orbit chart.  This construction imposes no rapid-sector restriction.

Ordinary polynomial approximation uses the additional hypothesis on the
outputs.  The rapid subgroup embeds in \(\cB^{\rm joint}\): the diagonal
relation identifies a finite core with a rapid element only on their exact
intersection.  Thus the stated hypothesis supplies actual coefficient
families \(x_\lambda\in\widehat{\cJ}\), including both disk and
cyclotomic data, for every transported state and cotest.  It is not an
invariance assertion about initially rapid states.  Theorem~\ref{p4:thm:joint-factorial}
preserves the enlarged joint bridge; its fixed-core argument alone does
not put every output in the rapid subgroup.

For the regulator used here, the kernel of projection to stage \(L\) is
\(K_L\widehat{\cJ}\).  Indeed, divide compatible kernel residues at
stages \(T\ge L\) by \(K_L\).  Their quotient moduli \(K_T/K_L\)
are cofinal with the regulator moduli, since
\(K_LK_m\mid K_{L+m}\); cancellation gives a compatible inverse-limit
element.  Moreover
\(K_L\widehat{\cJ}\cap\Z[A]=K_L\Z[A]\), by projection to the
polynomial quotient.  Thus a coefficient lift with the right stage
residues has the required \(J\)-valuation, and polynomial differences
have the asserted regulator divisibility.

We spell out the simultaneous all-slope approximation.  For \(n\ge1\),
use the slope \(n+1\) bounds of the finitely many output families to choose
a common increasing height cutoff \(H_n\), so that outside that cutoff
\[
 v_J(x_\lambda)\ge n+n h(\lambda)^2.
\]
Proper height makes the retained support finite.  Choose a common integer
\(L_n\ge n+nH_n^2\).  For each retained coefficient take its disk
residue modulo \(A^{4L_n-1}\) and its cyclotomic residue modulo
\(\overline K_{L_n}\).  Since \(\overline K_{L_n}(0)=\pm1\), the
integral CRT formula preceding this theorem gives one coefficient in
\(\Z[A]\) with both residues.  Put zero on the omitted labels and call
the resulting polynomial vector \(F_n\).  Then
\[
 x-F_n\in V_{\Gamma;n,n}.
\]
Hence \(F_n\) converges in every \(V_{\Gamma;s,N}\).  At stage \(n\)
its residue is the given residue of \(x\); these classes are compatible
under the natural quotient transitions because \(x\) is one inverse-limit
element.  In particular the coefficients of \(F_{n+1}-F_n\) lie in
\(K_n\Z[A]\).  The same cutoff and stage work for the entire finite collection.
At any root whose cyclotomic factor has entered that stage, quotient-first
evaluation gives the prescribed active root residues.  Different polynomial
lifts can differ by the regulator ideal; the residue classes, rather than
a canonical choice of lifts, are determined by the transported data.

For the separate finite-battery assertion, let \(z_\lambda^{\rm disk}\)
be the finitely many Laurent disk coordinates.  Choose \(b\ge0\) with
\(A^bz_\lambda^{\rm disk}\in\Z[[A]]\) for all of them.  In the reduced
scalar branch put
\[
 \pi_p(A)=\Phi_{2p}(A),\qquad
 \Delta=\left|d\prod_{\substack{p,r\in\mathcal P\\p<r}}
                \operatorname{Res}(\pi_p,\pi_r)\right|,
 \qquad R_{\mathcal P}=\Z[1/\Delta].
\]
Here \(d\) clears the denominators of the prescribed finite root
coefficients; it can be \(1\) for integral scalar data.  Distinct admissible
primes have resultant \(\pm1\), and \(\pi_p(0)=1\), so in this prime
battery \(\Delta=|d|\); no further integer inversion is necessary.
For the resultant assertion, use \(\pi_p(A)=\Phi_p(-A)\): the
quotient of the products of \(\zeta_p^{rj}-1\) and
\(\zeta_p^j-1\), for \(1\le j<p\), is \(1\), since multiplication
by the distinct prime \(r\) permutes the nonzero residues modulo \(p\).
The ideals \((A^{M+b})\) and \((\pi_p)\) are pairwise comaximal over
\(R_{\mathcal P}[A]\).  Omit the disk ideal if \(M+b=0\).
Choose the disk residue of \(A^bz_\lambda^{\rm disk}\) modulo
\(A^{M+b}\), and the root residue \(A_p^b z_{\lambda,p}\) modulo
\(\pi_p\).  Finite CRT gives \(P_\lambda\in R_{\mathcal P}[A]\)
with all these residues.  Then
\[
 A^{-b}P_\lambda-z_\lambda^{\rm disk}
       \in A^M R_{\mathcal P}[[A]],\qquad
 (A^{-b}P_\lambda)(A_p)=z_{\lambda,p}.
\]
Inactive lines remain absent under quotient-first activation.  This
construction matches only the specified finite scalar data.  It supplies
neither an integral joint inverse-limit lift of arbitrary finite root
corrections nor compatibility between independently chosen batteries.
\end{proof}

\paragraph{Why the approximation domain is necessary.}
Let \(e_0\) be the unscaled empty skein.  The identity word and
\(A^{-1}e_0\), paired with the unit empty cotest, are allowed in the
localized core because \(A\in S_{\rm ev}\); their root tail is
\(A_p^{-1}\).  If the selected vacuum generator is \(A^{2b_0}e_0\),
the state has coefficient \(A^{-(2b_0+1)}\) in that chart.  For every
\(f\in\Z[A]\),
\[
 \operatorname{ord}_A(A^{-1}-f)=-1.
\]
The regular disk coordinate of an exact-intersection element cannot
remove this pole.  Thus finite support or a finite word does not imply
ordinary polynomial vector approximation on the full localized carrier.
Clearing the monomial and dividing it back gives the Laurent finite-battery
statement, not the ordinary polynomial conclusion.

\subsection{Split zero-handle stabilization}

Let \(I_g\) add a zero-colored handle and let \(P_g\) remove it.  They are
defined generically, at every reduced root-of-unity fiber, and on finite-core corrections.

\begin{theorem}[Split zero-handle state-space stabilization]
\label{p4:thm:zero-handle}
The maps \(I_g\) and \(P_g\) extend continuously to the joint handlebody
chambers and satisfy
\[
 P_gI_g=\id.
\]
The selected multiplier has only linear clearing loss.  Hence genus raising
is a split inclusion of state spaces in every finite genus.
\end{theorem}

\begin{proof}
 The split zero-handle maps are checked first on finite graph states, where the
tensor-unit and bubble identities give the retraction.  The zero-edge
factorial ratio has only linear clearing loss, so the maps are continuous in
each joint slope; density and Hausdorffness then extend the retraction to the
completed chambers, including the declared finite exceptional-root data.

The tensor-unit and bubble identities give \(P_gI_g=\id\) on finite graph
states.  The factorial ratio for a zero edge has an explicit linear bound,
so, for each output slope, an input slope absorbing that linear loss
makes both maps continuous.  Dense finite support and
Hausdorffness extend the identity to the completions, including finite
exceptional-root corrections.
\end{proof}

\begin{scopefirewall}[State-space versus scalar stabilization]
Theorem~\ref{p4:thm:zero-handle} is not by itself normalized Heegaard
stabilization.  It supplies the split state-space factor.  The scalar theorem
also requires both handlebody caps, the finite-root anomaly line, and closed
descent.  The closed-IHS cap interfaces are
Propositions~\ref{p4:prop:pure-habiro-vacuum} and
\ref{p4:prop:gns-operational-agreement}; normalized arbitrary-genus
Heegaard scalars and their Habiro descent are treated in
\cite[Theorems 5.8 and 5.13]{ClosedHeegaardDescentRadialZhat2026}.
\end{scopefirewall}

\section[Rootwise graph and theta endpoint]
{The rootwise graph and the canonical theta endpoint}
\label{p4:chap:root-rees-theta}

The strict rootwise/Rees module records a formal Rees coordinate together
with separately typed reduced-root coordinates.  This section constructs
their compatible finite-stage representatives and the theta endpoint, then
identifies the boundary of the construction.  The formal Rees reading here
is distinct from the disk coordinate of the marked boundary-module joint completion.

Keep a fixed marked handlebody and its finite boundary states in view.  A
finite-stage representative is one finite state before the reduced-root and
formal Rees readings are taken.  Rootwise saturation supplies the integral
fibers, the generic fixed-label trunk supplies the formal coordinate, and
strict closure selects pairs with these common finite-stage representatives.
Their compatibility records a common origin; it does not identify the
completed targets or evaluate the entire Rees completion.

The section first builds the finite-prime theta lattice and the generic
fixed-label trunk, then identifies the continuity obstruction that prevents
the full Rees completion from being root-valued.  It next characterizes the
strict graph of compatible finite-stage representatives and adjoins finite-support root data, before transporting
the result to the canonical theta endpoint.  The final Newton pullback records
the maximal two-sided domain on which the rootwise and Rees readings can be
combined; it does not enlarge either completion beyond that typed domain.

\subsection{Rootwise saturation in the theta chart}

Put
\[
 R=\Z[A,A^{-1}],\qquad \lambda=1+A,\qquad q=-A=1-\lambda,
 \qquad R^{\mathrm{ev}}=S_{\mathrm{ev}}^{-1}R,
\]
where \(S_{\mathrm{ev}}\) contains precisely the previously declared
eventually invertible cyclotomic factors and does not contain \(\lambda\).
Let
\[
 \mathcal R_{\lambda}=\varprojlim_N R^{\mathrm{ev}}/(\lambda^N).
\]
The factor \(\Phi_4(A)=A^2+1\) is inverted and is congruent to \(2\) modulo
\(\lambda\); hence \(2\) is a unit in \(\mathcal R_\lambda\).

Fix a finite genus \(g\), a lollipop spine \(L_g\), and a theta/ladder spine
\(\Gamma_g\) in the same handlebody.  At an odd prime \(p\ge5\), put
\[
 d_p=\frac{p-1}{2},\qquad \mathcal O_p=\Z[\zeta_p],\qquad h_p=1+A_p.
\]
For a stable small-lollipop label \(\alpha=(a,b,c)\), with trunk half-color
\(e\) and \(s_\alpha=\sum_i a_i\), define
\[
 \kappa_\alpha=\sum_i b_i+
 \left\lfloor\frac{s_\alpha-e}{2}\right\rfloor,
 \qquad
 \kappa_\alpha^\sharp=\sum_i b_i+
 \left\lceil\frac{s_\alpha+e}{2}\right\rceil,
 \qquad
 \nu_\alpha=\kappa_\alpha^\sharp-\kappa_\alpha.
\]
If \(w^L_{\alpha,p}\) is the saturated lollipop frame and
\(U_{\Gamma L,p}\in\operatorname{GL}(\mathcal O_p)\) is the actual
quotient-first endpoint matrix, put
\(w^\Gamma_{\alpha,p}=U_{\Gamma L,p}w^L_{\alpha,p}\).

The indices $\kappa_\alpha$ and $\kappa_\alpha^\sharp$ measure the primal
and dual denominator clearings, while $\nu_\alpha$ is the remaining gap.
The matrix $U_{\Gamma L,p}$ transports those clearings from the lollipop
frame to the theta chart.

\begin{theorem}[All-prime theta saturation]
\label{p4:thm:theta-saturation-rootwise}
For every fixed finite genus and every odd prime \(p\ge5\), the transported
numerator frame \(Q^\Gamma_{\alpha,p}=h_p^{\kappa_\alpha}
w^\Gamma_{\alpha,p}\) is an \(\mathcal O_p\)-basis of the native graph
lattice \(\mathcal G_{\Gamma,p}\), while
\(\{w^\Gamma_{\alpha,p}\}\) is an orthogonal basis of the invariant lattice
\(\mathcal S^+_{p,g}\).  There is an exact typed chain
\[
 \mathcal G_{\Gamma,p}\subset\mathcal S^+_{p,g}
 \subset(\mathcal S^+_{p,g})^\sharp
 \subset\mathcal G_{\Gamma,p}^\sharp,
\]
whose three successive diagonal profiles are respectively
\(\kappa_\alpha,\nu_\alpha,\kappa_\alpha\).  The full graph-pairing profile is
\[
 2\kappa_\alpha+\nu_\alpha
 =\kappa_\alpha+\kappa_\alpha^\sharp
 =2\sum_i b_i+s_\alpha.
\]
For the closed uncolored genus-two theta spine,
\(\nu_\alpha=0\) and
\(\kappa_\alpha=\kappa_\alpha^\sharp=b_1+b_2+a\); hence the invariant
lattice is the canonical self-dual midpoint.
\end{theorem}

\begin{proof}
 The argument first moves the rootwise lollipop frame into the theta frame by
a quotient-first unit matrix.  It then tracks the powers of \(h_p\) in the
numerator frame and in its pairing norm.  The resulting diagonal calculation
is what produces the three inclusions and the self-dual midpoint; no
prime-independent frame is being constructed.

The small-to-even reflection in the reduced root-of-unity quotient is a monomial
unit matrix.  A quotient-first Whitehead move between all-even frames has
only quantum integers of index below \(p\) in its retained denominators, so
it and its inverse lie in \(\operatorname{GL}(\mathcal O_p)\).  The lollipop
numerators are unitriangular in the graph frame and satisfy
\(Q_{\alpha,p}=h_p^{\kappa_\alpha}w_{\alpha,p}\).  Their orthogonal norms
are units times \(h_p^{\nu_\alpha}\).  Transport preserves the intrinsic
states and pairing, so all four lattices become diagonal in the displayed
frame.  Taking diagonal quotients gives the three profiles.  The identity
\(\kappa_\alpha+\kappa_\alpha^\sharp=2\sum_i b_i+s_\alpha\) gives the full
profile.  In closed genus two, \(e=0\), \(a_1=a_2=a\), and the middle
profile vanishes.
\end{proof}

The theorem is rootwise.  The active label set and the small/even reflection
depend on \(p\), so it does not manufacture one prime-independent generic
theta matrix.

\subsection{The cofinite generic trunk}

Write \(z_i=h v_i-2\), where \(h=1-q=\lambda\), and put
\[
 \beta_m(q)=\frac{2-q^m-q^{-m}}{1-q}.
\]

\begin{theorem}[Fixed-label generic saturated trunk]
\label{p4:thm:generic-saturated-trunk}
For every fixed stable label \(\alpha=(a,b,c)\), the frozen planar lollipop
banding has a vector in the unspecialized coefficient parameter
\[
 T_\alpha(A)=h^{-\lfloor(s_\alpha-e)/2\rfloor}g(a,0,c)
 \quad\text{over }R^{\mathrm{ev}},
\]
and a finite common column
\[
 W^L_\alpha(A)=T_\alpha(A)
 \prod_{i=1}^g\prod_{j=a_i}^{a_i+b_i-1}
 \bigl(v_i-\beta_{j+1}(q)\bigr).
\]
At every sufficiently large active prime this column specializes exactly to
\(w^L_{\alpha,p}\).  Exceptional active primes retain their separately
typed integral reductions.
\end{theorem}

\begin{proof}
 For one fixed label, the generic calculation is local: braid the bands,
expand the eyeglass and tripod projectors, and count the factors of
\(h=1-q\).  The finite set of denominators is harmless on the eventual
prime tail, and the last displayed factor records the remaining color
dependence.  This explains both the common column and the exceptional-prime
qualification.

The pairing-change braid on \(2a\) strands has permutation
\([1,2a,2,2a-1,\ldots,a,a+1]\), whose inversion number \(a(a-1)\) is even.
Jones--Wenzl absorption therefore contributes an even Laurent monomial in
the bracket square root, hence a Laurent monomial in \(q\).  Expanding the
color-two eyeglass and tripod projectors gives literal generic formulas
divisible by \(h\); the tripod identity is
\[
 z_{123}+[2]^{-1}(z_1z_{23}+z_2z_{13}+z_3z_{12})
 +2[2]^{-2}z_1z_2z_3.
\]
After \(z_I=hv_I-2\), it is divisible by \(h\).  The three-ball reduction
produces at least \(\lfloor(s_\alpha-e)/2\rfloor\) such pieces, proving the
declared trunk divisibility.  Only finitely many quantum integers and the
factor \(\Phi_{12}(q)\) occur for fixed \(\alpha\); they are units at every
sufficiently large active prime.  Finally,
\((z_i+q^{j+1}+q^{-j-1})/h=v_i-\beta_{j+1}(q)\), which gives the column.
\end{proof}

\subsection{Why the Rees completion is not a root-valued object}

\begin{theorem}[Obstruction to root specialization on the completed Rees source]
\label{p4:thm:rees-no-evaluation}
For each odd prime \(p\ge5\), no continuous homomorphism from all of
\(\mathcal R_\lambda\) to the reduced \(p\)-th coefficient field extends
\(A\mapsto A_p\).  This is false even with the \(h_p\)-adic topology on the
target.  Consequently neither the uniform Rees product nor its \(c_0\)
submodule has root specialization on every element.
\end{theorem}

\begin{proof}
 The proposed evaluation would have to send an element that is invertible in
the localized Rees ring to zero at the chosen admissible reduced root.  The explicit
series gives the independent topological obstruction: after substitution,
its terms fail to tend to zero in the target adic topology.  The failure is
therefore continuity of the ambient completion, not a missing formula.

The factor \(\Phi_{2p}(A)\) is in \(S_{\mathrm{ev}}\), because it fails at
only the \(p\)-th reduced root-of-unity fiber.  It is therefore a unit in
\(\mathcal R_\lambda\), but any extension of \(A\mapsto A_p\) would send it
to zero.  There is also a topological obstruction.  Since
\(\Phi_{2p}(-1)=p\), the element \(p\) is a unit in the localized completion,
so
\[
 \sum_{m\ge0}p^{-m^2}\lambda^m\in\mathcal R_\lambda.
\]
Under the formal substitution \(\lambda=h_p\), its \(m\)-th term has
\(h_p\)-valuation \(m-(p-1)m^2\to-\infty\).  The terms do not tend to zero.
\end{proof}

This theorem forces a graph of compatible finite-stage representatives rather than an evaluation
map.

\subsection{The strict common rootwise/Rees module}

Let \(\Lambda_g^{\mathrm{st}}\) be the stable label set and let
\(\mathfrak P(\alpha)\) be the cofinite set of primes at which \(\alpha\) is
active.  Let \(R_\alpha^{\mathrm{act}}\subset R^{\mathrm{ev}}\) consist of
fractions having a reduced denominator that is a unit at every incidence
\((\alpha,p)\) with \(p\in\mathfrak P(\alpha)\), and put
\[
 \mathcal A_g^{\mathrm{fin}}
 =\bigoplus_{\alpha\in\Lambda_g^{\mathrm{st}}}
 R_\alpha^{\mathrm{act}}e_\alpha.
\]
Define
\[
 \mathscr P^0_{\lambda,g}=c_0(\Lambda_g^{\mathrm{st}},\mathcal R_\lambda),
 \qquad
 \mathscr R_g^+=\prod_{p\ge5}\mathcal S^+_{p,g},
\]
where the first factor has the uniform \(\lambda\)-adic topology and the
second is a product of discrete finite modules.  For finite \(x=(x_\alpha)\),
set
\[
 j_L(x)=\left(
 (\operatorname{Taylor}_\lambda x_\alpha)_\alpha,
 \left(\sum_{\alpha\in\Lambda_{g,p}}
 \operatorname{Ev}_p(x_\alpha)w^L_{\alpha,p}\right)_{p\ge5}
 \right).
\]

\begin{definition}[Strict saturated rootwise/Rees module]
\label{p4:def:strict-root-rees-carrier}
The strict lollipop module is
\[
 \mathscr C^{\mathrm{sat}}_{L,g}
 =\overline{j_L(\mathcal A_g^{\mathrm{fin}})}
 \subset\mathscr P^0_{\lambda,g}\times\mathscr R_g^+.
\]
\end{definition}

\begin{theorem}[Characterization by compatible finite-stage representatives]
\label{p4:thm:common-approximant-carrier}
The module is complete and Hausdorff, and its finite common states are
dense.  Enumerate the odd primes \(p_1,p_2,\ldots\).  A pair
\((x,(X_p)_p)\) belongs to the module exactly when, for every \(N\), one
finite \(a_N\in\mathcal A_g^{\mathrm{fin}}\) satisfies
\[
 \operatorname{Taylor}_\lambda(a_N)-x
 \in\lambda^N\mathscr P^0_{\lambda,g},
 \qquad
 (j_L(a_N))_{p_j}=X_{p_j}\quad(1\le j\le N).
\]
The Rees projection
\[
 \operatorname{pr}_\lambda:
 \mathscr C^{\mathrm{sat}}_{L,g}\longrightarrow
 \mathscr P^0_{\lambda,g},\qquad
 (x,(X_p)_p)\longmapsto x,
\]
is injective.  Thus the module is the graph of a uniquely determined
root family over the proper submodule
\(\operatorname{pr}_\lambda(\mathscr C^{\mathrm{sat}}_{L,g})\); it is a
proper submodule of the ambient product and contains no independent
root-product summand.
\end{theorem}

\begin{proof}
 The module is defined as the closure of finite states, so membership is
tested by a finite-stage representative that matches a prescribed Rees precision and a
finite list of root coordinates.  If the Rees coordinate vanishes, the
activation-safe denominator condition forces every root coordinate into
arbitrarily high \(h_p\)-power.  Krull intersection then removes the
apparently independent root component.

Both ambient factors are complete and Hausdorff, and the \(c_0\) condition is
closed.  Their basic neighborhoods are precisely a uniform Rees congruence
and finitely many exact discrete-root conditions, proving the approximant
criterion.  For injectivity, suppose the Rees coordinate is zero.  Fix \(p\)
and \(N\).  A compatible finite-stage representative has coefficients in
\(\lambda^N\mathcal R_\lambda\cap R^{\mathrm{ev}}\).  Activation-safe
denominators are prime to \(\lambda\), so Gauss's lemma gives
\[
 \lambda^N\mathcal R_\lambda\cap R^{\mathrm{ev}}
 =\lambda^N R^{\mathrm{ev}}.
\]
Its root-fiber coefficient is therefore divisible by \(h_p^N\).  Since the
\(w^L_{\alpha,p}\) are an \(\mathcal O_p\)-basis,
\(X_p\in h_p^N\mathcal S^+_{p,g}\) for every \(N\).  Krull intersection in
the finite free module forces \(X_p=0\), for every \(p\).
Hence \(\operatorname{pr}_\lambda\) is injective.  The ambient root product
is nonzero, so a pair \((0,(Y_p)_p)\) with some \(Y_p\ne0\) belongs to the
ambient product but not to the module.  This proves properness and the
absence of an independent root-product summand.
\end{proof}

\begin{theorem}[Finite-prime-support data must be adjoined after closure]
\label{p4:thm:finite-defects-after-closure}
Let \(\mathscr D_g^+=\bigoplus_{p\ge5}\mathcal S^+_{p,g}\) with the discrete
topology.  The correct extension is the external direct sum
\[
 \mathscr B^{\mathrm{sat}}_{L,g}
 =\mathscr C^{\mathrm{sat}}_{L,g}\oplus(\mathscr D_g^+)^{\mathrm{disc}}.
\]
It is complete and Hausdorff and has an injective algebraic realization in
the Rees/\allowbreak root ambient object,
\[
 \rho\bigl((x,(X_p)_p),(d_p)_p\bigr)
   =\bigl(x,(X_p+d_p)_p\bigr).
\]
This realization is algebraic, not a topological embedding: the defect
summand is declared discrete, while its induced root-product topology is
nondiscrete.  If the finite-root corrections are inserted
before taking closure, their closure contains the whole independent root
product and destroys the common-origin condition.
\end{theorem}

\begin{proof}
 The closure module already controls the common-origin condition.  The
finite-root corrections are therefore adjoined as a separately declared
discrete direct sum, and the injective realization simply adds them to the
root coordinates.  Taking that correction before closure would erase the
distinction by filling the whole independent product.

If \(\rho((x,X),d)=0\), then \(x=0\).  Injectivity of the strict Rees
projection gives \(X=0\), after which \(d=0\); hence \(\rho\) is injective.
A discrete module and the strict rootwise/Rees module are complete Hausdorff, so their
external topological direct sum is complete Hausdorff.
The algebraic direct sum of the discrete reduced root-of-unity fibers is dense in their
product.  Placing it in the dense core before closure therefore produces
\(\{0\}\times\prod_p\mathcal S^+_{p,g}\).
\end{proof}

\subsection{Canonical theta transport}

Define \(j_\Gamma\) by applying \(U_{\Gamma L,p}\) only in the \(p\)-th
reduced-root coordinate, while retaining the same saturated-frame coefficient
chart in the Rees coordinate, and put
\(\mathscr C^{\mathrm{sat}}_{\Gamma,g}
=\overline{j_\Gamma(\mathcal A_g^{\mathrm{fin}})}\).

\begin{theorem}[Arbitrary-genus canonical theta endpoint]
\label{p4:thm:theta-root-rees-endpoint}
The map
\[
 \left(\id,\prod_{p\ge5}U_{\Gamma L,p}\right):
 \mathscr C^{\mathrm{sat}}_{L,g}\xrightarrow{\sim}
 \mathscr C^{\mathrm{sat}}_{\Gamma,g}
\]
is inverse bicontinuous, extends to the discrete defect summands, and is
independent of every quotient-first Whitehead factorization.  Sharp cotests
transport contragrediently.  In closed genus two the primal and sharp theta
endpoints have the self-dual midpoint identification.
\end{theorem}

\begin{proof}
 The canonical endpoint is obtained by transporting the saturated lollipop
frame through the quotient-first theta matrix and then taking the prescribed
closed uncolored specialization.  The rootwise diagonal profiles collapse
at the theta endpoint, while the earlier evaluation obstruction prevents the
same conclusion from being read as a global Rees evaluation.

Every root-specialized endpoint matrix is an isomorphism of a finite discrete
module, so their product is a homeomorphism.  It sends the finite lollipop
core exactly to the finite theta core and therefore sends one closure onto
the other.  Rootwise bigon, square, and pentagon identities give path
independence.  The inverse transpose gives the sharp statement; the
genus-two assertion is the case \(\nu_\alpha=0\) of
Theorem~\ref{p4:thm:theta-saturation-rootwise}.
\end{proof}

\begin{scopefirewall}[Theta is canonical but not prime-independent]
\label{p4:firewall:no-generic-theta-matrix}
The reduced-root state graph is the theta/ladder graph, with theta canonical in
genus two.  The Rees coordinate remains the transported saturated-frame
coefficient chart.  The theorem does not assert one generic theta transition
matrix specializing at every prime.
\end{scopefirewall}

\subsection{The maximal genus-one Newton pullback}

For genus one define
\[
 r_i(A)=\left(\frac{A^{2i+1}-A^{-2i-1}}{\lambda}\right)^2,
 \qquad
 W_n(A,v)=\prod_{i=0}^{n-1}
 (\lambda v^2-4v-\lambda r_i)
 =\sum_k t_{kn}(A)v^k.
\]

\begin{theorem}[Exact Newton matrix]
\label{p4:thm:exact-newton-matrix}
One has \(t_{kn}\ne0\) exactly for \(0\le k\le2n\), and throughout that
support
\[
 \operatorname{ord}_\lambda(t_{kn})=|k-n|,
 \qquad t_{nn}\equiv(-4)^n\pmod{\lambda^2}.
\]
After normalizing the diagonal by \((-4)^n\), the matrix is \(I+\mathsf N\) with
\(\mathsf N\) raising uniform \(\lambda\)-order.  It therefore has a Neumann inverse
on the localized uniform product and on its \(\lambda\)-adic \(c_0\)
submodule.  The older all-slope rapid bridge is not surjective: the unique
inverse Newton expansion of \(v\) has coefficients
\[
 u_n=\lambda^{-n}g[r_0,\ldots,r_n],\qquad
 \operatorname{ord}_\lambda(u_n)=n-1,
\]
where
\[
 g(y)=2\lambda^{-1}\!\left(1-\sqrt{1+\lambda^2y/4}\right),
\]
with nonintegral leading constants at infinitely many labels.
\end{theorem}

\begin{proof}
 The product expansion is organized by how far a coefficient lies from the
middle power of \(v\): each off-middle choice contributes one visible
\(\lambda\)-order, while the middle coefficient has no order-one correction.
After diagonal normalization this makes the Newton operator a uniformly
topologically nilpotent perturbation of the identity, so the inverse is a
Neumann series; interpolation of the displayed branch then identifies the
older rapid-tail obstruction.

In expanding \(W_n\), choose constant, linear, and quadratic terms.  The
unique term of smallest \(\lambda\)-order gives \(|k-n|\), and the diagonal
has no order-one correction.  Thus the normalized off-diagonal entries are
in \(\lambda\mathcal R_\lambda\), while diagonal corrections are in
\(\lambda^2\mathcal R_\lambda\), so the Neumann series converges uniformly.
Newton interpolation of the displayed branch \(g(y)\) gives the inverse.
Its leading coefficient is
\((-1)^n(2n-3)!!/(2^{3n-1}n!)\), which excludes the integral old rapid tail;
its disk order also has only one fixed quadratic slope rather than every
slope required there.
\end{proof}

At an admissible odd prime define the quotient-first monomial module
\[
 V_p=\mathcal O_p[v]/(Q_{d_p,p}(v)),\qquad
 Q_{d_p,p}(v)=\prod_{i=0}^{d_p-1}(v-\rho_{i,p}),
 \quad
 \rho_{i,p}=\frac{2-q_p^{i+1}-q_p^{-i-1}}{h_p}.
\]
Let \(\mathscr C_v^{\mathrm{base}}\) be its strict graph of compatible finite-stage representatives,
let \(\mathscr C_W=\mathscr C^{\mathrm{sat}}_{L,1}\), and let
\(T_{\mathrm{pair}}\) denote the Rees Newton transform together with the
finite quotient-first matrices.

\begin{proposition}[The full strict rootwise/Rees module is not Newton invariant]
\label{p4:prop:newton-full-invariance-no-go}
\[
 T_{\mathrm{pair}}(\mathscr C_W)
 \not\subset\mathscr C_v^{\mathrm{base}}.
\]
The obstruction occurs at \(p=5\), source label \(2\): the activation-safe
coefficient \(\Phi_{10}(A)^{-1}\) produces the target vacuum coefficient
\[
 \frac{t_{0,2}}{\Phi_{10}(A)}
 =\frac{144}{5}\lambda^2+O(\lambda^3),
\]
which cannot be the Taylor germ of an all-incidence-safe target coefficient.
\end{proposition}

\begin{proof}
 The no-go is detected at one inactive prime rather than by comparing whole
completed modules. An activation-safe source denominator is allowed to
produce the indicated \(5\)-adic pole at the inactive label, whereas a target
coefficient safe at every active incidence must be \(5\)-integral. The first
nonintegral Taylor coefficient therefore blocks the criterion for compatible
finite-stage representatives.

Label \(2\) is inactive at \(p=5\), so \(\Phi_{10}^{-1}e_2\) is allowed in
the source core.  Every target denominator must be a unit at \(p=5\), and
therefore every Taylor coefficient of an all-safe target fraction is
\(5\)-integral.  The coefficient \(144/5\) violates the target criterion for
compatible finite-stage representatives modulo \(\lambda^3\).
\end{proof}

\begin{theorem}[Maximal genus-one two-sided transform]
\label{p4:thm:maximal-newton-pullback}
Put
\[
 \mathscr C_W^T=\mathscr C_W\cap
 T_{\mathrm{pair}}^{-1}(\mathscr C_v^{\mathrm{base}}).
\]
Then \(\mathscr C_W^T\) is closed, complete, and Hausdorff, and
\[
 T_{\mathrm{pair}}:\mathscr C_W^T\xrightarrow{\sim}
 \mathscr C_v^{\mathrm{base}}
\]
is inverse bicontinuous.  This is maximal among submodules of
\(\mathscr C_W\) whose paired image lands in the monomial module.  Inverse
images of the finite target core are dense; finite-support source vectors
need not be dense in the pullback.
\end{theorem}

\begin{proof}
 The admissible two-sided object is cut out before inversion by the pullback
condition. On the dense finite target core, divided-difference formulas give
finite Newton rows whose active-incidence denominators are units; truncations
then converge in the Rees \(c_0\) topology and stabilize in each finite
quotient. Density and closedness extend this finite-stage inverse to the
maximal module.

Closedness and maximality follow from the defining pullback.  For a target
monomial \(c v^k\), the inverse row-\(n\) coefficient is
\(\lambda^{-n}(g^k)[r_0,\ldots,r_n]\).  Divided-difference denominators are
products of node differences that are units at every active incidence, and
the numerator contains the required \(\lambda^n\) before reduction.  Finite
truncations therefore belong to the source finite core, converge uniformly
in Rees \(c_0\), and become exact in the \(p\)-th quotient once all its
active rows have appeared.  The compatible finite-stage representative criterion puts the full
inverse of the dense finite target core in \(\mathscr C_W\).  Continuity and
closedness extend this to the whole target module.
\end{proof}

\begin{proposition}[Completed padding no-go]
\label{p4:prop:completed-padding-no-go}
For a finite monomial vector, quotient-first reduction differs from
active-zero padding at only finitely many primes and is repaired by the
discrete defect summand.  There exists, however, a \(c_0\) common vector
whose discrepancy is nonzero at every prime in an infinite sequence.
Hence finite-support root data do not produce a completed padded isomorphism.
\end{proposition}

\begin{proof}
 Finite monomials have only finitely many primes at which their quotient
degree reaches the root-admissibility cutoff, so their padding discrepancy has finite
prime support. The completed witness chooses a new cutoff at each prime and uses
earlier cyclotomic factors to freeze earlier coordinates; this turns the same
finite-support root discrepancy into an infinite-support sequence, beyond the
discrete finite-support root repair.

For \(v^k\), a discrepancy can occur only when \(k\ge d_p\), hence at
finitely many primes.  For the completed witness enumerate \(p_j\), set
\(k_j=d_{p_j}\), and take coefficients
\(\lambda^j\prod_{i<j}\Phi_{2p_i}(A)\).  Later terms vanish exactly at each
earlier root, so the quotient-first coordinates stabilize, but at \(p_j\)
the \(j\)-th inactive monomial has a nonzero reduction modulo
\(Q_{d_{p_j},p_j}\).  The discrepancies therefore have infinite support.
\end{proof}

\begin{scopefirewall}[Boundary of the strict rootwise/Rees module]
\label{p4:firewall:strict-carrier-boundary}
The results above do not give root evaluation on \(\mathcal R_\lambda\), a
disk or Habiro value on the completed module, a prime-independent generic
theta matrix, arbitrary nonhandlebody mapping-class operators, an anomaly
descent, or a closed Heegaard scalar.  The next section constructs the exact
genus-one image modules of the Hopf-pairing maps and primitive caps; the following
section treats the perturbative and operational closed comparisons.
For the arbitrary-genus normalized Heegaard scalar obtained by contracting
finite-root data before Habiro descent, see
\cite[Theorems 5.8 and 5.13]{ClosedHeegaardDescentRadialZhat2026}.
\end{scopefirewall}

\section[Hopf-pairing maps and single-S boundary]
{Hopf-pairing images, primitive caps, and the
single-\texorpdfstring{\(S\)}{S} boundary}
\label{p4:chap:hopf-riesz-single-s}

This section constructs the permitted pairing-image and cap outputs, then
tests which scalar agreements admit a state-level comparison.

Figure~\ref{p4b:fig:one-holed-torus-running} is the genus-one instance to
keep in view: the maps in this section act on the reduced root-of-unity fiber, and
the primitive caps contract that fiber only after the pairing-induced map has
been typed.  Neither operation reverses the finite-stage arrows in the
figure.

This section separates four objects which have similar finite-root formulas
but different mathematical types:
\[
\begin{array}{c}
\text{a strict common rootwise/Rees state},\\
\text{an honest line-valued root-product state},\\
\text{a scalar obtained only after link-functional contraction},\\
\text{a generic boundary state over a fraction field}.
\end{array}
\]
Only the first three occur here, and they are never identified.  The source
constructions are organized below by the operation they support: transport,
closed contraction, or a boundary-level single-\(S\) test.

Half-Smith transport preserves the coefficient vector while keeping the
normalization line separate.  The maximal Newton-compatible pullback makes
these typed maps available on closed images.  The two primitive caps then
select coefficient zero and identify the common scalar graph, into which the
Habiro ring supplies finite-stage representatives with compatible formal and
root/cap readings.  The normalized single-S color is tested after
contraction, while the honest line-valued root state is kept separate.  The
final no-go results and the exact AS0 radical mark which state-level
comparisons fail and which finite quotient statement remains available.

\subsection{Coefficient-preserving Hopf-pairing frames}

Fix an odd prime \(p\ge5\), put \(d_p=(p-1)/2\), and write
\[
 \mathcal O_p=\Z[A_p],\qquad \lambda_p=1+A_p,\qquad
 \Lambda_p=\operatorname{diag}(1,\lambda_p,\ldots,\lambda_p^{d_p-1}).
\]
The exact Smith factorization in Newton coordinates and Hopf square are
\[
 H_pC_p=L_p\Lambda_p^2,\qquad
 C_p,L_p\in\operatorname{GL}_{d_p}(\mathcal O_p),
 \qquad H_p^2=\delta_p I.
\]
Let \(\mathbf d_p\) generate the normalization line with
\(\mathbf d_p^2=\delta_p\), and put
\(\mathbf d_p^\vee=\mathbf d_p^{-1}\).  Define
\[
 w_{n,p}=\lambda_p^{-n}C_pe_n,\qquad
 g_{n,p}=\lambda_p^nL_pe_n,\qquad
 f_{n,p}=\mathbf d_p^\vee g_{n,p}.
\]
The first frame spans the saturated source \(\mathcal S_p^+\); the other
two span the lowered-Hopf and raised, line-valued output lattices.
Here \(C_p,L_p\) are the explicit polynomial matrices of
Section~\ref{p4:chap:smith-newton}, and their GM comparison is
\eqref{p4:eq:selected-frame-transition}.  The division by
\(\lambda_p^n\) belongs to the invariant saturation.  The factor
\(\mathbf d_p^\vee\) belongs to the inverse dimension line and is
retained separately.

\begin{lemma}[Half-Smith transport]
\label{p4:lem:half-smith-transport}
\[
 H_pw_{n,p}=g_{n,p},\qquad
 \boldsymbol S_p^+w_{n,p}=f_{n,p},\qquad
 \boldsymbol S_p^+=\mathbf d_p^\vee H_p.
\]
Thus both arrows preserve the coefficient vector in their displayed typed
frames.  The oppositely oriented cylinder
\(\boldsymbol S_p^-:f_{n,p}\mapsto w_{n,p}\) is the inverse after line
contraction.
\end{lemma}

\begin{proof}
 The Smith factorization is used as a frame change: the inverse diagonal
factor clears the source frame, the Hopf matrix produces the integral target
frame, and the normalization line supplies the oppositely typed inverse.
Thus coefficient preservation is a statement in the displayed frames, not an
untyped identification of the two cylinders.

Multiply \(H_pC_p=L_p\Lambda_p^2\) on the right by
\(\Lambda_p^{-1}\).  Its \(n\)-th column is the first identity; the second
is obtained by the separately typed line generator.  Finally,
\((\mathbf d_p^\vee)^2H_p^2=1\).
\end{proof}

Let \(\mathscr C_W^T\) be the maximal Newton-compatible pullback of
Theorem~\ref{p4:thm:maximal-newton-pullback}.  On its formal coefficient
copy the following arrows preserve coefficients; on its \(p\)-th root
coordinate they apply \(H_p\) and \(\boldsymbol S_p^+\).  Denote the paired
maps by \(\mathcal H_{\mathrm{pair}}\) and
\(\mathcal S_{\mathrm{pair}}^+\), and define
\[
 \mathscr C_H^T=\mathcal H_{\mathrm{pair}}(\mathscr C_W^T),
 \qquad
 \mathscr C_S^T=\mathcal S_{\mathrm{pair}}^+(\mathscr C_W^T).
\]

\begin{theorem}[Strict images of the Hopf-pairing maps]
\label{p4:thm:strict-hopf-riesz-carrier}
The carriers \(\mathscr C_H^T\) and \(\mathscr C_S^T\) are closed,
complete, and Hausdorff, and
\[
 \mathcal H_{\mathrm{pair}}:\mathscr C_W^T\xrightarrow{\sim}\mathscr C_H^T,
 \qquad
 \mathcal S_{\mathrm{pair}}^+:\mathscr C_W^T\xrightarrow{\sim}\mathscr C_S^T
\]
are inverse bicontinuous isomorphisms onto their images.  The second inverse
is the oppositely oriented typed cylinder, not an untyped reuse of the same
matrix.

Moreover, with \(T_{\mathrm{pair}}\) from the preceding section,
\[
 \mathcal S_{\mathrm{mix}}
 =\mathcal S_{\mathrm{pair}}^+T_{\mathrm{pair}}^{-1}:
 \mathscr C_v^{\mathrm{base}}\xrightarrow{\sim}\mathscr C_S^T
\]
is bicontinuous.  The compatible triple graph
\[
 \{(u,T_{\mathrm{pair}}u,\mathcal S_{\mathrm{pair}}^+u):
 u\in\mathscr C_W^T\}
\]
is maximal among graphs with source in the full strict Newton carrier and
monomial coordinate in \(\mathscr C_v^{\mathrm{base}}\).
\end{theorem}

\begin{proof}
 The two Hopf-pairing maps are first checked on the displayed integral frames,
where the half-Smith factors cancel coefficientwise.  Their ambient product
maps then transport the closed Newton-compatible pullback to closed images.
The mixed map is the same comparison composed with the previously fixed
Newton identification; no new rootwise choice is made at this stage.

The root maps send an integral basis to an integral basis by
Lemma~\ref{p4:lem:half-smith-transport}; the formal map is the identity
between typed coefficient copies.  Their ambient product maps are therefore
homeomorphisms.  They transport the closed, complete pullback
\(\mathscr C_W^T\) to closed, complete images.  The mixed arrow is the
composition with the already proved Newton isomorphism.  A source point has
an admissible monomial coordinate exactly when it belongs to
\(T_{\mathrm{pair}}^{-1}(\mathscr C_v^{\mathrm{base}})
=\mathscr C_W^T\), which proves maximality.
\end{proof}

\subsection{Primitive caps and the vacuum pair}

Let \(y_p=e_0^{\mathsf T}\), define the complementary cap
\(h_p=y_pH_p\), and define the identity-double cap by the line-valued row
\(\widehat y_p=\mathbf d_py_p\).  Let
\(R^{\mathrm{all}}\subset R^{\mathrm{ev}}\) be the subring of fractions
whose reduced denominators are units at every declared admissible reduced root.  Let
\[
 \mathscr C_{\mathrm{sc}}
 =\overline{\{(\operatorname{Taylor}_\lambda c,
       (\operatorname{Ev}_p c)_p):c\in R^{\mathrm{all}}\}}
 \subset\mathcal R_\lambda\times\prod_{p\ge5}\mathcal O_p
\]
be the rank-one graph of compatible formal and root/cap readings.  It is not the evaluation graph of
all \(\mathcal R_\lambda\).

\begin{theorem}[Primitive two-cap vacuum]
\label{p4:thm:primitive-two-cap-vacuum}
For all active \(n\),
\[
 h_p(w_{n,p})=\delta_{n0},\qquad
 \widehat y_p(f_{n,p})=\delta_{n0}.
\]
The paired caps extend continuously to
\[
 h_W:\mathscr C_W^T\to\mathscr C_{\mathrm{sc}},\qquad
 \widehat y_S:\mathscr C_S^T\to\mathscr C_{\mathrm{sc}},
\]
and obey
\[
 \widehat y_S\mathcal S_{\mathrm{pair}}^+=h_W,\qquad
 h_W\mathcal S_{\mathrm{pair}}^-=\widehat y_S.
\]
The vacua
\[
 \Omega_p^+=w_{0,p}=e_0,\qquad
 \Omega_p^-=\mathbf d_p^\vee H_pe_0
\]
are exchanged by the typed \(S\)-cylinder and both declared caps have value
one.  After positive root-fiber trivialization,
\[
 S_{00,p}=D_p^{-1},\qquad (D_py_p)(\Omega_p^+)=D_p.
\]
The second displayed value remains normalization-line-valued.
\end{theorem}

\begin{proof}
 The two caps both select the zeroth vector in their respective typed frames.
The graph of compatible formal and root/cap readings makes that coefficient compatible between the
formal and finite-root coordinates, and continuity extends the finite
calculation to the closed carriers.  The scalar \(S_{00}\) value appears only
after the positive root-fiber trivialization of the normalization line.

The constructed zeroth column \(C_pe_0=e_0\) and row
\(e_0^TL_p=e_0^T\) fix
\(y_pL_p\Lambda_p=e_0^{\mathsf T}\).  Hence
\[
 y_pH_pC_p\Lambda_p^{-1}=e_0^{\mathsf T},
 \qquad
 \mathbf d_py_p(\mathbf d_p^\vee L_p\Lambda_p)=e_0^{\mathsf T}.
\]
On formal coefficients the caps select label zero.  On finite-stage representatives
with compatible formal and root/cap readings that coefficient lies in the all-incidence-safe ring, so the
values land in \(\mathscr C_{\mathrm{sc}}\); continuity extends the caps to
the closures.  Since \(H_{p,00}=1\), the \(S_{00}\) formulas follow.
\end{proof}

In the monomial chart the cap has a particularly useful closed formula.

\begin{theorem}[Common monomial cap]
\label{p4:thm:common-monomial-cap}
\leavevmode\newline
For a finite monomial vector \(Y=\sum_kc_kv^k\),
\[
 \varepsilon_v(Y)=\sum_kc_k\left(\frac{\lambda}{A}\right)^k
\]
is the zeroth Newton coefficient of \(T_{\mathrm{pair}}^{-1}Y\).  It extends
uniquely to a continuous map
\(\mathscr C_v^{\mathrm{base}}\to\mathscr C_{\mathrm{sc}}\).  Formally it is
the convergent series above; physically it evaluates the already formed
finite quotient class at
\[
 v=\rho_{0,p}=1-q_p^{-1}=\frac{\lambda_p}{A_p}.
\]
No completed formal series is evaluated termwise at a root.
\end{theorem}

\begin{proof}
 The row-zero inverse divided difference supplies the powers of
\(\lambda/A\), and their positive \(\lambda\)-order controls convergence on
the truncation-dense coefficient module.  At an admissible reduced root,
evaluation is performed only on the finite quotient.  Agreement on the dense
finite common core then extends the formal and root-specialized cap maps to
the common closure.

The row-zero inverse divided difference is
\(\eta_0^k\), where
\(\eta_0=(A+A^{-1}+2)/(1+A)=\lambda/A\).  Its positive
\(\lambda\)-order gives uniform convergence and continuity on \(c_0\).
At an admissible reduced root, \(\rho_{0,p}\) is a root of the quotient polynomial,
so evaluation is well defined on the finite quotient.  The two maps agree
on the dense finite common core and therefore extend uniquely to its
closure.
\end{proof}

\subsection{The Habiro ring inside the scalar graph}

Let
\[
 \widehat{\Z[q]}_{\mathrm H}
 =\varprojlim_N\Z[q]/((q)_N),\qquad
 (q)_N=\prod_{j=1}^N(1-q^j),
\]
with \(q=-A\) and \(\lambda=1-q\).

\begin{theorem}[Habiro-to-common scalar embedding]
\label{p4:thm:habiro-common-embedding}
The map
\[
 j_{\mathrm H}(f)=
 \left(\iota_\lambda(f),
       (\operatorname{Ev}_{q_p}f)_{p\ge5}\right)
\]
is a continuous injective ring homomorphism
\(\widehat{\Z[q]}_{\mathrm H}\to\mathscr C_{\mathrm{sc}}\).  For every
requested Taylor order and finite set of primes, one polynomial
representative supplies both approximations.
\end{theorem}

\begin{proof}
Modulo \((q)_m\), choose a polynomial representative \(a_m(q)\).  Since
\((q)_m=\lambda^m u_m(\lambda)\), its Taylor error has order at least \(m\).
If a root has order at most \(m\), one factor of \((q)_m\) vanishes there,
so the same representative is exact at that root.  Taking \(m\) larger than
the requested Taylor order and all selected root orders gives the required
finite-stage representative.  Habiro's injective Taylor theorem makes \(j_{\mathrm H}\)
injective.
\end{proof}

For \(N\ge1\), define the shell polynomial
\[
 g_N(q)=\frac{\prod_{j=N+1}^{2N+1}(q^j-1)}{q-1}.
\]
It has exact \(\lambda\)-order \(N\), is divisible by \((q)_N\), and
vanishes at a primitive \(p\)-th root once \(N\ge(p-1)/2\).  The exact
leading term is
\[
 g_N(1-\lambda)=(-1)^N\frac{(2N+1)!}{N!}\lambda^N
 +O(\lambda^{N+1}).
\]

The literal finite approximants used below arise from Habiro's uniform
positive twist color on a surgery link.  We therefore isolate the class of
integral homology spheres admitting an algebraically split all-$(-1)$-framed
presentation before stating the approximation theorem.

\begin{definition}[All-negative Hoste sector]
\label{p4:def:all-negative-hoste-sector}
An all-negative admissible presentation is an algebraically split link
\(L^-\subset S^3\) with every framing \(-1\).  Its linking matrix is
\(-I\), and its surgery manifold is an integral homology sphere.  This
sector consists only of manifolds admitting such a presentation.
\end{definition}

Let \(\omega_{+,<N}\) be Habiro's positive twist color truncated before
label \(N\), and set
\[
 \mathscr B_N(L^-)=J_{L^0}(\omega_{+,<N},\ldots,\omega_{+,<N}).
\]

\begin{theorem}[Negative Hoste scalar and literal approximants]
\label{p4:thm:negative-hoste-scalar}
For an all-negative presentation of \(M\), the polynomials \(\mathscr B_N(L^-)\)
converge in the Habiro ring to \(J_M\), and
\[
 \mathscr C_-(M)=j_{\mathrm H}(J_M)\in\mathscr C_{\mathrm{sc}}
\]
is independent of that presentation.  The same \(\mathscr B_N\) obey
\[
 \iota_\lambda(J_M-\mathscr B_N)\in\lambda^N\Z[[\lambda]]
\]
and is exactly equal to the \(p\)-th root value once
\(N\ge(p-1)/2\).  Its two coordinates are the Ohtsuki series and the odd
WRT values.
\end{theorem}

\begin{proof}
 The Hoste truncation is controlled by its successive shell difference.  Link
divisibility places each new term in a shell that has both the required
Taylor order and the required finite-root vanishing; the twist formula then
identifies the limit with the presentation-independent Habiro scalar.

Multilinearity writes \(\mathscr B_{N+1}-\mathscr B_N\) as a sum of colored-link terms whose
largest filtration label is \(N\).  Habiro's colored-link divisibility\newline
puts every term in \(g_N(q)\Z[q,q^{-1}]\).  The shell facts above make the
sequence cyclotomic Cauchy, give exact Taylor order \(N\), and kill every
omitted shell at the \(p\)-th root after \(N\ge(p-1)/2\).  Habiro's twist
formula identifies the limit with his surgery definition of \(J_M\);
presentation independence and the Ohtsuki/WRT coordinate statements are
his unified-invariant theorems.
\end{proof}

\subsection{Normalized single-\texorpdfstring{\(S\)}{S} colors and scalar
contraction}

Keep the bracket variable \(\widetilde A\), its square \(a\), and Habiro's
variable \(q_{\mathrm H}\) distinct:
\[
 v=a=\widetilde A^2,\qquad q_{\mathrm H}=\widetilde A^4=v^2.
\]
Write \(\{s\}_v=v^s-v^{-s}\) and
\(\{n\}_v!=\prod_{s=1}^n\{s\}_v\).
At order \(\kappa\ge3\), freeze
\[
 \begin{gathered}
 \widetilde A_{\kappa}=-e^{\pi i/(2\kappa)},\qquad
 \alpha_{\kappa}=e^{\pi i/(2\kappa)}=-\widetilde A_{\kappa},\qquad\\
 q_{\mathrm H,\kappa}=e^{2\pi i/\kappa},\qquad
 \xi_{\kappa}=e^{3\pi i(\kappa-2)/(4\kappa)}.
 \end{gathered}
\]
The sign ensures that Habiro's twist specializes to the frozen \(T_{\kappa}\).
Let \(S_{\kappa}=D_{\kappa}^{-1}\Pi_{\kappa}\), let \(h_{\kappa}\) be the signed zero-framed cap, and
let
\[
 F_{\epsilon,\kappa}=\sum_j\Delta_{j,\kappa}^2\theta_{j,\kappa}^{\epsilon}
 =D_{\kappa}\xi_{\kappa}^\epsilon.
\]

\begin{proposition}[Anomaly-corrected single-\(S\) color]
\label{p4:prop:normalized-single-s-colour}
For \(\epsilon=\pm1\),
\[
 \boldsymbol\Omega_{\kappa,\epsilon}
 =\frac{T_{\kappa}^{-\epsilon}\boldsymbol\Omega_{\kappa}}{F_{-\epsilon,\kappa}}
 =\xi_{\kappa}^\epsilon T_{\kappa}^{-\epsilon}S_{\kappa}e_0,
 \qquad
 h_{\kappa}\boldsymbol\Omega_{\kappa,\epsilon}=1.
\]
The anomaly factor \(\xi_{\kappa}^\epsilon\) remains root-specific; only the total
dimension has canceled.
\end{proposition}

\begin{proof}
 The signed dimension column identifies the unnormalized modular color as
\(D_\kappa S_\kappa e_0\).  The Gauss-sum ratio supplies the root-specific
anomaly factor, while the signed cap identity fixes the normalization so that
the resulting color contracts to one.

The first column of \(\Pi_{\kappa}\) is the signed dimension vector, so
\(\boldsymbol\Omega_{\kappa}=D_{\kappa}S_{\kappa}e_0\).  The Gauss identities give
\(D_{\kappa}/F_{-\epsilon,\kappa}=\xi_{\kappa}^\epsilon\).  The cap identity is the definition
of the normalizing Gauss denominator.
\end{proof}

Put
\[
 E_{\kappa}=\Q(\alpha_{\kappa},\zeta_8),\qquad
 W_{\kappa}=\bigoplus_{j=0}^{\kappa-2}E_{\kappa}f_j,
\]
and let \(\operatorname{Ev}_{\kappa}\) denote Habiro's regular root evaluation
\(q_{\mathrm H}^{1/4}\mapsto\alpha_{\kappa}\), followed by scalar extension to
\(E_{\kappa}\).  A \emph{regular test color} is a finite \(E_{\kappa}\)-linear
combination of rep\-resentation-ring colors whose lifted scalar
denominators do not vanish at \(\alpha_{\kappa}\).  On one distinguished
component of an algebraically split, zero-framed link, intersect the
kernels of the functionals obtained by putting arbitrary regular test
colors on all remaining components.  Denote the resulting \(E_{\kappa}\)-linear
radical and quotient by
\[
 \mathcal N_{\kappa}^{\mathrm{AS}},\qquad
 \mathcal Q_{\kappa}^{\mathrm{AS}}=W_{\kappa}/\mathcal N_{\kappa}^{\mathrm{AS}}.
\]

\begin{theorem}[Functional single-\(S\) equality]
\label{p4:thm:functional-single-s-equality}
Habiro's truncated twist color \(\overline\omega_{\kappa,\epsilon}\) and the
normalized modular color have the same class:
\[
 [\overline\omega_{\kappa,\epsilon}]_{\mathrm{AS}}
 =[\xi_{\kappa}^\epsilon T_{\kappa}^{-\epsilon}S_{\kappa}e_0]_{\mathrm{AS}}.
\]
They are not equal as vectors for any \(\kappa\ge3\).
\end{theorem}

\begin{proof}
 The equality is tested only after applying all declared algebraically split
link functionals, so it is a quotient statement.  Habiro's comparison lemma
puts the difference in the resulting radical, while the last supported basis
coefficient separates the two vectors before quotienting.  This is the local
model for the later distinction between scalar contraction and state equality.

Habiro's algebraically split comparison lemma says that every declared
link functional has the same value on the two colors, which is exactly
membership of their difference in \(\mathcal N_{\kappa}^{\mathrm{AS}}\).  Vector
equality fails by support: the truncated color is supported through
\(\lfloor(\kappa-2)/2\rfloor\), whereas the normalized full color has a nonzero
coefficient at \(f_{\kappa-2}\).
\end{proof}

For an odd prime \(p\), let
\(\sigma_p(\zeta_p)=\zeta_p^{(p+1)/2}=q_p^{\mathrm{com}}\).

\begin{theorem}[Contracted anomaly-corrected single-\(S\) formula]
\label{p4:thm:contracted-single-s-formula}
If \(M=S^3_{L^-}\) is in the all-negative Hoste sector, then
\[
 \sigma_p^{-1}\!\left(\operatorname{pr}_p\mathscr C_-(M)\right)
 =J_{L^0}^{(p)}
 \bigl(\xi_pT_p^{-1}S_pe_0,\ldots,\xi_pT_p^{-1}S_pe_0\bigr)
 =\tau_{\zeta_p}(M).
\]
Equivalently, \(\sigma_p\) may be applied after the complete scalar
contraction to recover the root-specialized common-root coordinate.  It is not
applied to an uncontracted state.
\end{theorem}

\begin{proof}
 First contract the integral Habiro scalar, where Galois naturality is
available.  At an admissible reduced root, Habiro divisibility truncates each twist
color; the functional single-\(S\) equality can then be applied component by
component, and the finite-root surgery formula identifies the final scalar.
The Galois operation is consequently post-contraction, not a transport of an
uncontracted boundary state.

The common scalar coordinate is
\(\operatorname{Ev}_{q_p^{\mathrm{com}}}J_M\).  Integral coefficients give
Galois naturality of the already contracted Habiro evaluation.  At
\(\zeta_p\), Habiro divisibility truncates every twist color.  Replace the
components successively using
Theorem~\ref{p4:thm:functional-single-s-equality}; after every replacement
the remaining colors are still valid test colors.  Habiro's finite-root
surgery formula identifies the final contraction with \(\tau_{\zeta_p}(M)\).
\end{proof}

\subsection{The honest line-valued root state}

For an odd prime \(p\ge5\), put
\[
 \widetilde A_p=-e^{\pi i/(2p)},\qquad
 E_p^{\mathrm{sk}}=\Q(\widetilde A_p)=\Q(\zeta_{4p}),\qquad
 E_p^{\mathrm{an}}=E_p^{\mathrm{sk}}(\zeta_8),\qquad
 \xi_p=\zeta_8^{-1}\widetilde A_p^{-3}.
\]
Let
\[
 W_p^{\mathrm F}=\bigoplus_{j=0}^{p-2}E_p^{\mathrm{sk}}f_j,\qquad
 V_p^{\mathrm E}=\bigoplus_{a=0}^{(p-3)/2}E_p^{\mathrm{sk}}e_a,
 \qquad e_a=f_{2a}.
\]
Let
\[
 \mathcal N_p^{\mathrm F}=E_p^{\mathrm{sk}}d_p^{\mathrm F},\qquad
 \mathcal N_p^{\mathrm E}=E_p^{\mathrm{sk}}d_p^{\mathrm E}
\]
be the full and even total-dimension lines.  Their chosen quadratic
trivializations satisfy
\((D_p^{\mathrm F})^2=2(D_p^{\mathrm E})^2\).  Introduce the square-root
line
\(\mathcal R_p=E_p^{\mathrm{sk}}r_p\), with
\(r_p^{\otimes2}\mapsto2\), and the anomaly line
\(\mathcal A_p=E_p^{\mathrm{sk}}\eta_p\), whose base change to
\(E_p^{\mathrm{an}}\) sends \(\eta_p\mapsto\xi_p\).  The total-dimension
identity is retained as the line isomorphism
\[
 \phi_{N,p}:\mathcal N_p^{\mathrm F}
 \xrightarrow{\sim}\mathcal R_p\otimes\mathcal N_p^{\mathrm E},
 \qquad
 d_p^{\mathrm F}\longmapsto r_p\otimes d_p^{\mathrm E}.
\]

Define the split parity map
\[
 \iota_p:V_p^{\mathrm E}\longrightarrow W_p^{\mathrm F},\qquad
 \iota_p(e_a)=f_{2a}+i^{-p}f_{p-2-2a}.
\]
Even-coordinate projection is its left inverse.  Dualizing
\(\phi_{N,p}\), define the typed split injection
\[
 \mathcal J_p
 =\operatorname{id}_{\mathcal A_p}\otimes\phi_{N,p}^{\vee}\otimes\iota_p:
 \mathcal A_p\otimes\mathcal R_p^\vee
 \otimes(\mathcal N_p^{\mathrm E})^\vee\otimes V_p^{\mathrm E}
 \longrightarrow
 \mathcal A_p\otimes(\mathcal N_p^{\mathrm F})^\vee
 \otimes W_p^{\mathrm F}.
\]

\begin{theorem}[Exact rootwise parity bridge]
\label{p4:thm:line-valued-parity-bridge}
Let
\[
 u_p^{\mathrm E,+}
 =\eta_p\otimes r_p^\vee\otimes(d_p^{\mathrm E})^\vee
   \otimes(T_p^{\mathrm E})^{-1}H_pe_0
\]
and
\[
 u_p^{\mathrm F,+}
 =\eta_p\otimes(d_p^{\mathrm F})^\vee
   \otimes(T_p^{\mathrm F})^{-1}\Pi_pe_0.
\]
Then
\[
 \mathcal J_p(u_p^{\mathrm E,+})=u_p^{\mathrm F,+}.
\]
After line trivialization, the full state is
\(\xi_p(T_p^{\mathrm F})^{-1}S_p^{\mathrm F}e_0\).
The product \(\prod_{p\ge5}u_p^{\mathrm F,+}\) is an honest point of the
complete Hausdorff product of finite line-valued root spaces.
\end{theorem}

\begin{proof}
 The parity injection is checked on the simple-current pair of labels, whose
sign and phase give the second coefficient in the split vector.  The
normalization-line isomorphism supplies the missing square-root factor, and
the continuous left inverses make the product of finite root states a genuine
point of the product space.

For the simple current \(J(j)=p-2-j\),
\[
 \Delta_{J(j)}=-\Delta_j,\qquad
 \frac{\theta_{J(j)}^{-1}\Delta_{J(j)}}
      {\theta_j^{-1}\Delta_j}=(-1)^ji^{-p}.
\]
For \(j=2a\) this is exactly the second coefficient in \(\iota_p(e_a)\).
The normalization-line factors agree because the full total dimension is
\(\sqrt2\) times the even total dimension.  Products of the split maps have
continuous left inverses, so the product state is well defined and has
closed image.
\end{proof}

The primitive \(SO(3)\) cap of the even state has residual value
\(\xi_p/\sqrt2\) in its anomaly/square-root line.  The scalar-primitive full
link-functional cap uses the blow-up Gauss contraction.  They are different
typed caps.

\subsection{Three exact state-level no-gos}

\begin{theorem}[No state-natural scalar Galois transport]
\label{p4:thm:galois-state-no-go}
There is no all-prime family of invertible
\(\sigma_p\)-semilinear intertwiners between the standard and frozen
common-root even twists, even up to a central scalar.
\end{theorem}

\begin{proof}
 It is enough to compare the smallest declared prime: scalar Galois transport
changes the unordered eigenvalue ratios, while a central factor changes all
eigenvalues together and cannot change those ratios.  The first-prime spectral
contradiction therefore rules out an all-prime state intertwiner.

At \(p=5\), the spectrum after scalar Galois transport is
\(\{1,\zeta_5\}\), whereas the frozen twist spectrum is
\(\{1,\zeta_5^2\}\).  Their characteristic polynomials differ.  Even after
central rescaling, the unordered eigenvalue-ratio sets
\(\{\zeta_5^{\pm1}\}\) and \(\{\zeta_5^{\pm2}\}\) are disjoint.
\end{proof}

\begin{theorem}[No strict common longitude-twist vacuum]
\label{p4:thm:single-s-c0-no-go}
For either longitude-twist sign and every family of central root units
\(c_p\), the root family \(c_p\omega_{p,\pm}\) is not the root component of
a point of the strict genus-one rootwise/Rees module.  Consequently the
anomaly-corrected even single-\(S\) state has no lift to the maximal
image module of the Hopf-pairing map.
\end{theorem}

\begin{proof}
 The strict rootwise/Rees module requires eventual divisibility in the formal Newton
coordinate, but the last active root-admissible label has a rootwise unit
coefficient.  Comparing those two statements at the maximal active label
gives the contradiction, and central root units cannot change divisibility.

In the saturated Newton frame, the coefficient of the last active label
\(n=(p-3)/2\) is a \(\lambda_p\)-adic unit for either twist sign: modulo \(\lambda_p\),
the GM and Newton bases differ by diagonal units, and every twist coefficient
has denominator congruent to \(-2\).  If a strict common lift existed, its
formal \(c_0\) coordinate would be divisible by \(\lambda\) at all sufficiently
large labels.  The exact compatible finite-stage representative criterion would then make the
last active root-fiber coefficient divisible by \(\lambda_p\), contradicting its
unit value.  Central root units cannot alter this contradiction.
\end{proof}

\begin{corollary}[Hereditary arbitrary-genus obstruction]
\label{p4:cor:single-s-hereditary-no-go}
Fix \(g\ge2\).  Any proposed common carrier admitting a continuous
tensor-local primitive-cap reduction to the existing genus-one target
cannot contain
\[
 u_p^{\mathrm E,+}\otimes\mathbf1_p^{\otimes(g-1)}
\]
as an all-prime common state.
\end{corollary}

\begin{proof}
Contract the last \(g-1\) primitive vacua.  Their caps are one, so a
hypothetical lift would give the forbidden genus-one lift of
Theorem~\ref{p4:thm:single-s-c0-no-go}.
\end{proof}

This is a no-go for the present strict \(c_0\) architecture, not for
arbitrary genus itself.

\subsection{The exact AS0 radical}

Let \(p_n=\operatorname{Ev}_{\kappa}(P'_n)\), \(k=\kappa-2\), and
\(d_{\kappa}=\lfloor k/2\rfloor\).  For \(0\le n\le k\), the factorial
denominator in \(P'_n\) is nonzero at \(\alpha_{\kappa}\), so \(p_n\in W_{\kappa}\) is
well defined.

\begin{lemma}[Specialized \(P'\)-basis]
\label{p4:lem:specialized-p-prime-basis}
The vectors \(p_0,\ldots,p_k\) form an \(E_{\kappa}\)-basis of \(W_{\kappa}\).
\end{lemma}

\begin{proof}
Both \(P_n\) and \(V_n\) are monic of degree \(n\) in \(V_1\), so their
transition matrix is triangular with diagonal one.  Dividing \(P_n\) by
the nonzero specialized factorial preserves triangularity and leaves a
nonzero diagonal.
\end{proof}

\begin{theorem}[Exact AS0 radical and failure of MCG descent]
\label{p4:thm:exact-as0-radical}
For every \(\kappa\ge3\),
\[
 \mathcal N_{\kappa}^{\mathrm{AS}}
 =\operatorname{Span}_{E_{\kappa}}\{p_{d_{\kappa}+1},\ldots,p_k\},
 \qquad
 \dim\mathcal Q_{\kappa}^{\mathrm{AS}}=\left\lfloor\frac{\kappa}{2}\right\rfloor.
\]
Equivalently, in the representation gauge,
\[
 \mathcal N_{\kappa}^{\mathrm{AS}}
 =\operatorname{Span}_{E_{\kappa}}\{V_{k-j}-V_j:0\le j<k-j\}.
\]
This radical is preserved by neither the full modular \(S\) matrix nor the
full twist \(T\).  Hence \(\mathcal Q_{\kappa}^{\mathrm{AS}}\) is a contracted
link-functional quotient, not a torus state quotient.
\end{theorem}

\paragraph{Divisibility, Borromean detection, and gauge symmetry.}
The radical computation has two directions.  Habiro divisibility kills the
high specialized \(P'\)-basis vectors under every regular test color, while
Borromean tests detect the low coordinates.  Symmetry under
\(j\mapsto\kappa-j\) gives the representation-gauge generators, and explicit
\(S\)- and \(T\)-images supply witnesses that the contracted radical is not a
torus-state subspace.

\begin{proof}
\emph{High indices vanish.}
Fix \(n>d_{\kappa}\).  Expand each regular test color generically as a finite
linear combination of \(V_m\)'s, then use Habiro's generic identity
\[
 V_m=\sum_{a=0}^m
 \begin{bmatrix}m+a+1\\2a+1\end{bmatrix}_{v}\{a\}_v!\,P'_a .
\]
Habiro's colored-link divisibility applies to the resulting integral
generic colored-Jones expression: up to a Laurent unit it is divisible by
\[
 G_h(q)=\frac{\prod_{s=h+1}^{2h+1}(q^s-1)}{q-1},
\]
where \(h\ge n\) is the maximum \(P'\)-index.  If \(h<\kappa\), then
\(h+1\le \kappa\le2h+1\); if \(h\ge \kappa\), the interval of \(h+1\) consecutive
integers contains a multiple of \(\kappa\).  Thus
\(\operatorname{Ev}_{\kappa}(G_h)=0\).  The original test denominators are root
units, so every declared functional kills \(p_n\).  This argument
specializes the divisible integral expression, not any individual high
\(P'_a\), whose factorial denominator may vanish.

\emph{Low coordinates are detected.}
Conversely, the Borromean rings with the regular colors \(p_i,p_i\) give
\[
 J_{\mathrm{Bor}}(P'_i,P'_i,P'_n)=\delta_{in}\lambda_i,
 \qquad
 \lambda_i=(-1)^i
 \frac{\prod_{s=i+1}^{2i+1}(v^s-v^{-s})}{v-v^{-1}},
\]
and \(\operatorname{Ev}_{\kappa}(\lambda_i)\ne0\) for \(i\le d_{\kappa}\).  Expanding a
radical vector in the basis of
Lemma~\ref{p4:lem:specialized-p-prime-basis}, these tests force all its
coefficients through \(d_{\kappa}\) to vanish.  This proves the first equality and
the dimension formula.

\emph{Representation-gauge generators.}
The specialized coefficients of \(P'_i\) in \(V_j\) are invariant under
\(j\mapsto k-j\) for \(i\le d_{\kappa}\), since
\(\{\kappa-r\}=\{r\}\).  Hence every \(V_{k-j}-V_j\) belongs to the radical;
one relation per nontrivial orbit is independent, and their number equals
the radical dimension, proving the second equality.

\emph{Failure of \(S\)- and \(T\)-stability.}
For failure of \(S\)-stability, put \(r_0=V_k-V_0\).  Up to a nonzero
common scalar,
\[
 (Sr_0)_i=\bigl((-1)^i-1\bigr)
 \sin\!\left(\frac{(i+1)\pi}{\kappa}\right).
\]
The orbit containing \(V_1\) gives a nonzero quotient coordinate for odd
\(\kappa\), for even \(\kappa\ge6\), and at \(\kappa=4\); the same formula gives a
nonzero quotient class at \(\kappa=3\).  Thus \(Sr_0\) is not radical.  For
\(T\),
\[
 [T(V_{k-j}-V_j)]=(\theta_{k-j}-\theta_j)[V_j],
 \qquad
 \frac{\theta_{k-j}}{\theta_j}
 =\exp\!\left(\frac{\pi i(\kappa-2-2j)}2\right).
\]
Take \(j=0\), except when \(\kappa\equiv2\pmod4\), where \(j=1\) is an allowed
nontrivial orbit for \(\kappa\ge6\) and the ratio is \(-1\).  The quotient class
is nonzero in every case, so the radical is not \(T\)-stable.
\end{proof}

The resulting quotient records exactly the closed link functionals used to
test the colors.  Its failure to be preserved by $S$ and $T$ is therefore a
failure of torus-state transport, not a failure of the contracted scalar
functional; the latter remains a separate closed observable with its own cap.

\begin{scopefirewall}[Regular-color specialization]
\label{p4:firewall:regular-colour-specialization}
The inclusion proof above does not specialize arbitrary high
\(P'_a\) coefficientwise: its factorial denominator can vanish at a
\(\kappa\)-th root.  It first forms Habiro's integral generic colored-Jones
expression, uses its \(G_h(q)\)-divisibility, and only then specializes.
This is why the other link components are restricted to regular test
colors.
\end{scopefirewall}

\begin{scopefirewall}[State, scalar, and generic targets]
\label{p4:firewall:state-scalar-generic}
The line-valued root-product single-\(S\) state exists.  Its contracted
all-negative Hoste scalar exists and lies in the common Habiro graph.  The
same state does not lie in the strict rootwise/Rees \(c_0\) module, and scalar
Galois transport is not state-natural.  None of these statements constructs
or obstructs the later fraction-field generic stated-skein state: that is a
different carrier with a cap defined only after geometric closure.
\end{scopefirewall}

\section{Perturbative, Taylor, and operational boundary layers}
\label{p4:ch:lmo-taylor-operational}

Fix a marked cobordism and cut it at the boundary where its state is read.
Recapping produces a closed composite and a scalar coefficient.  Such
coefficients can agree across boundary theories even when their state
objects differ.  We therefore construct the perturbative/Taylor and
operational Habiro branches separately and compare them on the geometric
closed composites for which the stated theorem supplies a map.

This section assembles three boundary theories that have the same closed
integer-homology-sphere coefficients but genuinely different state objects.
The perturbative layer is the Cheptea--Habiro--Massuyeau (CHM) LMO functor
with chamber markings.  Its scalar quotient gives a rational Taylor-germ
theory at the point $Q=1$.  Independently, geometric cups and caps generate
an integral Habiro-valued operational envelope.  The comparison theorem is
coefficientwise on geometric composites; it is not an identification of the
two state modules.

The earlier lollipop coordinates, rootwise chambers, and quotient towers
do not supply maps between these state spaces.  The common closed-output
test therefore provides the comparison used here, while each boundary state
and cotest space retains its own definition.

Throughout this section we write $Q$ for the quantum variable used in the
Habiro ring and put
\[
 u=Q-1,\qquad Q=e^h.
\]
The letter $q$ in CHM's phrase ``$q$-cobordism'' denotes a
parenthesization and is unrelated to $Q$.

The comparison fixes the same geometric composite in both theories.
Chamber markings cancel in its LMO closure, and the closed scalar bridge
identifies its perturbative coefficients with the Habiro Taylor series.
Geometric sewing in the operational construction reaches the same Habiro
element.  The boundary quotients retain their separate tests: all
diagrammatic cotests on the Taylor side, and geometric cotests on the
operational side.  Coefficient agreement on the closed composite therefore
supplies the stated comparison without identifying those radical quotients.

\subsection{The chambered LMO local system}
\label{p4:sec:lmo-chambers}

Let $F_g$ be the oriented genus-$g$ surface with one boundary component,
$H_g=H_1(F_g;\Z)$, and let $L_g\subset H_g$ be the standard primitive
integral Lagrangian.  Write
\[
 \Gamma_g=\pi_0\operatorname{Homeo}^+(F_g,\partial F_g),\qquad
 P_g=\{s\in\Gamma_g:s_*L_g=L_g\}.
\]
The homological action of $\Gamma_g$ is onto
$\operatorname{Sp}(H_g)$ \cite{BCK}, and every primitive integral
Lagrangian is the image of $L_g$.  For such a Lagrangian $A$, set
\[
 R_A=\{r\in\Gamma_g:r_*L_g=A\};
\]
this is a nonempty right $P_g$-torsor.

The normalized CHM functor is
\[
 \widetilde Z:\mathbf{LCob}_q\longrightarrow{}^{ts}\!\mathcal A,
\]
where the target is the degree-completed category of top-substantial Jacobi
diagrams and composition is contraction of matching colors.  In the CHM
composition convention, $kh=k\circ h$ and
$C(kh)=C(k)\circ C(h)$ for mapping cylinders.  The skeletal operator
$\widetilde Z(C(s))$ is defined precisely when $s_*L_g=L_g$.

Choose markings $r_A\in R_A$, with $r_{L_g}=1$.  If
$h:A\to hA$ is an arrow in the action groupoid
$\operatorname{Lag}_{\Z}(H_g)\rtimes\Gamma_g$, define
\begin{equation}
 K_r(h;A)=
 \widetilde Z\!\left(C(r_{hA}^{-1}hr_A)\right).
 \label{p4:eq:lmo-chamber-operator}
\end{equation}

\begin{theorem}[Chambered LMO transport]
\label{p4:thm:lmo-chamber-transport}
For every genus, the operators \eqref{p4:eq:lmo-chamber-operator} obey
\[
 K_r(kh;A)=K_r(k;hA)\circ K_r(h;A).
\]
If $r'_A=r_As_A$ with $s_A\in P_g$ and
$G_A=\widetilde Z(C(s_A))$, then
\begin{equation}
 K_{r'}(h;A)=G_{hA}^{-1}K_r(h;A)G_A.
 \label{p4:eq:lmo-gauge}
\end{equation}
Consequently the intrinsic object is a mapping-class-equivariant local
system, not a preferred family of matrices in one fixed diagram space.
\end{theorem}

\begin{proof}
 The marking \(r_A\) moves each groupoid arrow back to the fixed Lagrangian
where the skeletal CHM operator is defined.  For a composite arrow, the
middle markings cancel, so functoriality gives the stated composition order.
Changing the markings inserts a stabilizer operator at each endpoint; these
operators appear contragrediently and produce the displayed gauge law.

The conjugated word $r_{hA}^{-1}hr_A$ preserves $L_g$, so the CHM domain
criterion makes \eqref{p4:eq:lmo-chamber-operator} legal.  For composable
arrows the two middle markings cancel:
\[
 r_{khA}^{-1}khr_A
 =(r_{khA}^{-1}kr_{hA})(r_{hA}^{-1}hr_A).
\]
The mapping-cylinder homomorphism and CHM functoriality preserve this
order.  Replacing $r_A$ by $r_As_A$ gives
$s_{hA}^{-1}(r_{hA}^{-1}hr_A)s_A$, proving
\eqref{p4:eq:lmo-gauge}.  Successive changes multiply in the same order,
so the gauge maps satisfy the cocycle law.
\end{proof}

Put
\[
 V_g={} ^{ts}\!\mathcal A(0,g),\qquad
 W_g={} ^{ts}\!\mathcal A(g,0).
\]
The $P_g$-actions are
$x\mapsto\widetilde Z(C(s))\circ x$ and
$y\mapsto y\circ\widetilde Z(C(s))^{-1}$.  Hence
\[
 \mathscr V_A=R_A\times_{P_g}V_g,\qquad
 \mathscr W_A=R_A\times_{P_g}W_g
\]
carry canonical transports $h_*[r,z]=[hr,z]$.  Their contraction
\[
 \langle[r,y],[r,x]\rangle_A=y\circ x
\]
is well defined because state and cotest gauges cancel contragrediently.
No assertion is made that $W_g$ is the full algebraic dual of $V_g$.

\subsection{Geometric caps and the closed scalar triangle}
\label{p4:sec:lmo-closed-triangle}

Let
\[
 X:0\to(F_g,A),\qquad M:(F_g,A)\to(F_f,B),\qquad
 Y:(F_f,B)\to0
\]
be fixed geometric Lagrangian cobordisms.  In chamber markings, their
coordinates are obtained by inserting the marking cylinder and its inverse
at each internal boundary.

\begin{theorem}[Fixed geometric closure]
\label{p4:thm:lmo-fixed-closure}
The chamber coordinates satisfy
\begin{equation}
 y_t\circ m_{t,r}\circ x_r
 =\widetilde Z(Y\circ M\circ X)
 =\Omega\!\left(\widehat{Y\circ M\circ X}\right),
 \label{p4:eq:lmo-fixed-closure}
\end{equation}
where the hat denotes oriented recapping and $\Omega$ is the normalized
closed LMO invariant.  The contraction is independent of $r,t$.  With the
recursive parenthesization $w_{g+1}=(w_g\,\bullet)$, tensoring the triple by
the CHM cup--identity--cap pair leaves the closed value unchanged.
\end{theorem}

\begin{proof}
 The inserted marking cylinders cancel inside the composite, leaving the
closed geometric cobordism.  Recapping identifies its CHM value with the
closed invariant, while the three endpoint gauge factors cancel in the
contraction.  The cup--identity--cap statement is the same cancellation
after stabilization.

Functoriality cancels the two inserted marking-cylinder pairs before
applying $\widetilde Z$, proving the first equality.  The composite is a
$0\to0$ integral Lagrangian cobordism, hence an integral homology cube;
the CHM recapping theorem gives the second equality.  Under a marking
change the three coordinates acquire respectively
$G_A^{-1}$, $G_B^{-1}(-)G_A$, and $(-)G_B$, so every factor cancels.
Finally CHM tensor functoriality and
$\widetilde Z(\eta)=\widetilde Z(\epsilon)=\varnothing$ prove the explicit
canceling-pair statement.
\end{proof}

A homological Lagrangian does not determine a disk system or a cap.
Theorem~\ref{p4:thm:lmo-fixed-closure} is therefore a theorem for fixed
geometric morphisms, not for a bare triple of Lagrangian subgroups.

Let $\mathcal D=\mathcal A(\varnothing)$ be the completed algebra of closed
Jacobi diagrams.  Freeze the trace form
$\kappa(x,y)=\operatorname{tr}_{\C^2}(xy)$ on $\mathfrak{sl}_2$ and the
completed weight system
\[
 \widehat W_{\mathfrak{sl}_2}^{\mathrm{tr}}:\mathcal D\to\Q[[h]],
 \qquad
 \widehat W_{\mathfrak{sl}_2}^{\mathrm{tr}}(\theta)=12h.
\]
Let
\[
 \operatorname{Exp}_1:\Q[[u]]\xrightarrow{\sim}\Q[[h]],
 \qquad f(u)\longmapsto f(e^h-1).
\]

\begin{theorem}[Closed LMO--Ohtsuki--Habiro bridge]
\label{p4:thm:lmo-habiro-closed-bridge}
For every oriented integer homology sphere $N$,
\begin{equation}
 \widehat W_{\mathfrak{sl}_2}^{\mathrm{tr}}(\Omega(N))
 =\tau^{\mathfrak{sl}_2}(N)
 =\operatorname{Exp}_1(\tau^O(N))
 =\operatorname{Exp}_1(\iota_1(J_N))
 \quad\text{in }\Q[[h]].
 \label{p4:eq:closed-scalar-triangle}
\end{equation}
In particular,
$\operatorname{Exp}_1^{-1}\widehat W(\Omega(N))=\iota_1(J_N)$ in
$\Z[[u]]$.
\end{theorem}

\begin{proof}
 The weight system first turns the closed Jacobi-diagram value into the
perturbative scalar series.  The Kuriya--Lê--Ohtsuki and Habiro comparison
results then identify that series in exponential coordinates.  Every step is
performed after closing the cobordism, which is why the conclusion is a
scalar equality and not an inverse statement about boundary diagrams.

The trace form has root length squared $2$ and sends the theta graph to
$12h$, matching the Kuriya--L\^e--Ohtsuki normalization.\newline Their theorem
identifies the weighted LMO invariant with the arithmetic projective
$\mathfrak{sl}_2$ perturbative series.  On integer homology spheres, at odd
levels, the Kirby--Melvin sector and Habiro's normalized WRT invariant give
the same scalar.  Degreewise uniqueness of the arithmetic expansion then
identifies the perturbative series with the exponential-coordinate Ohtsuki
series.  Habiro's Taylor theorem gives
$\tau^O(N)=\iota_1(J_N)$, and his Taylor map is injective.  These are
equalities of closed scalars; no inverse diagram weight system is used.
\end{proof}

The first-order checksum is
\[
 \widehat W(\Omega(N))=1+6\lambda(N)h+O(h^2),
\]
so changing $Q=e^h$ to $e^{-h}$, reversing the theta cyclic order, or
changing the trace normalization would already violate
\eqref{p4:eq:closed-scalar-triangle}.

\subsection{The rational Taylor boundary functor}
\label{p4:sec:taylor-boundary}

Set
\[
 \phi_{\mathrm T}=
 \operatorname{Exp}_1^{-1}\circ
 \widehat W_{\mathfrak{sl}_2}^{\mathrm{tr}}:
 \mathcal D\longrightarrow\Q[[u]].
\]
The map is onto: a continuous linear section sends
$\sum a_dh^d$ to $\sum a_d12^{-d}\theta^{\sqcup d}$.  Thus the scalar
quotient is rational, not integral.

For the standard genus-$g$ object define
\[
 \beta_g(y,x)=\phi_{\mathrm T}(y\circ x),
 \qquad y\in W_g,\ x\in V_g.
\]
Let $\mathcal R_R^{\mathrm T}(g)$ and
$\mathcal R_L^{\mathrm T}(g)$ be the right and left radicals, and put
\begin{equation}
 V_g^{\mathrm T}=V_g/\mathcal R_R^{\mathrm T}(g),\qquad
 W_g^{\mathrm T}=W_g/\mathcal R_L^{\mathrm T}(g).
 \label{p4:eq:taylor-radicals}
\end{equation}

\begin{theorem}[Taylor radical boundary theory]
\label{p4:thm:taylor-boundary}
The radicals in \eqref{p4:eq:taylor-radicals} are closed.  The quotient
spaces are complete Hausdorff topological $\Q[[u]]$-modules in their
quotient diagram-degree topologies, are $u$-adically separated, and carry
a pairing separating in both variables.  Every Lagrangian cobordism
$C:g\to f$ induces continuous covariant and contravariant maps
\[
 T_C[x]=[\widetilde Z(C)\circ x],\qquad
 T_C^\vee[y]=[y\circ\widetilde Z(C)]
\]
with exact adjoint sewing
\[
 \overline\beta_f(y,T_Cx)=\overline\beta_g(T_C^\vee y,x).
\]
These quotients descend to the primitive-Lagrangian chamber local system
and obey the gauge law \eqref{p4:eq:lmo-gauge}.
\end{theorem}

\begin{proof}
 The radicals are kernels of continuous tests, so they survive passage to
the quotient.  Diagram contraction preserves them on both sides, and the
intersection of all powers of \(u\) removes any residual divisible class.
The resulting maps therefore sew adjointly while retaining the chamber
gauge action.

Each radical is an intersection of kernels of continuous coefficient
functionals, hence closed.  Diagram spaces are products of finite
dimensional homogeneous pieces; quotienting by a closed subspace preserves
completeness and Hausdorffness.  The central closed-diagram action factors
through $\mathcal D/\ker\phi_{\mathrm T}\cong\Q[[u]]$.  If a quotient
state is divisible by every power of $u$, pairing it against every cotest
gives a series in $\bigcap_Nu^N\Q[[u]]=0$; separation then kills the state.
Associativity of diagram contraction proves adjoint sewing and preservation
of both radicals.  The $P_g$-invariance of the radicals allows the same
associated-torsor construction as in
Theorem~\ref{p4:thm:lmo-chamber-transport}.
\end{proof}

No perfectness, finite generation, projectivity, or equality of the
diagram-degree and $u$-adic topologies is implied.

\subsection{The operational Habiro envelope}
\label{p4:sec:operational-envelope}

Let
\[
 \mathscr H=\varprojlim_n
 \Z[Q]/\bigl((Q;Q)_n\bigr),\qquad
 (Q;Q)_n=\prod_{j=1}^n(1-Q^j),
\]
and let $\mathfrak I_n$ be the kernel of its $n$th quotient map.  For an
arbitrary-Lagrangian object $S$, form the restricted completions
\begin{align}
 \widehat{\mathcal P}(S)
 &=\varprojlim_n\bigoplus_{[X]\in\operatorname{Hom}(0,S)}
   (\mathscr H/\mathfrak I_n)[X],\notag\\
 \widehat{\mathcal P}^{\mathrm{ct}}(S)
 &=\varprojlim_n\bigoplus_{[Y]\in\operatorname{Hom}(S,0)}
   (\mathscr H/\mathfrak I_n)[Y].
 \label{p4:eq:operational-completions}
\end{align}
Thus a coefficient family may have growing support, but at every
cyclotomic stage its support is finite.  These are not unrestricted
products over geometric generators.

For geometric $X:0\to S$ and $Y:S\to0$, define
\begin{equation}
 \mathcal B_S([Y],[X])=J_{\widehat{Y\circ X}}\in\mathscr H.
 \label{p4:eq:operational-pairing}
\end{equation}
Stagewise finite sums extend this uniquely to a continuous pairing on
\eqref{p4:eq:operational-completions}.  Let $\mathcal R_R(S)$ and
$\mathcal R_L(S)$ be its right and left radicals.  Quotient by these closed
radicals and denote the resulting modules by
$\overline{\mathcal P}(S)$ and
$\overline{\mathcal P}^{\mathrm{ct}}(S)$.

\begin{theorem}[Operational Habiro sewing and universality]
\label{p4:thm:operational-habiro}
For every $M:S\to T$, geometric composition induces continuous maps
\[
 M_*[X]=[M\circ X],\qquad M^*[Y]=[Y\circ M]
\]
on the restricted completions and on their radical quotients.  They obey
\begin{equation}
 \mathcal B_T(Y,M_*X)=\mathcal B_S(M^*Y,X).
 \label{p4:eq:operational-sewing}
\end{equation}
The quotient pairing is separating; both modules are nonzero, complete
Hausdorff cyclotomic modules with faithful $\mathscr H$-action.

Moreover, let
\[
 q_R:\widehat{\mathcal P}(S)\twoheadrightarrow Q_R,
 \qquad
 q_L:\widehat{\mathcal P}^{\mathrm{ct}}(S)\twoheadrightarrow Q_L
\]
be continuous quotient maps to complete Hausdorff $\mathscr H$-modules.  If
a continuous pairing
\[
 \gamma:Q_L\times Q_R\longrightarrow\mathscr H
\]
is separating and factors the completed operational pairing for every
$x\in\widehat{\mathcal P}(S)$ and
$y\in\widehat{\mathcal P}^{\mathrm{ct}}(S)$,
\begin{equation}
 \mathcal B_S(y,x)=\gamma(q_Ly,q_Rx),
 \label{p4:eq:operational-universal-factorization}
\end{equation}
then
\[
 \ker q_R=\mathcal R_R(S),\qquad
 \ker q_L=\mathcal R_L(S).
\]
Hence the operational construction is universal among continuous separated
quotient realizations of the already prescribed completed closed pairing.
\end{theorem}

\begin{proof}
Modulo $\mathfrak I_n$ every input is a finite sum, so composition and the
pairing are finite and compatible with transition maps.  On generators both
sides of \eqref{p4:eq:operational-sewing} are literally
$J_{\widehat{Y\circ M\circ X}}$; continuity extends the identity.  It also
shows that both radicals are functorially preserved.  Complementary standard
cup and cap generators pair to $J_{S^3}=1$, proving nontriviality and
faithfulness.  For the universal property, if $x\in\ker q_R$, then
\eqref{p4:eq:operational-universal-factorization} makes $x$ pair to zero
against every cotest, so $x\in\mathcal R_R(S)$.  Conversely, if
$x\in\mathcal R_R(S)$, surjectivity of $q_L$ makes $q_Rx$ pair to zero
against every element of $Q_L$; separation forces $q_Rx=0$.  The left-hand
argument is symmetric, and the first isomorphism theorem gives uniqueness.
\end{proof}

\subsection{The exact coefficient comparison}
\label{p4:sec:taylor-operational-comparison}

\begin{theorem}[Geometric Taylor--Habiro comparison]
\label{p4:thm:taylor-habiro-coefficient}
For every fixed geometric triple $X,M,Y$, let
$N=\widehat{Y\circ M\circ X}$.  In any chamber markings,
\begin{align}
 \widehat W(y_t\circ m_{t,r}\circ x_r)
 &=\operatorname{Exp}_1(\iota_1(J_N)),
 \label{p4:eq:geometric-h-comparison}\\
 \overline\beta_f([y_t],[m_{t,r}\circ x_r])
 &=\iota_1(J_N)\in\Z[[u]]\subset\Q[[u]].
 \label{p4:eq:geometric-u-comparison}
\end{align}
At every root of unity $\xi$,
\[
 \operatorname{ev}_\xi\mathcal B_T([Y],M_*[X])
 =\tau_\xi(N).
\]
The explicit tensor canceling pair preserves $J_N$.
\end{theorem}

\begin{proof}
 Evaluate the perturbative and operational constructions on the same fixed
geometric composite.  The closed-scalar triangle identifies their
coefficient at every degree, and the finite-stage sewing maps are compatible
with that identification.  The comparison is consequently coefficientwise
on closed composites; it does not identify the two boundary quotients.

The marking cylinders cancel, so the diagrammatic contraction is
$\Omega(N)$ by Theorem~\ref{p4:thm:lmo-fixed-closure}.  Apply the closed
scalar bridge, then $\operatorname{Exp}_1^{-1}$, to obtain the first two
identities.  Habiro's all-root theorem gives the evaluation identity.
For stabilization, the LMO functor sends the added cup and cap to the empty
diagram, so the two closed LMO invariants agree.  Injectivity of both
$\operatorname{Exp}_1$ and Habiro's Taylor map forces equality of the two
Habiro elements.
\end{proof}

\begin{scopefirewall}[The two radical quotients are not identified]
\label{p4:firewall:taylor-operational}
The Taylor radical is tested by every diagrammatic cotest, whereas the
operational radical is tested only by geometric cotests.  No density theorem
identifies those test families.  Therefore
Theorem~\ref{p4:thm:taylor-habiro-coefficient} does not descend to a map in
either direction between the completed operational quotient and the Taylor
radical quotient.  It is an exact agreement on their common geometric
coefficient domain.
\end{scopefirewall}

\begin{scopefirewall}[Mandatory perturbative and operational nonclaims]
\label{p4:firewall:lmo-operational-nonclaims}
Nothing in this section constructs a generic stated-skein state module, a
root evaluation of an arbitrary Taylor series, an inverse
$\mathfrak{sl}_2$ weight system, a map from arbitrary Jacobi diagrams to the
Habiro ring, or an identification with finite RT/GM surface modules.  The
operational radicals have no intrinsic computable presentation here.  No
cap is determined by a homological Lagrangian alone.  The results do not
place the single-$S$ state in the excluded strict $c_0$ carrier, produce a
state-level Galois intertwiner, extend to non-IHS coefficients, or define a
global Habiro-to-disk map.
\end{scopefirewall}

\subsection{Primary sources and theorem boundaries}
\label{p4:sec:lmo-source-contract}

The construction uses
\href{https://arxiv.org/abs/math/0701277}{arXiv:\allowbreak math/\allowbreak0701277} for the CHM
category, composition order, LMO functor, cups, caps, and recapping;
\href{https://arxiv.org/abs/2008.10142}{arXiv:\allowbreak2008.10142} for surjectivity of the bordered symplectic representation;
\href{https://arxiv.org/abs/1005.3895}{arXiv:\allowbreak1005.3895} and
\href{https://arxiv.org/abs/math/0004099}{arXiv:\allowbreak math/\allowbreak0004099} for the trace-normalized perturbative
comparison; and \href{https://arxiv.org/abs/math/0605314}{arXiv:\allowbreak math/\allowbreak0605314} for the Habiro ring, Taylor injection,
all-root evaluation, and Ohtsuki equality.  The five resulting theorem axes
remain separate: Theorems~\ref{p4:thm:lmo-chamber-transport},
\ref{p4:thm:lmo-habiro-closed-bridge},
\ref{p4:thm:taylor-boundary},
\ref{p4:thm:operational-habiro}, and
\ref{p4:thm:taylor-habiro-coefficient}.

\section{Attributed cap and sewing inputs}

The remaining closed comparisons use three established constructions rather
than introducing a second boundary theory.  First, stated-skein excision and
Morita sewing give the generic Heegaard balanced tensor product
\cite{CostantinoLe}.  Second, on the integral-homology-sphere locus, the
ordinary skein module admits the Habiro-type closed cap of
\cite[Theorem~1.1 and Section~3.1, arXiv v2]{GaroufalidisLe2023}.
Third, the universal-construction quotient by the
gluing-pairing radical is the standard BHMV mechanism \cite{BHMV}.

For the fixed variance, marking, and coefficient conventions of this paper,
these inputs yield a generic boundary bimodule, its declared closed cap, and
the cap-induced radical quotient.  The only comparison asserted here is
after that cap or sewing map has been applied.  In particular:
\begin{enumerate}
\item the stated-skein/Morita construction is not extended to the integral
root fibers of the rootwise construction;
\item the Habiro cap is used only on the stated integral-homology-sphere
domain and gives no evaluation map on the whole generic localization; and
\item the cap-induced radical quotient is not identified with the
perturbative or operational boundary radicals.
\end{enumerate}

The cited primary sources contain the imported excision, cap, and
universal-construction theorems.  The nontrivial perturbative coefficient
comparison proved in the preceding section remains part of this paper.

\subsection{Closed-cap comparisons for Heegaard scalars}
\label{p4b:sec:public-closed-cap-interfaces}

The following two propositions give the closed-cap comparisons used by the
companion Heegaard-certificate construction
\cite{ClosedHeegaardDescentRadialZhat2026}.  Their proofs are included here.
Let \(A=Q^{1/4}\), let
\[
 \mathscr H_A
 =\mathscr H\otimes_{\mathbb Z[Q^{\pm1}]}\mathbb Z[A^{\pm1}],
\]
and, for an oriented integer homology sphere \(M\), let
\[
 \varphi_M:\mathcal S_{\mathbb Z[A^{\pm1}]}(M)\longrightarrow\mathscr H_A
\]
be the ordinary-skein cap of Garoufalidis--L\^e
\cite[Theorem~1.1, Theorem~2.4 and Section~3.1, arXiv v2]{GaroufalidisLe2023}.
Their variable is \(q_{\mathrm{GL}}=Q=A^4\); their
\(q_{\mathrm{GL}}^{1/4}\) is our Kauffman parameter \(A\).
For the stated-skein comparison, the Costantino--L\^e parameter is
\(A\), the Korinman--Murakami parameter is \(A^2\), and the stated
ground ring and carrier field are respectively
\(\mathbb Z[A^{\pm1/2}]\) and \(\mathbb Q(A^{1/2})\).
On a framed unoriented link \(L=L_1\cup\cdots\cup L_r\), the cap is
\[
 \varphi_M([L])=
 (-1)^{\sum_i(\operatorname{fr}(L_i)+1)}I_{(M,L)}(Q),
\]
where every component has the fundamental color and
\(\operatorname{fr}(L_i)=\operatorname{lk}(L_i,L_i)\).
This fixes the vacuum sign and the loop value
\(\varphi_{S^3}(\bigcirc)=-(A^2+A^{-2})\).

All framed links generate the ordinary skein module.  Theorem~2.4 of the
cited source constructs the pair invariant on this full IHS domain; it is
not restricted to algebraically split zero-framed retained links.
Lemma~2.3 and Section~3.1 prove that each signed colored-Jones functional
in the convergent surgery sum satisfies the Kauffman crossing relation
with coefficients \(A,A^{-1}\) and the loop relation above.  Linear
extension and passage to the Habiro-convergent sum therefore give the
displayed module map through both skein relations.

Write
\(\mathcal S^{\mathrm{ev}}(M)\) for the
\(\mathbb Z[Q^{\pm1}]\)-span of root-lattice-colored links, equivalently
two-parallels.  This pure sector is a \(\mathbb Z[Q^{\pm1}]\)-module;
multiplication by \(A\) is not part of its definition.

\begin{proposition}[Pure Habiro sector and vacuum]
\label{p4:prop:pure-habiro-vacuum}
The even restriction lands in the ordinary Habiro ring
\[
 \varphi_M^{\mathrm{ev}}:
 \mathcal S^{\mathrm{ev}}(M)\longrightarrow\mathscr H.
\]
The empty skein belongs to this sector and
\begin{equation}
 \varphi_M(\varnothing)=J_M.
 \label{p4:eq:cap-vacuum}
\end{equation}
At every root \(\xi\), \(J_M(\xi)\) is Habiro's normalized \(SU(2)\) WRT
invariant.  When the chosen fourth root \(A=\xi^{1/4}\) is itself primitive
of odd order, this agrees with the normalized \(SO(3)\) specialization of
the ordinary-skein cap.  With \(Q=e^h\),
\[
 \operatorname{Exp}_1(\iota_1(J_M))
 =\widehat W_{\mathfrak{sl}_2}^{\mathrm{tr}}(\Omega(M)).
\]
\end{proposition}

\begin{proof}
For even highest weights the exponent \(g/4\) in Theorem~2.4 of
\cite{GaroufalidisLe2023} is integral.  Its representation-ring extension
therefore lands in the ordinary Habiro ring on the even sector.  For the empty link the sign
is one and the pair invariant is \(J_M\).  Habiro's all-root theorem
\cite{Habiro} gives the root specializations, while
Theorem~\ref{p4:thm:lmo-habiro-closed-bridge} gives the Taylor/LMO
comparison.  These are precisely the asserted restrictions and scalar
identities.
\end{proof}

Put
\[
 \mathcal K=\mathscr H_A\otimes_{\mathbb Z[A^{\pm1}]}\mathbb Q(A^{1/2}).
\]
This is a commutative coefficient extension, not a declared field.
The generic closed cap is obtained by scalar extension, as follows.
The endpoint-free ordinary-to-punctured-stated map becomes an isomorphism
over \(\mathbb Q(A^{1/2})\), using the spherical comparison of
\cite{KorinmanMurakami} and the filled/endpoint-free sphere lemma of
\cite{CostantinoLe}.  Its integral kernel is torsion.  The Habiro target
\(\mathscr H_A\) is torsion-free over \(\mathbb Z[A^{\pm1}]\):
its Taylor embedding at \(Q=1\), together with the free fourth-root
coefficient extension, detects multiplication by a nonzero Laurent
polynomial.  Thus \(\varphi_M\) annihilates that kernel and descends to
the image lattice in the generic carrier.  This lattice spans the carrier,
so scalar extension gives its \(\mathcal K\)-valued cap.  This argument
uses neither an integral spherical isomorphism nor a root evaluation on
all of \(\mathcal K\).  Root values in the first proposition are taken
on the integral Habiro sector before this generic extension.

On the raw empty-skein geometric domain, the operational coefficient is the
Habiro cap of the oriented closed composite, while the generic GNS
coefficient is the scalar obtained by applying the same cap after
Costantino--L\^e sewing.  The latter category is the same-oriented opposite
of the CHM convention used by the operational construction.

\begin{proposition}[Variance-reversed operational agreement]
\label{p4:prop:gns-operational-agreement}
On the raw empty-skein geometric domain, after the coefficient inclusion
\(\mathscr H\hookrightarrow\mathcal K\), the operational pairing and the GNS
pairing are the same \(J_M\).  The identification reverses state/\allowbreak cotest
variance by the same-oriented opposite equivalence.  It uses neither
orientation reversal of the three-manifold nor \(Q\mapsto Q^{-1}\).
\end{proposition}

\begin{proof}
The comparison is made before either radical quotient.  A CHM state
\(0\to S\) corresponds to a Costantino--L\^e cotest \(S\to0\),
and a CHM cotest to a state, in the same-oriented opposite category.
Both constructions
glue the same oriented geometric cup, middle cobordism, and cotest, and both
then apply the closed cap to that composite.  On elementary balanced
tensors this is the same sewn tangle followed by the same linear cap;
the balancing relations give the same scalar contraction.  Empty skeins sew to the empty
skein, whose value is \(J_M\) by
Proposition~\ref{p4:prop:pure-habiro-vacuum}.  Passing to the same-oriented
opposite category interchanges the state and cotest roles but does not
reverse the glued manifold and does not change \(Q\).  After the displayed
coefficient inclusion, the two scalar pairings are therefore identical.
\end{proof}

The second proposition is deliberately restricted to the raw geometric
domain.  It does not identify the operational and generic GNS radicals.

\section{Boundary outputs and limits}
\label{p4:ch:interface}

The constructions give maps with specified domains and closed scalars, not one universal
boundary state space.  They comprise the integral pairing image, factorial/Rees
covariance, the strict rootwise/Rees object and theta endpoint, the permitted
line-valued and scalar contractions, and the exact obstructions to extending
those constructions.  The perturbative, Habiro, operational, and
stated-skein/Morita branches retain their separate source types and are
compared only after a declared cap or sewing map.

The companion paper on Heegaard realizations and radial comparisons with
$\widehat Z$
\cite{ClosedHeegaardDescentRadialZhat2026} uses the transported integral
lattice and Habiro cap in the stated integer-homology-sphere domain, together
with its root and Taylor coordinates.  This construction does not identify the factor
lattices, evaluate a generic boundary element at every root, or reconstruct a
boundary state from the resulting closed scalar.

\begin{scopefirewall}[Conditions on applications]
Each application retains the target type, genus and root range,
chamber or variance convention, cap or scalarization step, and any IHS or
primitive-cap hypothesis of the result used.  Omitting those qualifiers
changes the claim.
\end{scopefirewall}

\end{document}